\documentclass[11pt]{article}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{longtable,booktabs,array}
\usepackage[margin=2.4cm]{geometry}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}

\ifdefined\annotated\newcommand{\steps}[1]{\hspace*{\fill}{\footnotesize[\,S: \texttt{#1}\,]}}\else\newcommand{\steps}[1]{\ignorespaces}\fi
\usepackage{graphicx}

\ifdefined\annotated\newcommand{\annot}[1]{#1}\else\newcommand{\annot}[1]{}\fi

\space%
\newcommand{\ConvexThm}{1.1}%
\newcommand{\ConvexCor}{14.16}%
\title{\Large An explicit intermediate massless phase of the $q$-state cosine clock model on $\Z^2$ for every $q\ge 11$}
\author{Leon Hostetler\\[2pt]{\normalsize Department of Physics, Indiana University Bloomington}}
\date{Version 3, 29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For every $q\ge11$ we give an explicit interval of couplings $[\kappa,K_{\mathrm{hi}}(q)]$, $\kappa=2.0582154$, in which the spin correlations of the
nearest-neighbour $q$-state cosine clock model on $\Z^2$ tend to zero but do not decay exponentially: an intermediate massless phase.
For $0<K\le K_{\mathrm{hi}}(q)$ every Gibbs state $\mu$ has $\mu(e^{il\theta_x})=0$ for every site $x$ and every integer $l\notin q\Z$
(in particular, no magnetisation), and the correlations $\mu(e^{il(\theta_x-\theta_y)})$ tend to $0$ as $|x-y|_\infty\to\infty$, uniformly over all Gibbs states.
For every $K\ge\kappa$ and every $q\ge2$ the two-point functions with $0$ and with free boundary condition satisfy
$\langle\cos(\theta_0-\theta_x)\rangle^0\ge\langle\cos(\theta_0-\theta_x)\rangle^{\mathrm{free}}\ge1/(8|x|_\infty)$ for every $x\ne0$.
For $q=11$ the interval is $[2.0582154,\,2.1808]$, for $q=17$ it is $[2.0582154,\,5.1260]$.
Not claimed: any rate for the convergence to $0$, in particular any power-law upper bound on correlations, any statement on magnetisation or on an
intermediate phase for $q\le10$, and that $\kappa$ or $K_{\mathrm{hi}}(q)$ are transition points.
An earlier paper of the author (hexagon:2612.03540) shows the absence of magnetisation and the lower bound for every $q\ge17$, on shorter intervals and with the lower bound at the sites with $x_1+x_2$ even.
For $K\ge\kappa$ the lower bound alone also follows from Corollary~\ConvexCor(c) of the author's preprint hexagon:2612.11319 and Ginibre's inequalities.
The new ingredient is the delocalisation theorem for integer-valued height functions with convex potentials on the triangular lattice, Theorem~\ConvexThm{} of that preprint;
it lowers the lower end of the interval from $3.2175354$ to $\kappa$, and it allows a direct comparison of the clock model with such a height function.
For $3\le q\le10$ no certificate of the kind we use for this comparison exists at any coupling $K\ge\kappa$.
The proof uses a list of numerical inequalities certified in ball arithmetic. It was produced with extensive use of AI systems;
Appendix~\ref{sec:howchecked} describes how it was produced and checked.
\end{abstract}
\space%
\tableofcontents
\section{Introduction}\label{sec:intro}

\subsection{The model and the question}
Let $q\ge2$ be an integer. In the $q$-state cosine clock model on the square lattice every site $x\in\Z^2$ carries a spin
$n_x\in\Z_q=\Z/q\Z$ with the angle $\theta_x=2\pi n_x/q$, and a finite graph has the Boltzmann weight
$\prod_{xy}\exp\bigl(K\cos(\theta_x-\theta_y)\bigr)$, the product running over its edges; $K>0$ is the coupling, or inverse
temperature. We write $\langle\cdot\rangle^0$ for the infinite-volume limit of the model in the boxes $\{-n,\dots,n\}^2$ with all spins outside
the box fixed to $0$, and $\langle\cdot\rangle^{\mathrm{free}}$ for the limit without boundary condition. A Gibbs state is a
probability measure on $\Z_q^{\Z^2}$ that satisfies the DLR equations of this nearest-neighbour model.

For $q=2$ this is the Ising model, and as $q\to\infty$ it approaches the plane rotator, or XY model, whose angles take all values on the
circle. The rotator has no magnetisation at any temperature and yet a phase transition: its correlations decay
exponentially at high temperature and as a power of the distance at low temperature. This is the transition of Berezinskii, Kosterlitz and
Thouless~\cite{Ber71,KT73}. The clock model replaces the continuous symmetry of the rotator by the discrete symmetry $\Z_q$, which
\emph{can} be broken in two dimensions. The question of this paper is what remains of the slowly decaying phase of the rotator when $q$ is finite, and
for which $q$ this can be proved.

\subsection{The state of knowledge before this paper}
The $q$-state clock model on the square lattice is expected to have three phases for every $q\ge5$: order at large coupling,
exponential decay at small coupling, and between them a massless phase in which correlations decay like a power of the
distance. In the physics literature Jos\'e, Kadanoff, Kirkpatrick and Nelson~\cite{JKKN77} studied the rotator with a $q$-fold symmetry-breaking
field; Elitzur, Pearson and Shigemitsu~\cite{EPS79} and then Cardy~\cite{Car80} gave
arguments for three phases from $q=5$ on, for weights of Villain type (after Villain~\cite{Vil75}). These arguments are heuristic or conditional:
\cite[(2.15)--(2.17)]{EPS79} starts from the massless phase of the Villain rotator and an estimated value of its transition temperature,
and~\cite[Section~3, (3.4)--(3.7) and the paragraph after them]{Car80} uses an upper bound for the roughening temperature that is quoted from a private
communication. For the cosine weight, which is the one of this paper, the same structure is expected in~\cite{EPS79} when the number of states is large enough. Ortiz, Cobanera and
Nussinov~\cite{OCN} argue by duality for a massless intermediate phase for $q\ge5$; the abstract says ``prove'', and the text
states two assumptions, that the two transitions are continuous and that the two-point function has an asymptotic form of Ornstein--Zernike
type~\cite[Section~4]{OCN}.

Fr\"ohlich and Spencer proved in 1981 that such an intermediate phase exists when the number of states is large enough~\cite[Theorem~E and
Theorem~7.1]{FS81}; they obtain the clock model from the rotator by a pinning field~\cite[(1.39)--(1.42)]{FS81}. Their
theorem gives no value of that number, and no couplings. In one respect it says more than the results below: it contains a power-law \emph{upper} bound, for the
harmonics $\xi$ with $\min(\xi/q,1-\xi/q)\ge\eta$, when $q\ge n_0(K,\eta)$. (For the rotator the power-law upper bound is due to McBryan and Spencer~\cite{MS77}; an exposition of the method
of~\cite{FS81}, for the Villain rotator and the integer-valued Gaussian field, is~\cite{KP17}.)

Explicit couplings above which the model is ordered are in print, for even $q$ by Patrascioiu, Richard and Seiler~\cite[(11)--(12)]{PRS90},
who compare discrete spin models by correlation inequalities and do not treat the massless phase of the clock model, and for every $q$ by Armend\'ariz, Ferrari and
Soprano-Loto~\cite[Theorem~1.1 and Appendix, (60)]{AFS15}, whose theorem is for the dilute clock model and contains the undiluted one. (By our evaluation of the printed
formulas there is order for $K>6.58$ at $q=12$, by the first, and for $K>16.16$ at $q=11$, by the second.) These works bound the massless phase from one side and do not show that it exists.

Two further texts touch the question from other sides. Peled and Spinka~\cite[Section~1.3.3]{PS20} remark that a power-law lower bound of Aizenman~\cite{Aiz94}, for a model with
continuous spins, ``appears to extend'' to a clock model at zero temperature whose interaction energy takes two values, for even $q$ and when the lower value is taken at distances up to $m$ in $\Z_q$ with $m\ge1$ and $m/q\le1/8$; this is not the cosine model at positive temperature. And van Enter, K\"ulske and Opoku~\cite{vEKO11} study clock models as discretisations of
rotators and refer to the literature for the intermediate phase at large $q$.

An intermediate massless phase at explicit parameters was proved in~\cite{Q17}: for every $q\ge17$, on an explicit
interval of couplings, no Gibbs state is magnetised and the two-point function is bounded below by a power law (stated there at the sites with $x_1+x_2$ even). That the two-point functions with $0$ and with free boundary condition tend to zero on that interval is~\cite[Corollary~1.10(c)]{Rot}.
In a search of the works citing ten earlier papers, of the arXiv and of three preprint collections, summarised in Appendix~\ref{sec:howchecked} and described in the production record, we found no proof of an intermediate massless phase
for the cosine or Villain clock model at an explicit $q$ below $17$. For smaller $q$ we know of the heuristic or conditional arguments named above, for three phases from $q=5$ on: those of Elitzur, Pearson and
Shigemitsu~\cite{EPS79} and of Cardy~\cite{Car80}, for weights of Villain type, and that of Ortiz, Cobanera and Nussinov~\cite{OCN} for a critical intermediate phase for all $q\ge5$, which assumes continuous transitions and an
Ornstein--Zernike form. For $q=5$ it is also shown, in~\cite[Theorem~7.9]{Five}, that the two-point function of the free state does not decay exponentially at any $K\ge1.0763181$; absence of magnetisation at such couplings, and with it an intermediate phase, is not shown there.

\subsection{The result}
Following~\cite[Definition~1.1]{Q17} we say that at coupling $K$ the model has \emph{no magnetisation} if $\mu(e^{i\theta_0})=0$ for every Gibbs state
$\mu$; that it has \emph{no exponential decay} if $\langle\cos(\theta_0-\theta_x)\rangle^0$ is not bounded by $Ce^{-c|x|}$ for any
$C,c>0$; and that it is in an \emph{intermediate massless phase} if both hold and, moreover, the lower bound~\eqref{int:eq-lower} below holds
for all $x\ne0$. (The definition in~\cite{Q17} asks for it only when $x_1+x_2$ is even.)

\begin{theorem}[Main result]\label{thm:intro}
Let $\kappa=2.0582154$. For $11\le q\le30$ let $K_{\mathrm{hi}}(q)$ be the number in Table~\ref{upp:tab-Khi}, which increases from $2.1808$ at $q=11$ to $12.5917$ at $q=30$, and let
$K_{\mathrm{hi}}(q)=4.2$ for $q\ge31$. Then $K_{\mathrm{hi}}(q)>\kappa$ for every $q\ge11$, and for every coupling
$K\in[\kappa,K_{\mathrm{hi}}(q)]$ the $q$-state cosine clock model on $\Z^2$ is in an intermediate massless phase. In detail:
\begin{itemize}
\item[(i)] for $q\ge11$ and $0<K\le K_{\mathrm{hi}}(q)$, every Gibbs state $\mu$, every site $x$ and every integer $l\notin q\Z$,
$\mu(e^{il\theta_x})=0$; that is, every one-site marginal of every Gibbs state is uniform;
\item[(ii)] for every $q\ge2$, every $K\ge\kappa$ and every $x\ne0$ in $\Z^2$,
\begin{equation}\label{int:eq-lower}
\langle\cos(\theta_0-\theta_x)\rangle^0\ \ge\ \langle\cos(\theta_0-\theta_x)\rangle^{\mathrm{free}}\ \ge\ \frac1{8|x|_\infty}.
\end{equation}
\item[(iii)] for every $q\ge11$, with $K_{\mathrm{mag}}(q):=\inf\{K:\langle\cos\theta_0\rangle^0>0\}$ and
$K_{\mathrm{exp}}(q):=\sup\{K:\langle\cos(\theta_0-\theta_x)\rangle^0\le Ce^{-c|x|}\text{ for some }C,c>0\text{ and all }x\in\Z^2\}$
(and $\inf\emptyset:=+\infty$, $\sup\emptyset:=-\infty$),
\[
K_{\mathrm{exp}}(q)\ \le\ \kappa\ <\ K_{\mathrm{hi}}(q)\ \le\ K_{\mathrm{mag}}(q).
\]
\item[(iv)] for $q\ge11$, $0<K\le K_{\mathrm{hi}}(q)$ and every integer $l\notin q\Z$,
\[
\lim_{r\to\infty}\ \sup_\mu\ \sup_{|x-y|_\infty>r}\bigl|\mu\bigl(e^{il(\theta_x-\theta_y)}\bigr)\bigr|=0,
\]
the first supremum over all Gibbs states $\mu$ at $K$. In particular, for $K\in[\kappa,K_{\mathrm{hi}}(q)]$ the two functions in~\eqref{int:eq-lower} tend to $0$ as $|x|_\infty\to\infty$, while they are at least $1/(8|x|_\infty)$.
\end{itemize}
For $q=11$ the interval $[\kappa,K_{\mathrm{hi}}(q)]$ is $[2.0582154,\,2.1808]$.
\end{theorem}

This is Theorem~\ref{thm:main}, whose proof is assembled in Section~\ref{low:sec:main}. The intervals are drawn in Figure~\ref{fig:intervals}. The proof
uses the delocalisation theorem~\cite[Theorem~\ConvexThm]{Convex} of a companion paper, quoted as Theorem~\ref{hyp:deloc}.

\subsection{What this paper adds}
We extend the statement of~\cite{Q17} to every $q\ge11$. For each such $q$ we give an interval of couplings,
$[2.0582154,K_{\mathrm{hi}}(q)]$, on which every Gibbs state has uniform one-site marginals and the two-point function of the free state
is at least $1/(8|x|_\infty)$ at every site $x\ne0$, and not only on the even sublattice as in~\cite{Q17}; at $q=11$ the interval is $[2.0582154,\,2.1808]$. The proof uses the
delocalisation of integer height functions with convex potentials on the triangular lattice~\cite[Theorem~\ConvexThm]{Convex}, and two printed
inequalities of van Engelenburg and Lis~\cite[Proposition~3 and Lemma~12]{vEL}; everything else is proved here or taken from~\cite{Q17}, together with the printed results on which that paper rests
(Section~\ref{sec:inputs}). Two things change against~\cite{Q17}, and one thing is shown about the method.

\emph{The lower end of the interval drops from $3.2175354$ to $2.0582154$, for every $q$} (for the lower bound alone see also~\cite[Corollary~\ConvexCor(c)]{Convex} and~\cite[Section~11]{Five}). The reason is that the delocalisation theorem applies to
the heights dual to the rotator from that coupling on. The heights live on the faces of the graph. In~\cite{Q17} the available delocalisation theorem was one of Lammers' type~\cite{Lam20},
for graphs of degree three, and part of the coupling was spent on turning the dual of a decorated square lattice into such a graph. A theorem on the \emph{triangular} lattice can be used at a lower price: if every second
vertical edge of $\Z^2$ is removed, the remaining graph has the triangular lattice as its dual, and the removal costs nothing in the
coupling. The bound holds for the rotator itself from $\beta=\kappa$ on (Proposition~\ref{prop:rotator}; see also~\cite[Corollary~\ConvexCor(c)]{Convex}); for comparison, the condition stated in~\cite{vEL} holds from
$\beta=4.1165$ on, by the evaluation in~\cite{Q17}, and in~\cite{Q17} the bound was shown for the rotator from $\beta=3.2175354$ on, at the sites $v\ne0$ with $v_1+v_2$ even~\cite[Theorem~3.19(a)]{Q17}.

\emph{The upper end rises for every $q$ between $17$ and $30$} (at $q=17$ from $3.2375$ to $5.1260$), and it now lies above the lower end for $11\le q\le16$ as well. The reason is that the
reference model that dominates the clock weight may now be any reference whose height potential has all its second differences at most $\log2$, whereas in~\cite{Q17} it had to
be a product of two pieces, each with a condition of its own. The comparison also becomes more direct: the clock model and the heights that dominate it live on the same graph, and planar duality is not used. For $q\ge31$ the upper end is that of~\cite{Q17}.

\emph{The method stops at $q=11$.} For $3\le q\le10$ no certificate of the kind we use exists at any coupling $K\ge2.0582154$ (Proposition~\ref{rem:q10}), so $q=11$
is where this argument stops, not necessarily where the phase does. The proposition bounds what such a certificate can reach; it says nothing further about the
model at $q\le10$ (part (ii) of the theorem holds there too, as for every $q\ge2$).

What the result supplies is, as in~\cite{Q17}, a first ingredient of the expected picture at explicit parameters, not the picture
itself. One can name a model and a temperature, for instance $q=11$ and $K=2.1$, and assert that this model at this temperature is neither
magnetised nor exponentially clustering, and that its correlations tend to zero with the distance. To give an idea of the size of the intervals: for $q=17$ the numerical estimate of the massless
phase by Borisenko et al.~\cite{Bor12} is $1.11375(250)\le K\le10.13(12)$; the interval of~\cite{Q17} covers about $0.2\,\%$ of its length, and the interval
$[2.0582154,\,5.1260]$ of Theorem~\ref{thm:intro} about a third.

\subsection{What is not claimed}\label{sec:notclaimed}
\begin{itemize}
\item No power-law upper bound on correlations is proved, and no other rate at which they tend to zero; part~(iv) of Theorem~\ref{thm:intro} says only that they do. We therefore speak of a massless phase, and not of a phase of Berezinskii--Kosterlitz--Thouless type. The theorem of
Fr\"ohlich and Spencer does have a power-law upper bound, for the harmonics described above and $q$ large and not explicit.
\item The form of the lower bound is not new. For the rotator, van Engelenburg and Lis~\cite[Theorem~1]{vEL} have $1/(8|v-v'|)$ at all pairs of distinct sites, above a
critical coupling that is not evaluated. That for the rotator this bound holds from an explicit coupling on, the solution $K_0=2.05821539\ldots$ of $2I_1(K)^2=I_0(K)^2$ ($I_k$ is the modified Bessel function), is also~\cite[Corollary~\ConvexCor(c)]{Convex}; $\kappa$ is $K_0$ rounded up. From the explicit coupling $3.2175354$ on, and at the sites with $x_1+x_2$ even, it was shown in~\cite[Theorem~3.19(a)]{Q17}. For the clock models it is not new either: for every $q\ge2$, part~(ii) of Theorem~\ref{thm:intro} follows from~\cite[Corollary~\ConvexCor(c)]{Convex} and Ginibre's inequalities; on the lattice axes it is recorded in~\cite[Section~11]{Five}, and from $3.2175354$ on, at the sites with $x_1+x_2$ even, it is~\cite[Theorem~1.2(ii)]{Q17}.
\item Part~(iv) of Theorem~\ref{thm:intro} follows from part~(i) by known arguments, which are named after Corollary~\ref{cor:decay}. For $q\ge17$, on the interval of~\cite{Q17} and for the states with $0$ and with free boundary condition, the convergence to $0$ is~\cite[Corollary~1.10(c)]{Rot}.
\item The power $1$ of $1/|x|_\infty$ is not claimed to be sharp. At low temperature the lower bound of~\cite{FS81} has an exponent that tends to $0$ with the temperature, at couplings that are not explicit.
\item Neither $\kappa$ nor $K_{\mathrm{hi}}(q)$ is claimed to be a transition point, or the best value that the method can give; the theorem bounds each of the two transitions from one side. The lower end $\kappa$ is
the coupling from which the delocalisation theorem applies to the heights dual to the rotator. At $2.0582153$ the hypothesis of that theorem fails; this
does not decide whether these heights are bounded in mean there, and it says nothing about two-point functions of the rotator or of the clock model at that coupling.
\item The method is not new. The lower bound is the argument of van Engelenburg and Lis~\cite{vEL}; the scheme of placing a clock
model between the rotator and a model of integer heights is that of~\cite{EPS79} (see also~\cite{Car80}); the certificates have the form introduced in~\cite{Q17}.
\end{itemize}

\subsection{Recent related work}
The transition of the rotator has been proved again in recent years by short arguments that pass through the dual integer-valued height
function: one shows that the heights delocalise, and deduces that the correlations of the spins are not summable. This is
the work of van Engelenburg and Lis~\cite{vEL} and of Aizenman, Harel, Peled and Shapiro~\cite{AHPS}, both with the delocalisation theorem of
Lammers~\cite{Lam20} as a tool, and the former also with the absolute-value FKG inequality of Lammers and Ott~\cite{LO21}; our lower bound belongs to this line. Plaga~\cite{Plaga26} extends the
loop argument of~\cite{vEL} to rotators with an additional nematic interaction, and Durand and Lammers~\cite{DL26} identify the mass of the rotator with a derivative, at slope zero, of the free energy of the dual heights. For heights on the triangular lattice see
Glazman and Lammers~\cite{GL23} and Glazman, Harel and Zelesko~\cite{GHZ25}. Sharp results on the low-temperature phase itself are announced in two recent preprints: Park and Wu~\cite{PW26} give
the asymptotics of the two-point function of the Villain model at sufficiently low temperature, and Goel~\cite{Goel26} treats the rotator and the Villain
model on the whole low-temperature side of the transition.
None of these texts states a result on a massless phase of the clock model at an explicit $q$, as far as we have read them. Section~\ref{sec:literature} sets the nearest printed statements beside ours.

\subsection{Organisation of the paper}
Section~\ref{sec:overview} explains the proof in plain words, with a diagram. Section~\ref{upp:sec-domination} compares the clock model with a height function on
the triangular lattice and states the delocalisation theorem; Section~\ref{upp:sec-certificates} contains the certificates, the absence of
magnetisation, part (i), and the decay of correlations, part (iv); Section~\ref{low:sec:lower} the lower bound, part (ii); Section~\ref{low:sec:main} assembles the theorem, adds two consequences (Corollary~\ref{cor:boxsum}, Proposition~\ref{prop:twobox}) and shows why the
method stops at $q=11$. Section~\ref{sec:literature} lists the nearest printed results and says which statement rests on which source and which
certificate. Section~\ref{sec:conclusion} summarises and names open problems. Appendix~\ref{sec:howchecked} describes how the work was produced and
checked, including the use of AI systems. The other appendices contain the longer proofs and the details of the computation.

The paper was written from a \emph{structured proof} in $36$ numbered steps, each with the list of steps and printed results that it uses (Corollaries~\ref{cor:decay} and~\ref{cor:boxsum}, Proposition~\ref{prop:twobox} and part~(iv) of the theorem are not among the steps, and Lemma~\ref{low:lem:moments} has there a longer proof with a larger constant); it is
provided as a supplement, together with the certificate programs.
Where the two texts differ, the paper is the authority.
\space%
\section{Overview of the proof}\label{sec:overview}

This section describes the whole proof without proving anything. A reader who stops at its end should be able to say what was
done and why.

\paragraph{How to read this paper.} The paper can be read at three depths. The introduction and this section give the
result, the architecture of the proof (Figure~\ref{fig:proof}) and the reasons for its shape.
Sections~\ref{upp:sec-domination}--\ref{low:sec:main} give each argument with its idea, and most of the proofs. Appendices~\ref{upp:app-domination}--\ref{low:app}
contain the remaining proofs and the details of the computation. Table~\ref{tab:notation} at the end of this section collects the notation that recurs.

\subsection{Two halves and one meeting point}
Theorem~\ref{thm:intro} has two halves. The \emph{absence of magnetisation} says that the model is not ordered; it holds up to the coupling
$K_{\mathrm{hi}}(q)$, which depends on $q$. The \emph{lower bound} says that the model is not disordered in the usual sense, since its correlations do not decay
exponentially; it holds from the coupling $\kappa$ on, whatever $q$ is. Where both hold, the model is in the intermediate phase. The conclusions of the two halves
meet in one inequality, $K_{\mathrm{hi}}(q)>\kappa$, and this is where the restriction $q\ge11$ enters.

\begin{figure}[p]\centering
\includegraphics[width=0.98\textwidth]{fig_proof.pdf}
\caption{The proof of Theorem~\ref{thm:main}. Each box is a statement and each arrow means ``is used for''; the source of the main tool is in square brackets. The two boxes at the
top are the inputs: the delocalisation theorem of~\cite{Convex} (blue) is used once in each half, the certificates (brown) twice in the right one and once in the left one. Left column: Section~\ref{low:sec:lower} and
Appendix~\ref{low:app}. Right column: Sections~\ref{upp:sec-domination} and~\ref{upp:sec-certificates} and Appendices~\ref{upp:app-domination}
and~\ref{upp:app-certificates}. The certificate used on the left is a single inequality, for the Bessel potential at $\kappa$. For $q\ge31$ the right column is replaced by a statement of~\cite{Q17}.}\label{fig:proof}
\end{figure}

\subsection{Why the proof goes through height functions}
For $11\le q\le30$ both halves are obtained from one fact about a different kind of model. A \emph{height function} assigns an integer to every vertex of a graph; its law has the weight
$\prod e^{-V(h(x)-h(y))}$ over the edges, with an even convex potential $V$, and $h=0$ outside a finite set $D$. The heights are \emph{delocalised} if
the mean of $|h(x)|$ can be made as large as one likes by the choice of $D$. The theorem of~\cite{Convex} (Theorem~\ref{hyp:deloc}) says that this
happens on the triangular lattice as soon as no second difference of the potential exceeds $\log2$:
\[
V(k+1)-2V(k)+V(k-1)\ \le\ \log2\qquad(k\ge0).
\]
The potential may rise, but nowhere may it bend sharply.

Heights are related to spins by Fourier analysis: if a bond weight has the Fourier coefficients $r(k)$, the corresponding potential is
$-\log r(k)$ up to a constant. Strongly fluctuating heights then mean \emph{slow decay} for the spin model that is dual to them, and \emph{no
magnetisation} for a spin model that is dominated by them. The first is used for the lower bound, with heights dual to the rotator; the second for the absence of
magnetisation, with heights that dominate the clock model. These are two different height functions, but both live on the triangular lattice, and the same theorem applies to both.

The more direct ways that we know of do not give explicit numbers or do not apply. The multiscale proof of slow decay by Fr\"ohlich and Spencer~\cite{FS81} has constants
that are not explicit. The argument by which a rotator has no magnetisation in two dimensions needs a continuous symmetry, and the
symmetry $\Z_q$ is broken at low temperature.

The constant $\log2$ is visible at both ends of the interval. For the first step of the potential, from $k=0$ to $k=1$, the condition above says $r(1)/r(0)\ge1/\sqrt2$. For the rotator $r(k)$ is the modified Bessel function
$I_k(\beta)$; the ratio $I_1(\beta)/I_0(\beta)$, which is the mean of $\cos\theta$ for the weight $e^{\beta\cos\theta}$ and therefore increases with $\beta$, is above $1/\sqrt2$ at $\beta=\kappa$ (and below it at
$2.0582153$); this fixes the lower end. At the upper end the same constant bounds the clock weight itself: a clock weight for which there is a certificate of the kind we use (the convolution condition
with a reference whose height potential satisfies the condition above) falls by at most a factor $\sqrt2$ from the angle $0$ to the angle $2\pi/q$, so that a certificate requires $K(1-\cos(2\pi/q))\le\frac12\log2$
(Proposition~\ref{rem:q10}).

\subsection{The lower bound (left column of Figure~\ref{fig:proof})}

\emph{The brick wall.} Remove every second vertical edge of $\Z^2$. What remains is a wall of bricks of width two and height one, and each brick touches six
others: the dual graph is the triangular lattice (Lemma~\ref{low:lem:wall}, Figure~\ref{fig:wall}). By Ginibre's inequalities~\cite{Gin70} the removal can only lower the
correlations of the rotator, so a lower bound on the brick wall is a lower bound on $\Z^2$. This is what makes a theorem on the triangular lattice usable for the square
lattice.

\emph{Unbounded heights.} On a finite piece of the wall the rotator at coupling $\kappa$ is dual to a height function on the bricks with the Bessel
potential $-\log(I_k(\kappa)/I_0(\kappa))$. Its second differences are at most $\log2$; this is where the value of $\kappa$ is needed. The delocalisation theorem gives large
mean heights on some finite sets, about whose shape it says nothing, and the absolute-value FKG inequality of~\cite[Proposition~3]{vEL} carries them to the pieces that we
want (Proposition~\ref{low:prop:unbounded}).

\emph{From heights to loops.} In the representation of van Engelenburg and Lis~\cite{vEL} the height of a brick is the signed number of times a random
family of loops winds around it. To wind around the brick a loop has to pass from one half of the horizontal axis to the other, so the height is at most the number of
such passages (Lemma~\ref{low:lem:winding}, Figure~\ref{fig:winding}). A bound on the moments (Lemma~\ref{low:lem:moments}) shows that the mean number of passages from $s$ to $t$ is at most a constant times the square root of the probability that
there is one; this probability is at most $2\langle\cos(2(\theta_s-\theta_t))\rangle$, which by~\cite[Lemma~12]{vEL} is at most $4\langle\cos(\theta_s-\theta_t)\rangle^2$.

\emph{A divergent sum.} Unbounded heights therefore force the sum of the correlations $\langle\cos(\theta_s-\theta_t)\rangle$, over $s$ in one half of the axis and $t$ in the other, to be
infinite (Proposition~\ref{low:prop:divergent}).

\emph{From the sum to every site.} If the correlations from $0$ to the boundary of some finite set had a sum below $1$, they would decay
exponentially, by an inequality of Lieb and Rivasseau~\cite{Lie80,Riv80}, and the divergent sum would converge. So every boundary sum is at least $1$ (Proposition~\ref{low:prop:boundary}). The boundary of the ball of radius $r$ in the
$\ell^1$ norm has $4r$ points, and by reflections a point nearest to the diagonal $x=y$ has the largest correlation among them. This point is $(n,n)$ for $r=2n$ and $(n,n-1)$ for $r=2n-1$; so its correlation is at least $1/(8n)$ in the first case and
at least $1/(8n-4)$ in the second (Lemma~\ref{low:lem:diagonal}). Up to a symmetry of the lattice, any other site is $(n,m)$ with $0\le m<n$. One more reflection, in a horizontal line through lattice sites, compares it with one of these two: with the first if $n+m$ is even, with the
second if it is odd.

\emph{From the rotator to the clock model.} Restricting the angles to the multiples of $2\pi/q$ can only raise these correlations, again by Ginibre's inequalities~\cite{Gin70}. This
costs nothing and works for every $q\ge2$ (Theorem~\ref{thm:lower}).

\subsection{Absence of magnetisation (right column of Figure~\ref{fig:proof})}
Here a restriction to finitely many angles has to be used in the other direction. A comparison with the rotator is of no use, since the clock model is \emph{more} ordered than the
rotator. Instead the clock model is compared, in six stages (Table~\ref{upp:tab-stages}), with a height function whose weight is chosen for the purpose.

\emph{More bonds.} Adding ferromagnetic bonds raises the magnetisation. We add one diagonal bond in every square, and we also raise the coupling from $K'\le K$ to $K$ and switch on the harmonics; the square lattice becomes the triangular lattice, on which the delocalisation theorem is available
(Lemma~\ref{upp:lem-diagonal}).

\emph{One outer vertex.} All spins and heights outside $D$ are $0$, so the outside is contracted to a single vertex (Lemma~\ref{upp:lem-contract}).

\emph{Another weight.} We choose a \emph{reference}, a positive function $R$ on the circle with Fourier coefficients $r(k)$, and pass to the clock
model whose weight is $U_R(d)=\sum_{m\equiv d\,(q)}r(m)$. If the original clock weight is a mixture of shifted copies of $U_R$, this can only raise the magnetisation, because random shifts lower correlations (Lemma~\ref{upp:lem-weight}, from~\cite{Q17}). That it is such a
mixture is the \emph{convolution condition}: finitely many explicit numbers must be non-negative.

\emph{Two averages of one function.} The magnetisation of the model with weight $U_R$, and the characteristic function of a height with weight $r$, can both be written with
the same functions of angles, one angle for every independent cycle of the graph. For the clock model the angles run through the multiples of $2\pi/q$, for the heights through the
whole circle (Lemma~\ref{upp:lem-torus}).

\emph{Pinning.} One passes from the second average to the first by switching on a field that pins the angles to the multiples of $2\pi/q$, and along the way the ratio that represents the
magnetisation can only decrease (Lemma~\ref{upp:lem-pinning}). So the magnetisation of the clock model is at most the characteristic function of a height at the angle $2\pi/q$.

\emph{One height.} The law of one height is symmetric and log-concave. If its mean modulus is large, the law is spread out and its characteristic function
is small. The result is the inequality
\[
0\ \le\ \langle\cos\theta_0\rangle^0\ \le\ \frac1{2\sin(\pi/q)\;E_D|h(0)|}
\]
for every finite set $D\ni0$ (Proposition~\ref{prop:domination}). The left side does not depend on $D$. If the potential of the reference satisfies the condition of the
delocalisation theorem, the right side is as small as we like, and the magnetisation is $0$. The other harmonics are treated in the same way, and a comparison
from~\cite{Q17} extends the conclusion to every Gibbs state (Proposition~\ref{prop:criterion}). The same comparison, in a finite box around one of two distant sites, shows that the correlations tend to zero (Corollary~\ref{cor:decay}).

\subsection{The certificates, and the case $q=11$}
What remains, for each $q$, is to exhibit a coupling, harmonics (small additional terms in the clock weight) and a reference that satisfy the convolution condition and the condition on the second differences. The two pull in
opposite directions: the second asks for spread-out coefficients $r(k)$, the first asks that the periodised coefficients fit inside the clock weight, which gets narrower as $K$ grows. For $11\le q\le30$ we use the
product of a Villain factor, a rotator factor and one or two Poisson kernels. Its parameters, printed in Tables~\ref{upp:tab-ref} and~\ref{upp:tab-harm} of Appendix~\ref{upp:app-certificates}, may be checked without knowing how they were found: all conditions
reduce to finitely many strict inequalities, which are certified in ball arithmetic (Proposition~\ref{prop:certificates}). For $q\ge31$ the statement is taken from~\cite{Q17}.

For $q=11$ the coupling reached is $2.1808$. The convolution condition consists of six inequalities, and the condition on the second
differences of three, because a Poisson factor takes care of all large $k$ at once (Lemma~\ref{upp:lem-tail}). The ceiling of the method at $q=11$ is $2.18318\ldots$, so little is lost by the choice of the reference; the interval is
$[2.0582154,\,2.1808]$. At $q=10$ the ceiling is $1.81468\ldots$, which is below $\kappa$: there the two halves cannot meet.

\begin{table}[ht]\centering\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.72\textwidth}@{}}
\toprule
symbol & meaning\\ \midrule
$K$, $\beta$ & coupling (inverse temperature) of the clock model, of the rotator\\
$\kappa=2.0582154$ & lower end of the interval; an exact decimal\\
$K_{\mathrm{hi}}(q)$ & upper end of the interval: Table~\ref{upp:tab-Khi} for $11\le q\le30$, and $4.2$ for $q\ge31$\\
$\mathcal T$ & the triangular lattice, drawn as $\Z^2$ with one diagonal bond in every square\\
$H$, $B_N$ & the brick wall; its finite pieces\\
$V$, $h$, $E_D^V$ & a potential; a height function; the mean of the height law on $D$ with potential $V$\\
$I_k$, $V_\kappa$ & modified Bessel function; the Bessel potential $V_\kappa(k)=-\log(I_k(\kappa)/I_0(\kappa))$\\
$R$, $r$, $V_R$ & a reference; its Fourier coefficients; its height potential $-\log(r(k)/r(0))$\\
$W_{K,\boldsymbol a}$, $U_R$ & the clock weight with harmonics $\boldsymbol a$; the periodised coefficients of $R$\\
$c_n$ & the numbers whose non-negativity is the convolution condition\\
$m^{(l)}(K)$ & $\langle\cos(l\theta_0)\rangle^0$, the magnetisation in the $l$-th harmonic\\
\bottomrule
\end{tabular}
\caption{Notation that recurs.}\label{tab:notation}
\end{table}
\space%
\section{The clock model is dominated by heights on the triangular lattice}\label{upp:sec-domination}

This section bounds the magnetisation of the clock model on $\Z^2$ by a quantity that belongs to a different model: the mean absolute
value of one integer height on the triangular lattice (Proposition~\ref{prop:domination}). If that mean can be made arbitrarily large, the magnetisation is zero.
The one idea is that a clock model and a height model can be written as averages of \emph{the same} positive function on a torus, whose coordinates are angles attached to
the cycles of the graph. For the clock model the average runs over the angles in $(2\pi/q)\Z$ only, for the height model over all angles, and pinning
the angles to the finite set lowers the ratio that represents the magnetisation. The scheme of bounding a discrete spin model between the rotator and a model of integer heights goes back to Elitzur, Pearson and Shigemitsu~\cite{EPS79} (Section~\ref{upp:sec-comparison}). The difficulty is at the two ends of this comparison. At the
clock end, the weight $e^{K\cos}$ has to be replaced by a weight that comes from a height potential; this is possible only under a condition, the
convolution condition~\eqref{upp:eq-conv}, which is certified in Section~\ref{upp:sec-certificates}. At the height end, the potential has to be flat
enough for the delocalisation theorem of the companion paper~\cite[Theorem~\ConvexThm]{Convex}, which we quote as Theorem~\ref{hyp:deloc}. The section ends with a criterion that joins the two
(Proposition~\ref{prop:criterion}).

\subsection{Clock weights and the two lattices}\label{upp:sec-setting}

Let $e_1,e_2$ be the unit vectors of $\Z^2$. We also write $\Z^2$ for the square lattice, the graph with the bonds $\{x,x+e_1\}$ and $\{x,x+e_2\}$, and we let
$\mathcal T$ be the graph on the same vertex set that has, in addition, the \emph{diagonal bonds} $\{x,x+e_1-e_2\}$, $x\in\Z^2$. Every vertex of
$\mathcal T$ has the six neighbours $x\pm e_1$, $x\pm e_2$, $x\pm(e_1-e_2)$; so $\mathcal T$ is the triangular lattice. We need it
because the delocalisation theorem that we use is a theorem about $\mathcal T$. An edge \emph{meets} a set $D$ of vertices if at least one of
its ends is in $D$, and $\Lambda_n:=\{-n,\dots,n\}^2=\{z\in\Z^2:|z|_\infty\le n\}$ for integers $n\ge0$.

The spins are $n_x\in\Z_q$, with angles $\theta_x=2\pi n_x/q$. The proof works with a slightly larger family of weights than the pure cosine: for $K>0$ and
\emph{harmonics} $\boldsymbol a=(a_j)_{2\le j\le q/2}$ with $a_j\ge0$ put
\begin{equation}\label{upp:eq-W}
W_{K,\boldsymbol a}(d):=\exp\Bigl(K\cos\frac{2\pi d}{q}+\sum_ja_j\cos\frac{2\pi jd}{q}\Bigr),\qquad d\in\Z_q .
\end{equation}
The pure model is $\boldsymbol a=0$. The harmonics are free parameters: raising them can only raise the magnetisation, so a bound for the model with harmonics is a bound for
the pure model, and they help to satisfy the convolution condition below. For a finite graph $\Gamma$, in which parallel edges are allowed, and an even function $W>0$ on
$\Z_q$, let $\langle\cdot\rangle_{\Gamma,W}$ be the expectation for the probability on the spin configurations of $\Gamma$ with weight
$\prod_{xy}W(n_x-n_y)$, the product over the edges. For a finite set $D$ of sites and $G\in\{\Z^2,\mathcal T\}$, let
$\langle\cdot\rangle^0_{D,G,W}$ be the expectation for the probability on $\Z_q^D$ with weight $\prod W(n_x-n_y)$ over the edges of $G$ that meet $D$, where
$n=0$ off $D$. The state $\langle\cdot\rangle^0$ of the pure model is the limit of $\langle\cdot\rangle^0_{\Lambda_n,\Z^2,W_{K,0}}$, which exists
by~\cite[Proposition~E.4(d)]{Q17}, and
\[
m^{(l)}(K):=\langle\cos(l\theta_0)\rangle^0\qquad(l\in\Z)
\]
is its magnetisation in the $l$-th harmonic. A Gibbs state at $K$ is a probability on $\Z_q^{\Z^2}$ that satisfies the DLR equations of the pure nearest-neighbour
model on $\Z^2$. Finally, $C_+$ denotes the set of finite combinations, with coefficients $\ge0$, of functions $\cos(M\cdot\theta)$ with $M$ an
integer vector; these are the functions to which Ginibre's correlation inequalities~\cite[Proposition~3 and Example~4]{Gin70} apply, and $\cos(l\theta_0)$ is one of them.

The consequences of these inequalities that we use are collected in~\cite[Proposition~E.4]{Q17}. There a model is of Ginibre type~\cite{Gin70} if the exponent of its weight is a finite sum of terms $J\cos(M\cdot\theta)$ with $J\ge0$, and $f\in C_+$.
\begin{itemize}
\item[(a)] In such a model on a finite graph, $\langle f\rangle\ge0$.
\item[(b)] $\langle f\rangle$ is non-decreasing in each coupling $J$.
\item[(c)] For finite graphs $G\subset G'$ and $f$ on the spins of $G$, $\langle f\rangle^{\mathrm{free}}_G\le\langle f\rangle^{\mathrm{free}}_{G'}$.
\item[(d)] For the weight $W_{K,\boldsymbol a}$ on $\Z^2$ with $K\ge0$, $a_j\ge0$, finite $\Lambda\subset\Lambda'$ and $f$ on the spins of $\Lambda$, $\langle f\rangle^0_{\Lambda'}\le\langle f\rangle^0_\Lambda$; hence the limit $\langle f\rangle^0$ along boxes exists, and it defines a translation-invariant Gibbs state.
\item[(e)] For a finite subgraph $G$ of the graph induced by $\Lambda$, $\langle f\rangle^{\mathrm{free}}_G\le\langle f\rangle^{\mathrm{free}}_\Lambda\le\langle f\rangle^0_\Lambda$.
\item[(f)] On a finite graph, $\langle\cos(\theta_a-\theta_b)\rangle$ for the clock model at coupling $\beta$ is at least its value for the rotator at coupling $\beta$.
\item[(g)] For the rotator with couplings $J_e\ge0$: $\langle f\rangle\ge0$, $\langle f\rangle$ is non-decreasing in each $J_e$, and $\langle f\rangle^{\mathrm{free}}_G\le\langle f\rangle^{\mathrm{free}}_{G'}$ for $G\subset G'$.
\end{itemize}

\subsection{Height laws and references}\label{upp:sec-heights}

The height functions that we compare with take values in $\Z$, vanish outside a finite set, and have a convex potential. The potentials that occur are
minus the logarithm of the Fourier coefficients of an explicit positive function $R$ on the circle, which we call a reference, as in~\cite{Q17}.
Its three kinds of factors are the Villain factor $v_b$~\cite{Vil75}, the Bessel factor $e^{x\cos\phi}$ and the Poisson kernel $P_s$: for $b,x>0$ and $0<s<1$,
\begin{equation}\label{upp:eq-factors}
\begin{gathered}
\mathrm{DG}_b(k):=e^{-k^2/(2b)},\qquad g_s(k):=s^{|k|},\qquad e^{x\cos\phi}=\sum_{k\in\Z}I_k(x)e^{ik\phi},\\
v_b(\phi):=\sum_{k\in\Z}\mathrm{DG}_b(k)\cos(k\phi),\qquad P_s(\phi):=\frac{1-s^2}{1-2s\cos\phi+s^2}=\sum_{k\in\Z}g_s(k)\cos(k\phi),
\end{gathered}
\end{equation}
where $I_k$ is the modified Bessel function. We write $\ast$ for the convolution on $\Z$ and $\ast_q$ for that on $\Z_q$.

\begin{definition}[Potentials, height laws, references]\label{def:heights}
(a) A \emph{potential} is an even convex function $V:\Z\to[0,\infty)$ with $V(0)=0$, $V(1)>0$ and $\sum_ke^{-V(k)}<\infty$.

(b) For a potential $V$ and a finite set $D$ of vertices of $\mathcal T$, the \emph{height law} $\mu_D^V$ is the probability on
$\{h:\Z^2\to\Z,\ h=0\text{ off }D\}$ with weight $\prod\exp(-V(h(x)-h(y)))$, the product over the edges $xy$ of $\mathcal T$ that meet $D$. Its mean is $E_D^V$.

(c) A \emph{reference} is a function
\[
R(\phi)=v_b(\phi)\,e^{x\cos\phi}\prod_{i=1}^{p}P_{s_i}(\phi),\qquad b>0,\quad x>0,\quad p\in\{1,2\},\quad 0<s_i<1 .
\]
Its \emph{coefficients} are $r:=\mathrm{DG}_b\ast I_\cdot(x)\ast g_{s_1}\ast\dots\ast g_{s_p}$, and its \emph{height potential} is $V_R(k):=-\log(r(k)/r(0))$.
\steps{Q1, Q2}
\end{definition}

This is a subclass of the references of~\cite[Definition~4.1]{Q17}: there a reference is a product of two pieces, and here the pieces are $v_be^{x\cos}$ and
the product of the Poisson kernels. The first lemma says that the words in the definition are justified.

\begin{lemma}[References give height potentials]\label{upp:lem-reference}
Let $R$ be a reference with coefficients $r$. Then $r$ is positive, even, summable and log-concave, $R(\phi)=\sum_kr(k)e^{ik\phi}$ with absolute
convergence, $\min R>0$, and $V_R$ is a potential.
\steps{Q1}
\end{lemma}

\begin{proof}
Write $R=P_AP_C$ with the pieces $P_A=v_be^{x\cos}$ and $P_C=\prod_iP_{s_i}$, and $r=p_A\ast p_C$ for the corresponding coefficients. Positivity, evenness,
summability, the absolutely convergent series and $\min R>0$ are~\cite[Lemma~4.2]{Q17}. By~\cite[Lemma~4.4]{Q17} the sequences $p_A$ and $p_C$ are
positive and log-concave, and so is their convolution $r$ (for the closure of log-concavity under convolution see also~\cite[Theorems~2 and~3]{KG71} and, for polynomials,~\cite[Theorem~1]{Hog74}). Hence $V_R$ is finite, even and convex, $V_R(0)=0$ and $\sum_ke^{-V_R(k)}<\infty$. An even convex function has its
minimum at $0$, so $V_R\ge0$. Finally
\[
r(0)-r(1)=\frac1{2\pi}\int_{-\pi}^{\pi}R(\phi)(1-\cos\phi)\,d\phi>0,
\]
so $V_R(1)>0$.
\steps{Q1}
\end{proof}

\begin{lemma}[The height laws exist]\label{upp:lem-exist}
For a potential $V$ and a finite set $D$ of vertices of $\mathcal T$ the law $\mu_D^V$ is well defined, every $h:D\to\Z$ has positive probability, and
$E_D^V|h(x)|<\infty$ for every $x$.
\steps{Q2}
\end{lemma}

\begin{proof}
The graph $\mathcal T$ is connected, infinite and locally finite, so $D$ is not all of $\mathcal T$ and finitely many edges meet it. By~\cite[Lemma~B.9]{Q17}, applied
with the boundary value $0$, the normalisation is finite and $|h(x)|$ has an exponential moment. All weights are positive because $V$ is finite.
\steps{Q2}
\end{proof}

The condition that connects a clock weight with a reference is the convolution condition of~\cite[Definition~4.1(c)]{Q17}, called (C0$'$) there. Let $q\ge3$, $K>0$, $a_j\ge0$, and let $R$ be a reference with coefficients $r$. The \emph{periodised} coefficients
\begin{equation}\label{upp:eq-UR}
U_R(d):=\sum_{m\equiv d\ (\mathrm{mod}\ q)}r(m),\qquad d\in\Z_q,
\end{equation}
are themselves the weight of a clock model. We ask when the given clock weight is a mixture of shifted copies of $U_R$, so that each bond carries a random shift, that is, when $W_{K,\boldsymbol a}=U_R\ast_q\varpi$ with a function $\varpi\ge0$ on $\Z_q$. The Fourier transform on $\Z_q$ turns the convolution into a product. The transform of $U_R$ at $k$ is
$\sum_mr(m)e^{-2\pi ikm/q}=R(2\pi k/q)$, because $r$ is even, and this is positive. So there is exactly one function $\varpi$ with $W_{K,\boldsymbol a}=U_R\ast_q\varpi$, its transform is the quotient of the two transforms, and by Fourier inversion $\varpi(n)=c_n/q$, where
\begin{equation}\label{upp:eq-cn}
c_n:=\sum_{k\in\Z_q}\frac{\widehat W_{K,\boldsymbol a}(k)}{R(2\pi k/q)}\cos\frac{2\pi nk}{q},\qquad
\widehat W_{K,\boldsymbol a}(k):=\sum_{d\in\Z_q}W_{K,\boldsymbol a}(d)\cos\frac{2\pi kd}{q}.
\end{equation}
The \emph{convolution condition} for $(q,K,\boldsymbol a;R)$ says that $\varpi$ is non-negative:
\begin{equation}\label{upp:eq-conv}
c_n\ge0\qquad\text{for every }n\in\Z_q .
\end{equation}
This is~\cite[Lemma~4.7]{Q17}: under~\eqref{upp:eq-conv} the clock weight is a mixture of shifted copies of $U_R$, the copy shifted by $n$ having the weight $c_n/q$. For given $q$, $K$, $\boldsymbol a$ and $R$ the condition is a finite list of inequalities between explicit numbers.

\subsection{The comparison}\label{upp:sec-comparison}

\begin{proposition}[Domination by one height]\label{prop:domination}
Let $q\ge3$, $K>0$, $a_j\ge0$ for $2\le j\le q/2$, and let $R$ be a reference that satisfies the convolution condition~\eqref{upp:eq-conv} for $(q,K,\boldsymbol a;R)$. Let $0<K'\le K$, let
$l$ be an integer not in $q\Z$, and let $D$ be a finite set of vertices of $\mathcal T$ with $0\in D$. Then
\begin{equation}\label{upp:eq-domination}
0\ \le\ m^{(l)}(K')\ \le\ E_D^{V_R}\Bigl[\cos\frac{2\pi l\,h(0)}{q}\Bigr]\ \le\ \frac{1}{2\,|\sin(\pi l/q)|\;E_D^{V_R}|h(0)|}.
\end{equation}
\steps{Q10}
\end{proposition}

The left side is a property of the clock model on the whole of $\Z^2$ and does not depend on $D$. The right side belongs to one height in a finite volume that we may choose. The proof is the chain of
Table~\ref{upp:tab-stages}. Compared with the corresponding chain in~\cite[Section~4]{Q17}, planar duality and the decorated graph are absent: spins and heights live on the same graph, which need not be planar.
The scheme of bounding a discrete spin model between the rotator and a model of integer heights goes back to Elitzur, Pearson and Shigemitsu~\cite[(2.15), (2.21)]{EPS79} for the Villain weight; see also Cardy~\cite[(3.4)--(3.10)]{Car80}, who treats generalised Villain weights.

\begin{table}[ht]
\centering\small
\caption{The stages of the comparison. Each line bounds the quantity of the line above, or rewrites it.}\label{upp:tab-stages}
\begin{tabular}{lll}
\toprule
stage & what it does & where\\
\midrule
adding diagonal bonds & passes from $\Z^2$ to $D\subset\mathcal T$, and from $K'$ to $(K,\boldsymbol a)$ & Lemma~\ref{upp:lem-diagonal}\\
contracting the outside & turns boundary condition $0$ into one extra vertex $g$ & Lemma~\ref{upp:lem-contract}\\
changing the weight & replaces $W_{K,\boldsymbol a}$ by the periodised coefficients $U_R$ & Lemma~\ref{upp:lem-weight}\\
the cycle torus & writes $U_R$-model and height model as averages of one function & Lemma~\ref{upp:lem-torus}\\
the pinning inequality & compares the two averages & Lemma~\ref{upp:lem-pinning}\\
one height & bounds a characteristic function by the mean absolute height & Lemma~\ref{upp:lem-oneheight}\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Adding diagonal bonds.} All couplings in our models are ferromagnetic in the sense of Ginibre~\cite{Gin70}, so adding bonds, raising couplings and shrinking the volume with boundary condition $0$ all
raise the magnetisation. This takes us to $\mathcal T$ at no cost.

\begin{lemma}[Adding diagonal bonds]\label{upp:lem-diagonal}
Let $q\ge3$, $K>0$, $a_j\ge0$ $(2\le j\le q/2)$, $0<K'\le K$, $l$ an integer, and $D$ a finite set of sites with $0\in D$. Then, with $W':=W_{K',0}$ and $W:=W_{K,\boldsymbol a}$,
\[
0\le m^{(l)}(K')\le\langle\cos(l\theta_0)\rangle^0_{D,\Z^2,W'}\le\langle\cos(l\theta_0)\rangle^0_{D,\mathcal T,W} .
\]
\steps{Q3}
\end{lemma}

\begin{proof}
The function $\cos(l\theta_0)$ is in $C_+$. The number $m^{(l)}(K')$ is the limit of the values in the boxes $\Lambda_n$, each of which is $\ge0$ by~\cite[Proposition~E.4(a)]{Q17}.
As soon as $\Lambda_n\supset D$, the value in $\Lambda_n$ is at most the value in $D$ by~\cite[Proposition~E.4(d)]{Q17}, which holds for arbitrary finite sets contained in each other. Letting
$n\to\infty$ gives the first two inequalities.

For the third, consider on $\Z_q^D$, with all spins off $D$ equal to $0$, the weights
\[
\exp\Bigl(A\sum_{xy\in\Z^2}\cos(\theta_x-\theta_y)+B\sum_{xy\text{ diagonal}}\cos(\theta_x-\theta_y)+\sum_{xy\in\mathcal T}\sum_jc_j\cos(j(\theta_x-\theta_y))\Bigr),
\qquad A,B,c_j\ge0,
\]
where the sums run over the bonds of the kind indicated that meet $D$. The bonds of $\mathcal T$ are the bonds of $\Z^2$ and the diagonal bonds, without repetition; so $(A,B,c)=(K',0,0)$ is the
second member of the claim and $(A,B,c)=(K,K,\boldsymbol a)$ the third. Every member of the family is a model of \emph{Ginibre type}~\cite{Gin70} on a finite graph, that is, the exponent of its weight is a finite sum of terms $J\cos(M\cdot\theta)$ with $J\ge0$ and integer vectors $M$; a term with one end off $D$ is a single-site term $J\cos(j\theta_x)$ with $J\ge0$.
By~\cite[Proposition~E.4(b)]{Q17} the expectation of $\cos(l\theta_0)$ is non-decreasing in each of $A$, $B$, $c_j$, and we raise them one after another from the first set of values to the second. All
couplings stay finite and no limit is taken.
\steps{Q3}
\end{proof}

\paragraph{Contracting the outside.} The spins off $D$ are all $0$, and so are the heights. In both models we may therefore identify all vertices off $D$ with a single vertex $g$. Let
$\Gamma_D$ be the graph with vertex set $D\cup\{g\}$ and one edge for every edge of $\mathcal T$ that meets $D$, an end off $D$ being replaced by $g$.

\begin{lemma}[Contracting the outside]\label{upp:lem-contract}
Let $D$ be a finite set of vertices of $\mathcal T$ with $0\in D$. The graph $\Gamma_D$ is finite and connected and has no loops (it may have parallel edges, and it need not be planar). Moreover:

(a) for every even $W>0$ on $\Z_q$ and every integer $l$, $\langle\cos(l\theta_0)\rangle^0_{D,\mathcal T,W}=\langle\cos(l(\theta_0-\theta_g))\rangle_{\Gamma_D,W}$;

(b) for a reference $R$ with coefficients $r$, $\mu_D^{V_R}$ is the law on $\{h:D\cup\{g\}\to\Z,\ h(g)=0\}$ with weight $\prod r(h(x)-h(y))$ over the edges $xy$ of $\Gamma_D$.
\steps{Q4}
\end{lemma}

Part (a) holds because the weight depends on differences only, so that fixing $n_g=0$ or leaving it free makes no difference for a function of $n_0-n_g$; part (b) because the constants $r(0)$ in $e^{-V_R(k)}=r(k)/r(0)$
cancel. The proof is in Appendix~\ref{upp:app-domination}.

\paragraph{Changing the weight.} This is the only stage that uses the convolution condition. It was shown in~\cite{Q17} that a clock model whose weight is a mixture of shifted copies of $U_R$ has correlations at most those of
the model with weight $U_R$ itself. The argument has two steps. Fix a finite graph and two of its vertices $o,g$, and orient every edge $e$ from an end $x_e$ to the other end $y_e$. Let $\langle\cdot\rangle_{U_R}$ be the expectation with the weight $U_R$ on every edge, and $\langle\cdot\rangle_{U_R,j}$ the one in which each edge $e$ has the weight $U_R(n_{x_e}-n_{y_e}-j_e)$ with a fixed shift $j_e\in\Z_q$. By~\cite[Lemma~4.7]{Q17} the expectation of $e^{il(\theta_o-\theta_g)}$ for the mixture is an
average, with non-negative weights, of its expectations in these shifted models. The weight of the shift configuration $j=(j_e)$ is, as in the proof of~\cite[Lemma~4.9]{Q17},
\[
p(j)=\frac{Z_j\prod_e\varpi(j_e)}{\sum_{j'}Z_{j'}\prod_e\varpi(j'_e)},\qquad Z_j:=\sum_n\prod_eU_R(n_{x_e}-n_{y_e}-j_e)>0,
\]
the sum defining $Z_j$ running over the spin configurations $n$; the partition functions of the shifted models enter. So the modulus of that expectation is at most the largest modulus among the shifted models, and what is needed is a bound for each shifted model separately,
\[
\bigl|\langle e^{il(\theta_o-\theta_g)}\rangle_{U_R,j}\bigr|\ \le\ \langle\cos(l(\theta_o-\theta_g))\rangle_{U_R}\qquad\text{for every }j ,
\]
and this is~\cite[Lemma~4.8]{Q17}, for every reference $R$. Positivity of $R$ and of $U_R$ alone would not give this. The proof there rests on two facts: $U_R$ is, up to normalisation, a limit of effective weights of networks of cosine bonds with non-negative couplings~\cite[Lemma~E.11(b)]{Q17}, in which a
shift becomes a phase on one bond, and phases cannot raise correlations~\cite[Lemma~E.5]{Q17}; the passage from angles to the spins of the clock model is part of that proof.

\begin{lemma}[Changing the weight]\label{upp:lem-weight}
Let $q\ge3$, let $R$ be a reference, $K>0$ and $a_j\ge0$. If the convolution condition~\eqref{upp:eq-conv} holds for $(q,K,\boldsymbol a;R)$, then for every finite graph $\Gamma$ (parallel edges allowed), all vertices $o,g$ of $\Gamma$ and every integer $l$, with $W:=W_{K,\boldsymbol a}$,
\[
\langle\cos(l(\theta_o-\theta_g))\rangle_{\Gamma,W}\ \le\ \langle\cos(l(\theta_o-\theta_g))\rangle_{\Gamma,U_R}.
\]
\steps{Q5}
\end{lemma}

\begin{proof}
This is~\cite[Lemma~4.9]{Q17}. Its hypotheses are $q\ge3$, $a_j\ge0$, that $R$ is a reference, and the convolution condition.\footnote{The \emph{excitation condition} of~\cite[Definition~4.1(b)]{Q17}, a lower bound on the ratio of the coefficients at $1$ and at $0$ for each of the two pieces of a reference, is not among them. It is used there only for the delocalisation of the heights~\cite[Proposition~4.18]{Q17}, where we use the conditions~\eqref{upp:eq-slope} and~\eqref{upp:eq-curv} and Theorem~\ref{hyp:deloc} instead.} The lemma is
stated there for every finite graph. Parallel edges are allowed: the proofs of~\cite[Lemmas~4.7 and~4.8]{Q17}, on which it rests, attach to every edge its own shift variable and its own auxiliary network, and
in~\cite{Q17} the lemma is itself applied to a graph with parallel edges.
\steps{Q5}
\end{proof}

\paragraph{The cycle torus.} Let $\Gamma=(\mathcal V,\mathcal E)$ be a finite connected graph without loops, parallel edges allowed, with every edge $e$ oriented once, from $x_e$ to $y_e$, and let $o\ne g$ be two vertices. An integer-valued function on the
edges is the gradient of a height function exactly when its sum around every cycle vanishes. If we expand every weight in a Fourier series and impose the cycle conditions by integrating over one angle per independent cycle, we are left with an integral over a torus. This duality between heights and spins, on a graph that need not be planar, is~\cite[Lemma~2.2]{vELdual}, stated there for integer heights and angles on the circle; part~(a) of Lemma~\ref{upp:lem-torus} is a case of it, and part~(b) is its analogue for angles in $(2\pi/q)\Z$. We include a proof in the form we use.
To write this down, fix a spanning tree $t$ and let $e_1,\dots,e_{c(\Gamma)}$ be the edges not in $t$; their number $c(\Gamma):=|\mathcal E|-|\mathcal V|+1$ is the number of independent cycles. Let $z^i\in\{0,1,-1\}^{\mathcal E}$ be the signed indicator
of the cycle formed by $e_i$ and the path of $t$ that joins its ends, with $z^i_{e_i}=1$, and let $\sigma\in\{0,1,-1\}^{\mathcal E}$ be the signed indicator of the path of $t$ from $o$ to $g$; the sign at $e$ is $+1$ if $e$ is traversed from $x_e$ to
$y_e$ and $-1$ otherwise. For $\phi\in(\R/2\pi\Z)^{c(\Gamma)}$, real $\gamma$ and a reference $R$ put
\begin{equation}\label{upp:eq-F}
F_\gamma(\phi):=\prod_{e\in\mathcal E}R\Bigl(\sum_{i=1}^{c(\Gamma)}z^i_e\phi_i+\gamma\sigma_e\Bigr).
\end{equation}
Let $\int F$ denote the mean of $F$ over $(\R/2\pi\Z)^{c(\Gamma)}$ with respect to the uniform probability, and $\mathrm{av}\,F$ its mean over the finite set $((2\pi/q)\Z_q)^{c(\Gamma)}$; for $c(\Gamma)=0$ both are the value at the only point.

\begin{lemma}[Two averages of one function]\label{upp:lem-torus}
Let $R$ be a reference with coefficients $r$.

(a) For every real $\gamma$, $\displaystyle\int F_\gamma\Big/\int F_0=E[\cos(\gamma h(o))]$, where $E$ is the mean for the law on $\{h:\mathcal V\to\Z,\ h(g)=0\}$ with weight $\prod_er(h(x_e)-h(y_e))$.

(b) For $\gamma=2\pi l/q$ with an integer $l$, $\mathrm{av}\,F_\gamma/\mathrm{av}\,F_0=\langle\cos(l(\theta_o-\theta_g))\rangle_{\Gamma,U_R}$.
\steps{Q6, Q7}
\end{lemma}

The two parts have the same proof. Averaging the Fourier expansion of $F_\gamma$ over all angles keeps the edge functions whose sum around each cycle is $0$; averaging over the angles in $(2\pi/q)\Z$ keeps those whose sum is $0$ modulo
$q$. The first are the gradients of $\Z$-valued functions, the second the gradients of $\Z_q$-valued functions, and in both cases the twist $\gamma$ along the path from $o$ to $g$ reads off the difference of the values at $o$ and $g$. The
details are in Appendix~\ref{upp:app-domination}.

\paragraph{The pinning inequality.} We use the \emph{phase lemma}~\cite[Lemma~E.5]{Q17}: let $M_0,M_i\in\Z^n$, let $J_i\ge|J_i'|$ and $\psi_0,\psi_i$ be real, and let $\langle\cdot\rangle_J$, $\langle\cdot\rangle_{J'}$ be the means on $(\R/2\pi\Z)^n$
with densities proportional to $\exp\sum_iJ_i\cos(M_i\cdot\theta)$ and $\exp\sum_iJ_i'\cos(M_i\cdot\theta-\psi_i)$. Then $\langle\cos(M_0\cdot\theta)\rangle_J\ge\langle\cos(M_0\cdot\theta-\psi_0)\rangle_{J'}$.

It remains to compare the two averages of Lemma~\ref{upp:lem-torus}. We interpolate between them with the density $\exp(\tau\sum_i\cos(q\phi_i))$, which is constant at $\tau=0$ and concentrates on the angles in
$(2\pi/q)\Z$ as $\tau\to\infty$.

\begin{lemma}[The pinning inequality]\label{upp:lem-pinning}
For every real $\gamma$, $\displaystyle\frac{\mathrm{av}\,F_\gamma}{\mathrm{av}\,F_0}\le\frac{\int F_\gamma}{\int F_0}$.
\steps{Q8}
\end{lemma}

The reason is a monotonicity in $\tau$. A reference is a limit of suitably normalised effective weights of networks of bonds $J\cos(M\cdot\theta)$ with $J\ge0$, so $F_\gamma$ and $F_0$ are, up to a limit, partition functions of the same ferromagnetic system, with and without phases. The
derivative in $\tau$ of the logarithm of their ratio is a sum of differences of the means of $\cos(q\phi_i)$ with and without phases. Phases cannot raise such a mean~\cite[Lemma~E.5]{Q17}, which goes back to~\cite[Proposition~1]{MMSP78} (see also~\cite[Lemma~3.1]{Pfi82}), so the ratio decreases while the angles are being
pinned. The approximation and the two limits are carried out in Appendix~\ref{upp:app-domination}. Pinning by a growing field is an old device: see the interpolation in~\cite[Appendix, (A12)--(A18)]{EPS79}, the pinned cosine model of~\cite[(1.39)--(1.41)]{FS81}, and, for symmetry-breaking fields,~\cite{JKKN77}. For Gaussian weights an inequality of this kind is the monotonicity of Gaussian sums under passing to a sublattice~\cite[Proposition~4.3]{RSD17}, used for height functions in~\cite[Proposition~2.1]{AHPS}. The same idea, pinning by a growing field, is used for vertex angles in~\cite[Lemma~4.11]{Q17}.

\paragraph{One height.} The last stage concerns the law of a single integer. If a symmetric log-concave law on $\Z$ has a large mean absolute value, it is spread out, and its characteristic function away from $2\pi\Z$ is small.

\begin{lemma}[One height]\label{upp:lem-oneheight}
Let $V$ be a potential, $D$ a finite set of vertices of $\mathcal T$ with $0\in D$, and $\gamma$ a real number not in $2\pi\Z$. Then $0<E_D^V|h(0)|<\infty$ and
\[
\bigl|E_D^V[e^{i\gamma h(0)}]\bigr|\ \le\ \frac{1}{2\,|\sin(\gamma/2)|\,E_D^V|h(0)|}.
\]
\steps{Q9}
\end{lemma}

\begin{proof}
Let $f(j):=\mu_D^V(h(0)=j)$. The graph $\mathcal T$ is connected and locally finite, $D$ is finite and not all of $\mathcal T$, and $V$ is convex and even with $\sum_ke^{-V(k)}<\infty$. So $f$ is positive and log-concave by~\cite[Lemma~3.10]{Q17}, and even and
non-increasing in $|j|$ by~\cite[Corollary~3.11]{Q17}; the log-concavity of one height is due to Sheffield~\cite[Lemma~8.2.4]{She05} (see also~\cite[Proposition~7.1]{CPST} for graph homomorphisms). Since $f>0$, $E_D^V|h(0)|>0$; it is finite by Lemma~\ref{upp:lem-exist}. By~\cite[Lemma~4.14]{Q17} the left side is at most $f(0)/|\sin(\gamma/2)|$, and by~\cite[Lemma~4.15]{Q17}
$f(0)\le1/(2E_D^V|h(0)|)$.
\steps{Q9}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:domination}]
Put $\gamma:=2\pi l/q$ and $W:=W_{K,\boldsymbol a}$, and apply Lemmas~\ref{upp:lem-torus} and~\ref{upp:lem-pinning} to $\Gamma=\Gamma_D$ and $o=0$; here $0\ne g$ because $0\in D$. Then
\begin{align*}
0\le m^{(l)}(K')&\le\langle\cos(l\theta_0)\rangle^0_{D,\mathcal T,W}&&\mbox{(Lemma~\ref{upp:lem-diagonal})}\\
&=\langle\cos(l(\theta_0-\theta_g))\rangle_{\Gamma_D,W}&&\mbox{(Lemma~\ref{upp:lem-contract}(a))}\\
&\le\langle\cos(l(\theta_0-\theta_g))\rangle_{\Gamma_D,U_R}&&\mbox{(Lemma~\ref{upp:lem-weight})}\\
&=\mathrm{av}\,F_\gamma/\mathrm{av}\,F_0\ \le\ \textstyle\int F_\gamma\big/\int F_0&&\mbox{(Lemmas~\ref{upp:lem-torus}(b) and~\ref{upp:lem-pinning})}\\
&=E_D^{V_R}[\cos(\gamma h(0))]&&\mbox{(Lemmas~\ref{upp:lem-torus}(a) and~\ref{upp:lem-contract}(b))}.
\end{align*}
Since $l\notin q\Z$, $\gamma\notin2\pi\Z$. The function $V_R$ is a potential by Lemma~\ref{upp:lem-reference}, and Lemma~\ref{upp:lem-oneheight} with $V=V_R$ gives the last inequality of~\eqref{upp:eq-domination}.
\steps{Q10}
\end{proof}

\subsection{The delocalisation theorem and the criterion}\label{upp:sec-criterion}

Proposition~\ref{prop:domination} shows that the magnetisation vanishes if the mean absolute height at the origin is unbounded over finite sets $D$. This is where we use the delocalisation theorem of the companion paper~\cite[Theorem~\ConvexThm]{Convex}. We quote it as it is stated there.

\begin{theorem}[{Delocalisation on the triangular lattice; \cite[Theorem~\ConvexThm]{Convex}}]\label{hyp:deloc}
Let $\mathcal T$ be the triangular lattice: its vertex set is $\Z^2$, and $x$ is adjacent to $x\pm(1,0)$, $x\pm(0,1)$ and $x\pm(1,-1)$. Let $V:\Z\to[0,\infty)$ be even and convex, with $V(0)=0$, $V(1)>0$ and
$\sum_ke^{-V(k)}<\infty$, and suppose that
\begin{equation}\label{upp:eq-secdiff}
V(k+1)-2V(k)+V(k-1)\ \le\ \log2\qquad\text{for every }k\ge0 .
\end{equation}
For a finite set $D$ of vertices let $E_D$ be the mean of the law of the height functions $h:\Z^2\to\Z$ with $h=0$ off $D$ and weight $\prod e^{-V(h(x)-h(y))}$, the product over the edges $xy$ of $\mathcal T$ with at least one end in $D$. Then
\[
\sup_D\,E_D|h(x)|=\infty\qquad\text{for every vertex }x,
\]
the supremum over all finite sets $D$ of vertices.
\steps{S1}
\end{theorem}

In the terms of Definition~\ref{def:heights}, the function $V$ of the theorem is a potential with~\eqref{upp:eq-secdiff}, and $E_D$ is $E_D^V$. The theorem is proved in~\cite{Convex} and not here; Table~\ref{tab:deps} shows which statements rest on it. For shift-invariant planar graphs of maximum degree three, delocalisation for convex symmetric potentials with $V(\pm1)\le V(0)+\log2$ is a theorem of Lammers~\cite[Theorem~2.5]{Lam20}; the triangular lattice has degree six, and~\eqref{upp:eq-secdiff} asks instead for a bound on every second difference. For height functions dual to a class of spin models that includes the XY and Villain models, delocalisation on periodic planar graphs at all sufficiently low spin temperatures, with no explicit threshold, is~\cite[Theorem~5.4]{vELdual}, which rests on the theorem of Lammers. On the triangular lattice, delocalisation of Lipschitz height functions is known for certain weights~\cite{GL23}, and for the uniform law on the height functions that change by at most $M$ along each edge, for every integer $M\ge1$, by~\cite[Theorem~3.3 and Proposition~5.11(iv)]{Convex}; see also~\cite{GHZ25} for the loop $O(n)$ model and~\cite{Lis19} for related height functions. The condition~\eqref{upp:eq-secdiff} says that the potential is nowhere sharply curved. For the height potential of a reference it is a condition on three consecutive
coefficients. At $k=0$ the second difference is $2V_R(1)$, because $V_R$ is even, and~\eqref{upp:eq-secdiff} becomes the \emph{slope condition}
\begin{equation}\label{upp:eq-slope}
2\,r(1)^2\ \ge\ r(0)^2 ;
\end{equation}
for $k\ge1$ it becomes the \emph{curvature condition}
\begin{equation}\label{upp:eq-curv}
2\,r(k-1)\,r(k+1)\ \ge\ r(k)^2\qquad\text{for every }k\ge1 .
\end{equation}

\begin{proposition}[No magnetisation from a certified reference]\label{prop:criterion}
Let $q\ge3$, $K>0$, $a_j\ge0$ for $2\le j\le q/2$, and let $R$ be a reference with coefficients $r$ such that the convolution condition~\eqref{upp:eq-conv} holds for $(q,K,\boldsymbol a;R)$ and $r$ satisfies the slope condition~\eqref{upp:eq-slope} and the
curvature condition~\eqref{upp:eq-curv}. Then, by the delocalisation theorem of~\cite{Convex} (Theorem~\ref{hyp:deloc}), for every $0<K'\le K$, every Gibbs state $\mu$ of the pure model at $K'$, every site $x$ and every integer $l\notin q\Z$,
\[
\mu(e^{il\theta_x})=0 ,
\]
and every one-site marginal of $\mu$ is uniform on $\Z_q$.
\steps{Q11}
\end{proposition}

The proof lets $D$ vary in Proposition~\ref{prop:domination}, and then passes from the state with boundary condition $0$ to an arbitrary Gibbs state: among all boundary conditions, the boundary condition $0$ gives the largest magnetisation.

\begin{proof}
By Lemma~\ref{upp:lem-reference}, $V_R$ is a potential. We check~\eqref{upp:eq-secdiff}. At $k=0$ the second difference is $2V_R(1)=-2\log(r(1)/r(0))\le\log2$ by~\eqref{upp:eq-slope}, and for $k\ge1$ it is
\[
\log\frac{r(k)^2}{r(k-1)\,r(k+1)}\ \le\ \log2
\]
by~\eqref{upp:eq-curv}. So Theorem~\ref{hyp:deloc} applies to $V_R$ at the vertex $0$: $\sup_DE_D^{V_R}|h(0)|=\infty$. A set $D$ that does not contain $0$ contributes $0$ to the supremum; so there are finite sets $D\ni0$ with $E_D^{V_R}|h(0)|$ as large as we like. The number
$m^{(l)}(K')$ in~\eqref{upp:eq-domination} does not depend on $D$, hence $m^{(l)}(K')=0$. By~\cite[Corollary~4.19(a$'$)]{Q17}, $|\mu(e^{il\theta_x})|\le m^{(l)}(K')=0$. For the one-site marginals we invert the Fourier transform on $\Z_q$: for $d\in\Z_q$,
\[
\mu(n_x=d)=\frac1q\sum_{l=0}^{q-1}\mu(e^{il\theta_x})\,e^{-2\pi ild/q}=\frac1q ,
\]
since only the term $l=0$ is not zero. (Conversely, if the marginal at $x$ is uniform, then $\mu(e^{il\theta_x})=0$ for every $l\notin q\Z$.)
\steps{Q11}
\end{proof}
\space%
\section{The certificates, and the absence of magnetisation}\label{upp:sec-certificates}

This section shows that the clock model with $q\ge11$ has no magnetisation at any coupling up to an explicit value $K_{\mathrm{hi}}(q)$ (Theorem~\ref{thm:nomag}); for $11\le q\le30$ the proof uses the delocalisation theorem~\cite[Theorem~\ConvexThm]{Convex} (Theorem~\ref{hyp:deloc}). For $11\le q\le30$ we apply the criterion of Proposition~\ref{prop:criterion}, and what remains to be done is to exhibit, for each of these twenty values of
$q$, a coupling, harmonics and a reference that satisfy its three conditions. For $q\ge31$ the statement is taken from~\cite{Q17}. The one idea is that all three conditions can be reduced to finitely many strict inequalities between explicit numbers, which are then certified in ball arithmetic (library python-flint~\cite{pyflint}, an interface to FLINT~\cite{FLINT}, whose ball arithmetic is Arb~\cite{Joh17}): the
convolution condition is finite as it stands, and the curvature condition, which asks something for every $k\ge1$, is reduced to finitely many $k$ by the geometric tail of the Poisson factor. The difficulty is that the conditions pull in opposite directions. The slope condition asks that the coefficients
$r$ be spread out; the convolution condition asks that the periodised coefficients fit inside the clock weight, which gets narrower as $K$ grows. The quantitative form of this conflict is Proposition~\ref{rem:q10}, which also shows why the method stops at $q=11$. The section ends with a consequence of the absence of magnetisation: the correlations tend to zero (Corollary~\ref{cor:decay}).

\subsection{The couplings, the references and the harmonics}\label{upp:sec-data}

The curvature condition asks something for every $k\ge1$. We first show how all but finitely many $k$ are disposed of, because an index $k_0$ that enters here is part of the data below. In terms of the ratios $r(k)/r(k-1)$, which decrease by log-concavity, the condition says that no ratio is less than half the preceding one. The Poisson factor keeps all ratios at least $s$; once they have dropped below
$2s$ the condition therefore holds for good.

\begin{lemma}[The tail of the curvature condition]\label{upp:lem-tail}
Let $R$ be a reference with coefficients $r$, let $s$ be one of its Poisson parameters $s_i$, and let $k_0\ge1$ be an integer such that
\begin{equation}\label{upp:eq-tail}
r(k_0)\le2s\,r(k_0-1)\qquad\text{and}\qquad 2\,r(k-1)\,r(k+1)\ge r(k)^2\quad\text{for }1\le k<k_0 .
\end{equation}
Then the curvature condition~\eqref{upp:eq-curv} holds for every $k\ge1$.
\steps{Q14}
\end{lemma}

\begin{proof}
Write $r=f\ast g_s$ with $f>0$ the convolution of the other factor sequences. Since $|k+1-j|\le|k-j|+1$, we have $s^{|k+1-j|}\ge s\cdot s^{|k-j|}$, hence $r(k+1)\ge s\,r(k)$ for every $k$. Let $k\ge k_0$. By log-concavity (Lemma~\ref{upp:lem-reference}) $r(k)/r(k-1)\le r(k_0)/r(k_0-1)\le2s$. So
\[
2\,\frac{r(k+1)}{r(k)}\ \ge\ 2s\ \ge\ \frac{r(k)}{r(k-1)},
\]
which is~\eqref{upp:eq-curv} at $k$.
\steps{Q14}
\end{proof}

For $11\le q\le30$ let $K_{\mathrm{hi}}(q)$ be the number in Table~\ref{upp:tab-Khi}, and for $q\ge31$ let $K_{\mathrm{hi}}(q):=4.2$. The table also lists an integer $k_0(q)$; it is the index $k_0$ with which Lemma~\ref{upp:lem-tail} is applied, and it is used for nothing else.

\begin{table}[ht]
\centering\small
\caption{The couplings $K_{\mathrm{hi}}(q)$ up to which the absence of magnetisation is shown, and the index $k_0(q)$ of the tail argument. For $q\ge31$, $K_{\mathrm{hi}}(q):=4.2$.}\label{upp:tab-Khi}
\begin{tabular}{rll@{\qquad\qquad}rll}
\toprule
$q$ & $K_{\mathrm{hi}}(q)$ & $k_0(q)$ & $q$ & $K_{\mathrm{hi}}(q)$ & $k_0(q)$\\
\midrule
11 & $2.1808$ & $2$ & 21 & $7.3883$ & $16$\\
12 & $2.5851$ & $2$ & 22 & $7.9941$ & $17$\\
13 & $3.0245$ & $2$ & 23 & $8.5522$ & $16$\\
14 & $3.4960$ & $3$ & 24 & $9.1660$ & $16$\\
15 & $4.0050$ & $3$ & 25 & $9.7933$ & $17$\\
16 & $4.5480$ & $3$ & 26 & $10.4597$ & $16$\\
17 & $5.1260$ & $4$ & 27 & $11.0750$ & $14$\\
18 & $5.7380$ & $4$ & 28 & $11.6696$ & $12$\\
19 & $6.3099$ & $6$ & 29 & $12.3092$ & $9$\\
20 & $6.7899$ & $16$ & 30 & $12.5917$ & $13$\\
\bottomrule
\end{tabular}
\end{table}

For $11\le q\le30$ let $R_q$ be the reference with the parameters $b$, $x$ and $s=s_1$ or $s=(s_1,s_2)$ of the line $q$ of Table~\ref{upp:tab-ref}, let $r_q$ be its coefficients, $K_{\mathrm{cert}}(q)$ the coupling of that line, and $\boldsymbol a(q)$ the harmonics of the line $q$ of Table~\ref{upp:tab-harm}; harmonics that are not listed are $0$. Both tables are in Appendix~\ref{upp:app-certificates}; the row $q=11$ is written out at the end of Section~\ref{upp:sec-reduction}. For
$q\le18$ there is one Poisson factor, for $q\ge19$ there are two. All entries are exact decimals and must not be rounded. The numbers $K_{\mathrm{hi}}(q)$ are the couplings $K_{\mathrm{cert}}(q)$ cut off after four decimals. Nothing is claimed about the parameters being optimal, and how they were found plays no role, because the
conditions are certified for the decimals as printed.

One more potential is needed, not for this section but for the lower bound on the two-point function (Proposition~\ref{prop:rotator}): the Bessel potential
\begin{equation}\label{upp:eq-Vkappa}
V_\kappa(k):=-\log\frac{I_k(\kappa)}{I_0(\kappa)}\quad(k\in\Z),\qquad \kappa:=2.0582154\quad\text{(exact decimal)} .
\end{equation}
The choice of $\kappa$ is explained in Section~\ref{low:sec:lower}.

\begin{proposition}[The certificates]\label{prop:certificates}
(a) \emph{Data.} For $11\le q\le30$ the harmonics satisfy $a_j\ge0$ and $2\le j\le q/2$, every Poisson parameter satisfies $2s_i<1$, and $K_{\mathrm{hi}}(q)\le K_{\mathrm{cert}}(q)$.

(b) \emph{Convolution condition.} For $11\le q\le30$ the numbers $c_n$ of~\eqref{upp:eq-cn} for $K=K_{\mathrm{cert}}(q)$, $\boldsymbol a=\boldsymbol a(q)$ and $R=R_q$ are all $>0$. So~\eqref{upp:eq-conv} holds for $(q,K_{\mathrm{cert}}(q),\boldsymbol a(q);R_q)$.

(c) \emph{Slope and curvature conditions.} For $11\le q\le30$ the coefficients $r=r_q$ satisfy~\eqref{upp:eq-slope} and~\eqref{upp:eq-curv}, the latter for every $k\ge1$.

(d) \emph{The Bessel potential.} $V_\kappa$ is a potential in the sense of Definition~\ref{def:heights}(a), and $V_\kappa(k+1)-2V_\kappa(k)+V_\kappa(k-1)\le\log2$ for every $k\ge0$.

The finitely many inequalities behind (b), (c) and the case $k=0$ of (d) are certified in ball arithmetic.
\steps{Q12, Q15, Q16, Q17}
\end{proposition}

For $k\ge1$ the inequality behind (d) is $2I_{k-1}(\kappa)I_{k+1}(\kappa)\ge I_k(\kappa)^2$. It is weaker than the printed inequality $I_{\nu-1}(x)I_{\nu+1}(x)\ge\frac{\nu}{\nu+1}I_\nu(x)^2$ of Thiruvenkatachar and Nanjundiah~\cite[(1.9)]{TN51}; we include a proof.

\subsection{Reduction to finitely many inequalities}\label{upp:sec-reduction}

The coefficients of a reference are given as a convolution of infinite sequences. To enclose them we use instead the mean of $R$ over $T$ equally spaced angles, whose error is explicitly bounded and exponentially small in $T$.

\begin{lemma}[A finite formula for the coefficients]\label{upp:lem-quadrature}
Let $R$ be a reference with $2s_i<1$ for all $i$, let $r$ be its coefficients, and put
\begin{equation}\label{upp:eq-rho}
\varrho:=e^{5x/4}\Bigl(\sum_{m\in\Z}2^me^{-m^2/(2b)}\Bigr)\prod_i\frac{1-s_i^2}{(1-2s_i)(1-s_i/2)} .
\end{equation}
For integers $T\ge2$ and $0\le k<T$ put $A_T(k):=T^{-1}\sum_{j=0}^{T-1}R(2\pi j/T)\cos(2\pi jk/T)$. Then
\begin{equation}\label{upp:eq-alias}
0\ \le\ A_T(k)-r(k)\ \le\ \varrho\,2^{k+2-T}.
\end{equation}
Moreover, for $M\ge1$,
\begin{equation}\label{upp:eq-vtail}
\Bigl|v_b(\phi)-\sum_{|m|\le M}e^{-m^2/(2b)}\cos(m\phi)\Bigr|\ \le\ \frac{2e^{-(M+1)^2/(2b)}}{1-e^{-(2M+3)/(2b)}},
\end{equation}
and, if $2e^{-(2M+3)/(2b)}<1$,
\begin{equation}\label{upp:eq-rhotail}
0\ \le\ \sum_{|m|>M}2^me^{-m^2/(2b)}\ \le\ \frac{2^{M+2}e^{-(M+1)^2/(2b)}}{1-2e^{-(2M+3)/(2b)}} .
\end{equation}
\steps{Q13}
\end{lemma}

The mean over $T$ angles returns the sum of $r(m)$ over all $m\equiv k$ modulo $T$ (the aliasing formula of the trapezoidal rule, see~\cite[(2.17)]{TW14}), and $r(m)\le\varrho\,2^{-|m|}$, because $\varrho$ is the value at the point $2$ of the generating function of $r$. The proof is in Appendix~\ref{upp:app-certificates}.

\begin{proof}[Proof of Proposition~\ref{prop:certificates}]
(a) This is read off from the tables, by exact comparison of decimals.

(b) Since $c_{q-n}=c_n$, it suffices to consider $0\le n\le q/2$, which gives between $6$ and $16$ inequalities for each $q$. Every term of~\eqref{upp:eq-cn} is an elementary function of the data except the factor $v_b$ in $R_q$, which we replace by its partial sum with $M=60$ and the error bound~\eqref{upp:eq-vtail}. Evaluated in ball
arithmetic with $1000$ bits, every enclosure lies in $(0,\infty)$. The smallest value of $\min_nc_n/c_0$ over the twenty rows is $>1.93\times10^{-12}$, at $q=19$.

(c) Let $k_0=k_0(q)$ be the integer of Table~\ref{upp:tab-Khi} and $s:=\max_is_i$. The inequalities
\begin{equation}\label{upp:eq-finitelist}
2r(1)^2>r(0)^2,\qquad 2r(k-1)r(k+1)>r(k)^2\quad(1\le k<k_0),\qquad r(k_0)<2s\,r(k_0-1)
\end{equation}
are $k_0+1$ inequalities, at most $18$ for each $q$, between the numbers $r(0),\dots,r(k_0)$. We enclose these numbers by Lemma~\ref{upp:lem-quadrature} with $T=1024$ and $M=60$, with an error below $10^{-280}$. Evaluated in ball arithmetic with $1000$ bits, all inequalities are certified. In all rows
$2r(1)^2/r(0)^2-1>1.01\times10^{-7}$, the smallest value being at $q=19$, and $2r(k-1)r(k+1)/r(k)^2-1>3.37\times10^{-2}$ for $1\le k<k_0$, the smallest value being at $q=19$, $k=1$, and $2s-r(k_0)/r(k_0-1)>9.37\times10^{-6}$, the smallest value being at $q=21$. The first inequality of~\eqref{upp:eq-finitelist} gives the slope condition, and Lemma~\ref{upp:lem-tail} gives the
curvature condition for every $k\ge1$.

(d) By~\cite[Lemma~3.3(i)--(iv)]{Q17}, $-\log I_k(\kappa)$ is finite, even, convex and strictly increasing on $k\ge0$, and $\sum_kI_k(\kappa)=e^\kappa$ (the convexity is the Tur\'an-type inequality $I_{k-1}I_{k+1}\le I_k^2$, see~\cite[(1.9)]{TN51} and~\cite[equation~(5)]{vEL}). As $V_\kappa$ differs from it by a constant, it is a potential. For $k=0$ the claim on the second difference is
$2I_1(\kappa)^2\ge I_0(\kappa)^2$. From the power series $I_k(z)=\sum_i(z/2)^{2i+k}/(i!\,(i+k)!)$ we certify in ball arithmetic
\[
2\Bigl(\frac{I_1(\kappa)}{I_0(\kappa)}\Bigr)^2-1=1.81054\ldots\times10^{-9}>0 .
\]
For $k\ge1$ no computation is needed. The claim is $2I_{k-1}(\kappa)I_{k+1}(\kappa)\ge I_k(\kappa)^2$; it follows from~\cite[(1.9)]{TN51}, since $2k/(k+1)\ge1$. We include a proof, by the method of~\cite[Section~3]{TN51}: we compare the power series of the two products, \cite[(3.5)]{TN51}, term by term. For integers $m,n\ge0$,
\[
I_m(z)I_n(z)=\sum_{i\ge0}\Bigl(\frac z2\Bigr)^{m+n+2i}B_i(m,n),
\]
\[
B_i(m,n)=\sum_{l=0}^{i}\frac1{l!\,(m+l)!\,(i-l)!\,(n+i-l)!}=\frac{\binom{m+n+2i}{i}}{(m+i)!\,(n+i)!},
\]
because the $l$-th term times $(m+i)!\,(n+i)!$ is $\binom{m+i}{i-l}\binom{n+i}{l}$, and these products sum to $\binom{m+n+2i}{i}$ by Vandermonde's identity. The pairs $(k-1,k+1)$ and $(k,k)$ have the same sum, so the same powers of $z$ and the same binomial coefficients occur, and
\[
\frac{B_i(k-1,k+1)}{B_i(k,k)}=\frac{((k+i)!)^2}{(k-1+i)!\,(k+1+i)!}=\frac{k+i}{k+i+1}\ \ge\ \frac12 .
\]
All terms are positive, and the claim follows.
\steps{Q12, Q13, Q14, Q15, Q16, Q17}
\end{proof}

\paragraph{The case $q=11$ in numbers.} The smallest $q$ shows how little room there is. The coupling is $K_{\mathrm{hi}}(11)=K_{\mathrm{cert}}(11)=2.1808$; the reference has $b=0.99040078$, $x=0.01321642$ and one Poisson factor with $s=0.25528854$, and there are two tiny harmonics, $a_3=0.0000016970$ and $a_4=0.0000002703$ (exact decimals). The convolution condition consists of the six
inequalities $c_0,\dots,c_5>0$, and the smallest of the ratios $c_n/c_0$ is $2.150\times10^{-6}$, at $n=3$. The slope condition holds with $2r(1)^2/r(0)^2-1=6.786\times10^{-7}$. Here $k_0=2$, so the curvature condition has to be checked directly at $k=1$ only, where $2r(0)r(2)/r(1)^2-1=1.127\times10^{-1}$, and the tail argument starts from
$r(2)\le2s\,r(1)$. (These three numbers are certified values rounded to four digits.) With the same reference and harmonics the convolution condition fails at $K=2.1809$, where a certified negative value $c_n/c_0=-3.844\times10^{-5}$ occurs. The coupling $2.1808$ exceeds $\kappa$ by $0.1225846$, and this difference is what leaves an interval for the intermediate
phase at $q=11$. For $q=10$ no choice of reference and harmonics that satisfies the three conditions of the criterion reaches $\kappa$ (Proposition~\ref{rem:q10}).

\subsection{No magnetisation up to \texorpdfstring{$K_{\mathrm{hi}}(q)$}{Khi(q)}}\label{upp:sec-nomag}

We can now put the pieces together. The range of $q$ splits in two: the twenty values covered by the certificates, which depend on the delocalisation theorem of~\cite{Convex}, and the values $q\ge31$, which do not.

\begin{theorem}[No magnetisation]\label{thm:nomag}
Let $q\ge11$ and $0<K\le K_{\mathrm{hi}}(q)$. Then for every Gibbs state $\mu$ of the pure model at coupling $K$, every site $x$ and every integer $l\notin q\Z$,
\[
\mu(e^{il\theta_x})=0 .
\]
Equivalently, every one-site marginal of every Gibbs state at $K$ is uniform on $\Z_q$.
\steps{Q18, Q19}
\end{theorem}

\begin{proof}
Let $11\le q\le30$. We apply Proposition~\ref{prop:criterion} with the coupling $K_{\mathrm{cert}}(q)$, the harmonics $\boldsymbol a(q)$ and the reference $R_q$. Its hypotheses are Proposition~\ref{prop:certificates}(a), (b) and (c), and it covers all couplings in $(0,K_{\mathrm{cert}}(q)]$, hence all couplings in $(0,K_{\mathrm{hi}}(q)]$.

Let $q\ge31$ and $0<K\le4.2$. By~\cite[Theorem~1.2(i$'$)]{Q17} the claim holds for $q\ge17$ and $0<K\le K^*(q)$, where $K^*(q)$ is the value of any row for this $q$ in~\cite[Table~1]{Q17}. The rows ``$26\le q\le1101$'' and ``$q\ge1090$'' of that table have $K^*=4.2$, and together they cover every $q\ge31$; for $1090\le q\le1101$ both apply, with the same value.

For any $q$, the one-site marginal of $\mu$ at $x$ is uniform on $\Z_q$ if and only if $\mu(e^{il\theta_x})=0$ for every integer $l\notin q\Z$, by Fourier inversion on $\Z_q$.
\steps{Q18, Q19}
\end{proof}

Absence of magnetisation in every Gibbs state has a consequence for the correlations: they tend to zero, uniformly over the Gibbs states.

\begin{corollary}[Correlations tend to zero]\label{cor:decay}
Let $q\ge11$, let $l\notin q\Z$ be an integer, and for integers $r\ge0$ put $\rho_r=\rho_r^{(l)}:=\langle\cos(l\theta_0)\rangle^0_{\Lambda_r,\Z^2,W_{K_{\mathrm{hi}}(q),0}}$, the value at the coupling $K_{\mathrm{hi}}(q)$. Then $\rho_r$ is non-increasing in $r$ and
$\rho_r\to0$ as $r\to\infty$. For every $0<K\le K_{\mathrm{hi}}(q)$, every Gibbs state $\mu$ at $K$, every integer $r\ge0$ and all sites $x,y$ with $|x-y|_\infty>r$,
\begin{equation}\label{upp:eq-decay}
\bigl|\mu\bigl(e^{il(\theta_x-\theta_y)}\bigr)\bigr|\ \le\ \rho_r ,
\end{equation}
and $0\le\langle\cos(l(\theta_x-\theta_y))\rangle^{\mathrm{free}}\le\langle\cos(l(\theta_x-\theta_y))\rangle^0\le\rho_r$. More generally, $|\mu(e^{il\theta_x}F)|\le\rho_r$ for every measurable complex function $F$ of the spins off $x+\Lambda_r$ with $|F|\le1$.
\end{corollary}

\begin{proof}
By~\cite[Proposition~E.4(d)]{Q17}, $\rho_r$ is non-increasing with limit $m^{(l)}(K_{\mathrm{hi}}(q))$, and $\langle\cdot\rangle^0$ is a Gibbs state. So the limit is $0$ by Theorem~\ref{thm:nomag}, which includes the coupling
$K_{\mathrm{hi}}(q)$.

Let $0<K\le K_{\mathrm{hi}}(q)$ and $\Lambda:=x+\Lambda_r$. For a configuration $\theta'$ let $\langle\cdot\rangle^{\theta'}_\Lambda$ be the expectation at the coupling $K$ in $\Lambda$ with the spins off $\Lambda$ fixed to $\theta'$. The boundary terms are $K\cos(\theta_u-\theta'_w)$, with a
phase, and for $\theta'=0$ the phase is absent. Phases cannot raise the mean of a cosine: by~\cite[Lemma~E.6]{Q17}, for every real $\alpha$,
\[
\langle\cos(l\theta_x-\alpha)\rangle^{\theta'}_\Lambda\ \le\ \langle\cos(l\theta_x)\rangle^0_\Lambda\ \le\ \rho_r .
\]
The second inequality holds because the middle term is the value for $\Lambda_r$ and the site $0$, by translation, and is non-decreasing in $K$~\cite[Proposition~E.4(b)]{Q17}. With $\alpha$ the argument of $\langle e^{il\theta_x}\rangle^{\theta'}_\Lambda$ (any $\alpha$ if this number is $0$) we get
$|\langle e^{il\theta_x}\rangle^{\theta'}_\Lambda|\le\rho_r$ for every $\theta'$. If $F$ is measurable and depends only on the spins off $\Lambda$, and $|F|\le1$, the DLR equation for $\Lambda$ gives
\[
|\mu(e^{il\theta_x}F)|=\Bigl|\int\mu(d\theta')\,F(\theta')\,\langle e^{il\theta_x}\rangle^{\theta'}_\Lambda\Bigr|\ \le\ \rho_r .
\]
If $|x-y|_\infty>r$, then $y\notin\Lambda$, and $F=e^{-il\theta_y}$ gives~\eqref{upp:eq-decay}. For $\mu=\langle\cdot\rangle^0$, whose two-point function is real, \eqref{upp:eq-decay} is the last of the three inequalities for the two named states;
the first two are~\cite[Proposition~E.4(a),~(e)]{Q17}.
\end{proof}

The proof uses no translation invariance of $\mu$, and the bound is uniform in $\mu$, in $K\le K_{\mathrm{hi}}(q)$ and in the sites. Since $e^{il\theta_x}$ depends on $l$ modulo $q$ only, the full strength for a fixed $q\ge11$ is
\[
\sup_{0<K\le K_{\mathrm{hi}}(q)}\ \sup_{\mu}\ \max_{1\le l\le q-1}\ \sup_{|x-y|_\infty>r}\bigl|\mu\bigl(e^{il(\theta_x-\theta_y)}\bigr)\bigr|\ \le\ \max_{1\le l\le q-1}\rho_r^{(l)}\ \longrightarrow\ 0\qquad(r\to\infty),
\]
the second supremum over all Gibbs states $\mu$ at $K$. Corollary~\ref{cor:decay} gives no rate, and it does not say that there is only one Gibbs state. The ingredients are known. The comparison of boundary conditions goes back to~\cite[Proposition~1]{MMSP78} for rotators
and is contained in~\cite[Lemma~3.1]{Pfi82}; by~\cite[Corollary~3.2]{Pfi82} the state $\langle\cdot\rangle^0$ is extremal and its correlations bound those of every Gibbs state. That its two-point function tends to $m^{(l)}(K)^2$ is~\cite[Lemma~5.6]{Rot}, and for $q\ge17$, $l=1$ and $3.2175354\le K\le K^*(q)$ the convergence to $0$, in the
states $\langle\cdot\rangle^0$ and $\langle\cdot\rangle^{\mathrm{free}}$, is~\cite[Corollary~1.10(c)]{Rot}; its proof gives this for all $0<K\le K^*(q)$, as is noted there.
\space%
\section{The lower bound: no exponential decay above $\kappa$}\label{low:sec:lower}

This section shows, by means of the delocalisation theorem~\cite[Theorem~\ConvexThm]{Convex} (Theorem~\ref{hyp:deloc}), that at every coupling $K\ge\kappa$, with $\kappa=2.0582154$ the exact decimal of~\eqref{upp:eq-Vkappa}, and for every $q\ge2$, the two-point function of the
clock model is at least $1/(8|x|_\infty)$ at every site $x\ne0$. The clock model enters only at the very
end: by Ginibre's inequalities~\cite{Gin70} its correlations are at least those of the plane rotator at the same coupling, so it is enough to bound the
rotator from below. The one idea is to use a subgraph of $\Z^2$ on which the rotator is dual to a height function on the
\emph{triangular} lattice, where the delocalisation theorem of~\cite{Convex} (Theorem~\ref{hyp:deloc}) applies. The subgraph is the brick wall: $\Z^2$ with every second
vertical edge removed. (Removing edges, by Ginibre's inequalities, in order to obtain a graph with a better dual is the device of~\cite[Section~5, Lemma~16]{vEL}; the brick wall is used in the same way in the proof of~\cite[Corollary~\ConvexCor]{Convex}.) Removing edges can only lower the correlations of the rotator, so what is shown on the brick wall holds on
$\Z^2$. The difficulty is the way back, from a statement about integer heights (their mean modulus is unbounded) to a statement about
angles (a certain sum of correlations diverges). It is made through the loops of van Engelenburg and Lis~\cite{vEL}, as in the posted
paper~\cite{Q17}.

\paragraph{The rotator.} For a finite graph $G$ and $\beta>0$ let $\langle\cdot\rangle_{G,\beta}$ be the expectation for angles
$\theta_x\in\R/2\pi\Z$ at the vertices of $G$ with density proportional to $\prod_{xy}\exp(\beta\cos(\theta_x-\theta_y))$, the product
running over the edges of $G$. On $\Z^2$ we write $\langle\cos(\theta_x-\theta_y)\rangle_{\Z^2,\beta}$ for the supremum of
$\langle\cos(\theta_x-\theta_y)\rangle_{G,\beta}$ over the finite subgraphs $G$ of $\Z^2$ containing $x$ and $y$. By \cite[Lemma~3.1]{Q17} this is also the limit as $G$ increases to $\Z^2$, and
it is invariant under translations, quarter turns, and the reflections in the axes and the diagonals. By Ginibre's inequalities~\cite{Gin70}, in the form of
\cite[Proposition~E.4(g)]{Q17}, the correlations $\langle\cos(\theta_x-\theta_y)\rangle_{G,\beta}$ are non-negative and non-decreasing in
$\beta$ and in $G$. A finite \emph{set} of sites, when used as a graph, carries all edges of $\Z^2$ between its points. We write $|x|_1$ and
$|x|_\infty$ for the usual norms and $|x|$ for the Euclidean one.

The main result of this section on the rotator is the following. Its proof, and the proofs of all later statements of this section that use
Proposition~\ref{low:prop:unbounded}, rest on the delocalisation theorem~\cite[Theorem~\ConvexThm]{Convex} (Theorem~\ref{hyp:deloc}).

\begin{proposition}[The rotator bound]\label{prop:rotator}
Let $\beta\ge\kappa$ and let $v\ne0$ be a point of $\Z^2$. Then
\[
\langle\cos(\theta_0-\theta_v)\rangle_{\Z^2,\beta}\ \ge\ \frac1{8|v|_\infty}.
\]
\steps{Q31-B}
\end{proposition}

This bound is contained in~\cite[Corollary~\ConvexCor(c)]{Convex}, which has it for all pairs of distinct sites and every coupling $K\ge K_0$, where $K_0=2.05821539\ldots$ is the solution of $2I_1(K)^2=I_0(K)^2$ and $\kappa$ is $K_0$ rounded up. There it is deduced from the delocalisation theorem by
quoting~\cite[Propositions~3 and~9 and Theorem~1]{vEL}, the last of which is a dichotomy for the rotator on $\Z^2$. Of these three the proof below quotes only Proposition~3; it follows the arguments behind the other two.

\paragraph{Where the constants come from.} The delocalisation theorem asks that the second differences of the potential be at most
$\log2$. The potential dual to the rotator at coupling $\beta$ is $-\log I_k(\beta)$ up to a constant, with $I_k$ the modified Bessel function. For
$k\ge1$ its second differences are at most $\log2$ at every coupling, by the comparison of power series in the proof of Proposition~\ref{prop:certificates}(d), which uses no property of $\kappa$. At $k=0$ the condition reads $2I_1(\beta)^2\ge I_0(\beta)^2$. The ratio $I_1(\beta)/I_0(\beta)$ is the mean of $\cos\theta$ for the density proportional to $e^{\beta\cos\theta}$; its derivative is the variance of
$\cos\theta$, so it increases with $\beta$. The number $\kappa$ is
the solution of $2I_1^2=I_0^2$ rounded up in the seventh decimal: in ball arithmetic $2I_1^2-I_0^2$ is certified to be positive at $2.0582154$ and negative at
$2.0582153$, so the solution lies between the two (it is the number $K_0$ of~\cite[Proposition~5.11(iii)]{Convex}), and the condition holds for every $\beta\ge\kappa$. (The proof uses it at $\beta=\kappa$ only.) At $2.0582153$ the condition at $k=0$ fails, and the delocalisation theorem does not apply to this potential. This does not decide whether the dual heights are bounded in mean at $2.0582153$, and it says nothing about two-point functions of the rotator or of the clock model at that coupling; the theorem gives a sufficient condition only. The number $8$ is geometric: the sphere $\{|w|_1=2n\}$ has $8n$ points, and the point $(n,n)$ carries at least its share of
a sum that is at least $1$; the sphere $\{|w|_1=2n-1\}$, with $8n-4$ points, serves the points off the even sublattice in the same way.
In~\cite{Q17} the same constant $\kappa$ appears, but there the lower bound starts only at $3.2175354=\kappa+1.1593200$: the comparison graph used
there keeps all edges of $\Z^2$, and part of the coupling is spent on them. The brick wall needs no such splitting (an uneven splitting of the coupling is used in~\cite{AHPS} for the integer-valued Gaussian field, and a construction with two couplings in~\cite[Appendix~A]{DG23}).

The proof is a chain of six stages.
\begin{center}
\begin{tabular}{@{}p{0.33\linewidth}p{0.61\linewidth}@{}}
\toprule
stage & purpose\\
\midrule
\raggedright the brick wall and its pieces (Lemmas~\ref{low:lem:wall}, \ref{low:lem:pieces}) & a subgraph of $\Z^2$ whose faces form the triangular lattice, cut into finite plane graphs\\[2pt]
\raggedright heights on the pieces (Lemmas~\ref{low:lem:dual}, \ref{low:lem:mono}, Proposition~\ref{low:prop:unbounded}) & the delocalisation theorem makes the dual heights of the rotator unbounded in mean along the pieces\\[2pt]
\raggedright loops (Lemmas~\ref{low:lem:loops}, \ref{low:lem:winding}, \ref{low:lem:moments}) & the height of a face is a winding number, controlled by loop pieces that cross from one half of the axis to the other\\[2pt]
\raggedright the divergent sum (Proposition~\ref{low:prop:divergent}) & rotator correlations between the two halves of the axis have an infinite sum\\[2pt]
\raggedright boundary sums (Lemma~\ref{low:lem:LR}, Proposition~\ref{low:prop:boundary}) & no finite set can have a boundary sum below $1$, or the correlations would decay exponentially\\[2pt]
\raggedright reflections (Lemmas~\ref{low:lem:refl}, \ref{low:lem:diagonal} and the end of the proof) & from a sum over a sphere to a bound at each point\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The brick wall}\label{low:ssec:wall}

Let $H$ be the subgraph of $\Z^2$ with all vertices, all horizontal edges, and the vertical edge $\{(i,j),(i,j+1)\}$ exactly when $i+j$ is
even. Its faces are bricks of width $2$ and height $1$, and consecutive rows are shifted by one unit (Figure~\ref{fig:wall}). For
$(a,b)\in\Z^2$ put
\[
F[a,b]\ :=\ (2a+b,\,2a+b+2)\times(b,\,b+1),
\]
an open rectangle. Recall that $\mathcal T$ is the triangular lattice in the form used throughout: the vertex set is $\Z^2$ and the neighbours of
$x$ are $x\pm e_1$, $x\pm e_2$ and $x\pm(e_1-e_2)$. The next lemma says that the dual of the brick wall is $\mathcal T$.
\begin{figure}[ht]
\centering
\includegraphics{fig_wall.pdf}
\caption{(a) The brick wall $H$ in the window $[-4,6]\times[-2,3]$: all horizontal edges, and the vertical edges $\{(i,j),(i,j+1)\}$ with $i+j$ even (solid); the vertical edges of $\Z^2$ that are left out are dotted. Each brick $F[a,b]$ that lies in the window carries the label $(a,b)$ at its centre $(2a+b+1,b+\tfrac12)$. The brick $F[0,0]$ is shaded dark, its six neighbours light; the dashed segments from its centre to theirs are edges of the triangular lattice $\mathcal T$. (b) The piece $B_1$, formed by the edges on the boundaries of the nine bricks $F[a,b]$ with $(a,b)\in D_1$.}\label{fig:wall}
\end{figure}

\begin{lemma}[The dual of the brick wall is the triangular lattice]\label{low:lem:wall}
\emph{(a)} The faces of $H$ are exactly the rectangles $F[a,b]$, $(a,b)\in\Z^2$, each occurring once.
\emph{(b)} $F[a,b]$ and $F[a',b']$ share a unit edge if and only if $(a,b)$ and $(a',b')$ are neighbours in $\mathcal T$, and then they share exactly one; the
six unit sides of $F[a,b]$ lie on its six neighbours, one on each.
\emph{(c)} Every vertex of $H$ has degree $3$.
\steps{Q20}
\end{lemma}
\begin{proof}
All horizontal edges belong to $H$, so every line $y=j$ with $j$ an integer lies in $H$. In the strip $b<y<b+1$ the vertical edges stand at the
abscissae $i\equiv b\pmod 2$, at distance $2$ from each other, and no horizontal edge meets the strip. So the faces in this strip are the
rectangles $(i,i+2)\times(b,b+1)$ with $i-b$ even, and $i=2a+b$ for a unique integer $a$. This is (a).

The left and right sides of $F[a,b]$ lie on $F[a-1,b]$ and $F[a+1,b]$. Put $i=2a+b$. The top of $F[a,b]$ consists of the unit edges
$[i,i+1]\times\{b+1\}$ and $[i+1,i+2]\times\{b+1\}$. The rectangles of the strip above have left ends $i'\equiv b+1\pmod2$, so these two
edges lie on the rectangles with $i'=i-1$ and $i'=i+1$, which are $F[a-1,b+1]$ and $F[a,b+1]$. By the same count downwards, the two bottom
edges lie on $F[a,b-1]$ and $F[a+1,b-1]$. The six indices found are $(a,b)\pm e_1$, $(a,b)\pm e_2$, $(a,b)\pm(e_1-e_2)$, the neighbours of
$(a,b)$ in $\mathcal T$. This is (b).

At the vertex $(i,j)$ the upward edge is present if and only if $i+j$ is even, and the downward edge if and only if $i+j-1$ is even. So
exactly one of the two is present; with the two horizontal edges this gives (c).
\steps{Q20}
\end{proof}

We work on finite pieces of the wall. For $N\ge1$ let $D_N:=\{-N,\dots,N\}^2$, a finite set of vertices of $\mathcal T$; let $Y_N$ be the union of the
closures of the bricks $F[a,b]$ with $(a,b)\in D_N$; and let $B_N$ be the graph formed by all edges of $H$ that lie on the boundary of a brick
$F[a,b]$ with $(a,b)\in D_N$. The next lemma says that $B_N$ is a plane graph of the kind duality needs.

\begin{lemma}[The pieces]\label{low:lem:pieces}
For every $N\ge1$, $B_N$ is a finite connected subgraph of $H$, hence of $\Z^2$, and it contains the boundary of $F[0,0]$. Its bounded faces are
exactly the bricks $F[a,b]$ with $(a,b)\in D_N$. Every other face of $H$ lies in the unbounded face of $B_N$, which is $\R^2\setminus Y_N$.
\steps{Q21}
\end{lemma}

The union $Y_N$ is a stack of $2N+1$ overlapping rows, so every horizontal line meets it in an interval or not at all; this is why it has
no holes. The proof is in Appendix~\ref{low:app:pieces}.

\subsection{The heights on the pieces are unbounded in mean}\label{low:ssec:heights}

On a finite connected plane graph the partition function of the rotator is also that of an integer-valued height function on the faces
\cite[Proposition~3.2]{Q17}; this duality is classical~\cite{JKKN77,Sav80}, see also~\cite{Dub11} and~\cite[Section~2]{vEL}. If $h$ is $0$ on the unbounded face, its law has weight $\prod_eI_{h(u_e)-h(u'_e)}(\beta)$, with $u_e,u'_e$ the faces on the two sides of the edge $e$. We use this
at $\beta=\kappa$, where the potential is the Bessel potential $V_\kappa$ of~\eqref{upp:eq-Vkappa}.
By Proposition~\ref{prop:certificates} this is a potential in the sense of Definition~\ref{def:heights}, and all its second differences are
at most $\log2$. For a finite set $D$ of vertices of $\mathcal T$ and a potential $V$, $\mu^V_D$ is the height law of
Definition~\ref{def:heights}: heights on $D$, zero off $D$, with weight $\prod\exp(-V(h(x)-h(y)))$ over the edges $xy$ of $\mathcal T$ that have at least one end in
$D$; $E^V_D$ is its mean.

\begin{lemma}[The dual heights of a piece]\label{low:lem:dual}
Let $h$ be the dual height function of the rotator on $B_N$ at coupling $\kappa$, with $h=0$ on the unbounded face. When the brick $F[a,b]$ is given
the name $(a,b)$, the law of $h$ on $D_N$ is $\mu^{V_\kappa}_{D_N}$.
\steps{Q22}
\end{lemma}
\begin{proof}
$B_N$ is a finite connected plane graph (Lemma~\ref{low:lem:pieces}). By \cite[Proposition~3.2]{Q17} the law of $h$ is proportional to the
product, over the edges $e$ of $B_N$, of $I_{h(u)-h(u')}(\kappa)$, where $u,u'$ are the faces beside $e$ and $h=0$ on the unbounded face, which
contains all bricks outside $D_N$. Every edge of $B_N$ has a brick of $D_N$ beside it; every unit side of a brick of $D_N$ is an edge of
$B_N$; and two bricks share at most one edge, and share one if and only if they are neighbours in $\mathcal T$ (Lemma~\ref{low:lem:wall}). So the edges of $B_N$ correspond one to one to
the edges of $\mathcal T$ that have at least one end in $D_N$, and each contributes the factor $I_k(\kappa)=I_0(\kappa)e^{-V_\kappa(k)}$, with $k$ the
difference of the heights.
\steps{Q22}
\end{proof}

The delocalisation theorem gives large mean heights on \emph{some} finite sets $D$, about whose shape it says nothing. To have them on the pieces we
need monotonicity in the volume. It follows from the absolute-value FKG inequality of van Engelenburg and Lis~\cite[Proposition~3]{vEL}, an inequality of the type of Fortuin, Kasteleyn and Ginibre~\cite{FKG71}: heights conditioned to vanish on
part of the volume are smaller in modulus. Such an inequality was obtained for a class of potentials by Lammers and Ott~\cite[Theorem~2.8]{LO21}, and the proof of~\cite[Proposition~3]{vEL} rests on their theorem. The printed proof of~\cite[Theorem~2.8]{LO21} uses, in one reduction, a theorem that is stated for measures on $\{0,1\}^E$; the form needed for integer heights is proved in~\cite[Remark~3.9 and Lemmas~B.4, B.6]{Q17}.

\begin{lemma}[Monotonicity in the volume]\label{low:lem:mono}
Let $D$ be a finite set of vertices of $\mathcal T$ and let $N$ be such that $D\subset D_N$. Then
$E^{V_\kappa}_D|h(0)|\le E^{V_\kappa}_{D_N}|h(0)|$.
\steps{Q23}
\end{lemma}
\begin{proof}
Write $E_D,E_{D_N}$ for the two means, $\mu_D,\mu_{D_N}$ for the laws, and $D':=D_N\setminus D$. If $D'$ is empty there is nothing to show. The edges of $\mathcal T$ that
meet $D_N$ but not $D$ have both ends off $D$, so on the event $\{h=0\text{ on }D'\}$ they contribute the factor $1$. Hence $\mu_D$ is the law
$\mu_{D_N}$ conditioned on $\{h=0\text{ on }D'\}$, an event of positive probability since every height configuration on $D_N$ has positive weight. The set $D$ may
have holes; this is a statement about conditioning and needs no geometry.

By Lemma~\ref{low:lem:dual}, $\mu_{D_N}$ is the law of the dual height function of the rotator on $B_N$ at coupling $\kappa$. For this law we use
Proposition~3 of~\cite{vEL} (absolute-value FKG; it rests on~\cite[Theorem~2.8]{LO21}): for a finite planar graph with one coupling $\beta>0$ and height $0$ on the outer face,
$\E[\Phi(|h|)\Psi(|h|)]\ge\E[\Phi(|h|)]\,\E[\Psi(|h|)]$ for all non-negative increasing functions $\Phi,\Psi$. Apply it to
$F:=\min(|h(0)|,M)$ with $M\ge1$ and to the indicator of the event $A:=\{|h|\text{ is not identically }0\text{ on }D'\}$; both are increasing functions of $|h|$. This gives
$E_{D_N}[F\mathbf 1_A]\ge E_{D_N}[F]\,\mu_{D_N}(A)$, so
\[
E_D[F]\ =\ \frac{E_{D_N}[F\mathbf 1_{A^c}]}{\mu_{D_N}(A^c)}\ =\ \frac{E_{D_N}[F]-E_{D_N}[F\mathbf 1_A]}{1-\mu_{D_N}(A)}\ \le\ E_{D_N}[F].
\]
Let $M\to\infty$.
\steps{Q23}
\end{proof}

\begin{proposition}[Unbounded heights on the pieces]\label{low:prop:unbounded}
Let $\E_{B_N}|h(0)|$ be the mean modulus of the height of the brick $F[0,0]$ under
the dual height function of the rotator on $B_N$ at coupling $\kappa$. Then $\sup_N\E_{B_N}|h(0)|=\infty$.
\steps{Q24}
\end{proposition}
\begin{proof}
$V_\kappa$ is a potential whose second differences are at most $\log2$ (Proposition~\ref{prop:certificates}). So by the delocalisation theorem
of~\cite{Convex}, applied at the vertex $0$, there are finite sets $D$ with $E^{V_\kappa}_D|h(0)|$ as large as we like. Each of them is contained in
some $D_N$, and by Lemmas~\ref{low:lem:mono} and~\ref{low:lem:dual}
$E^{V_\kappa}_D|h(0)|\le E^{V_\kappa}_{D_N}|h(0)|=\E_{B_N}|h(0)|$.
\steps{Q24}
\end{proof}

\subsection{From heights to loops}\label{low:ssec:loops}

We now return from heights to angles, by the loop representation of van Engelenburg and Lis~\cite{vEL} in the form given in
\cite[Section~3.6]{Q17}. Let $G$ be a finite graph with coupling $\kappa$ on every edge. A \emph{current} assigns to each directed
edge $(v,v')$ an integer $n(v,v')\ge0$; it is sourceless if at every vertex as much flows in as out. Its weight is
\begin{equation}\label{low:eq:current}
w(n):=\prod_{(v,v')}\frac{(\kappa/2)^{n(v,v')}}{n(v,v')!},
\end{equation}
the product running over the directed edges. For an edge $e=vv'$ let $|n|_e:=n(v,v')+n(v',v)$. A sourceless current is resolved into loops as follows. Replace every edge $e=vv'$ by $|n|_e$ labelled copies, and choose $n(v,v')$ of them to be directed from $v$ to $v'$ and the others from $v'$ to $v$.
At every vertex as many copies come in as go out; pair the incoming copies with the outgoing ones, one to one. Following the pairs from copy to copy, one obtains a finite family $\omega$ of directed closed loops that runs through every copy exactly once. Such a family is a \emph{loop configuration}, and it has the weight
\begin{equation}\label{low:eq:loopweight}
\lambda(\omega):=\prod_v\frac1{(\deg_\omega(v)/2)!}\ \prod_e\frac{(\kappa/2)^{|n|_e}}{|n|_e!},\qquad \deg_\omega(v):=\sum_{e\ni v}|n|_e .
\end{equation}
Let $\PP_G$ and $\E_G$ be the probability and the mean on the loop configurations, for all sourceless currents $n$ on $G$, in which $\omega$ has a probability proportional to $\lambda(\omega)$. The weight is chosen so that the configurations that belong to a given $n$ have the total weight $w(n)$~\cite[Lemma~B.10]{Q17}: there are
$|n|_e!/(n(v,v')!\,n(v',v)!)$ choices of the directions at every edge and $(\deg_\omega(v)/2)!$ pairings at every vertex.
So $|n|_e$ is the number of times the loops traverse $e$, in either direction. For vertices $s\ne t$ let
$m_{s,t}=m_{s,t}(\omega)$ be the number of pieces of loops of $\omega$ that go from $s$ to $t$ without visiting $s$ or $t$ in between. If $G$ is a plane graph, let
$\mathfrak w(u)$ be the total winding of the loops of $\omega$ around the face $u$. Two facts are used; both are taken from~\cite{Q17}.

\begin{lemma}[Heights are windings, and connections are correlations]\label{low:lem:loops}
\emph{(a)} If $G$ is a finite plane graph, then $(\mathfrak w(u))_u$ has the law of the dual height function of the rotator on $G$ at coupling $\kappa$.
\emph{(b)} For every finite graph $G$ and vertices $s\ne t$,
\[
\PP_G(m_{s,t}>0)\ \le\ 2\,\langle\cos(2(\theta_s-\theta_t))\rangle_{G,\kappa}.
\]
\steps{Q25}
\end{lemma}
\begin{proof}
Part (a) is fact (R2) of \cite[Section~3.6]{Q17}, shown there for every finite planar graph. Part (b) is the left inequality of
\cite[equation~(3.4)]{Q17}, shown there for every finite graph. The two facts go back to~\cite[Proposition~7 and Lemma~8]{vEL}.
\steps{Q25}
\end{proof}

By (a), a large height at the brick $F[0,0]$ means that loops wind often around this brick. Such a loop must pass
from one half of the horizontal axis to the other, if the axis is cut between the points $(0,0)$ and $(1,0)$ below the brick. Let
\[
L_+:=\{(i,0):i\ge1\},\qquad L_-:=\{(i,0):i\le0\},\qquad L:=L_+\cup L_- .
\]

\begin{lemma}[The winding is bounded by the crossings of the axis]\label{low:lem:winding}
For $G=B_N$ and every sourceless loop configuration,
\[
|\mathfrak w(F[0,0])|\ \le\ \sum_{s\in L_+,\ t\in L_-}m_{s,t},
\]
where $m_{s,t}:=0$ if $s$ or $t$ is not a vertex of $G$.
\steps{Q26}
\end{lemma}

The proof cuts each loop at its visits to $L$ and counts signed crossings of a vertical half-line that starts inside the brick $F[0,0]$ and runs
downwards. Only passages between $L_+$ and $L_-$ contribute. It follows the proof of (3.5) in~\cite{Q17} and is given in Appendix~\ref{low:app:winding}. For cuts of general planar graphs, the observation that only the pieces joining the two halves of the cut contribute to the winding is made in the proof of~\cite[Proposition~9]{vEL}.
Figure~\ref{fig:winding} shows the half-line and one such loop. For example, with $s=(3,0)$ and $t=(-1,0)$, exactly one piece of that loop goes from $s$ to $t$ without visiting $s$ or $t$ in between, the one below the axis; so $m_{s,t}=1$, and $|\mathfrak w(F[0,0])|=1$.
(The sum of the lemma also counts the pairs that contain $(-2,0)$ or $(4,0)$; for this loop it equals $4$.)
\begin{figure}[ht]
\centering
\includegraphics{fig_winding.pdf}
\caption{The winding count of Lemma~\ref{low:lem:winding}. The brick $F[0,0]$ is shaded; the half-line $\ell$ (dashed) runs downwards from $p=(0.4,0.5)$ and meets the axis inside the edge from $(0,0)$ to $(1,0)$. The vertices of $L_-$ on the axis are open circles, those of $L_+$ filled ones. The directed loop (thick) on $H$ goes below the axis from $s=(3,0)\in L_+$ to $t=(-1,0)\in L_-$ and returns above $F[0,0]$. It winds once, clockwise, around $p$, and it has one passage from $L_+$ to $L_-$, the one below the axis.}\label{fig:winding}
\end{figure}

The mean of $m_{s,t}$ must now be bounded by a power of the probability that $m_{s,t}$ is positive. This follows from a moment bound for the number of
visits of the loops to an edge, uniform in the piece. The next lemma is, up to the constant, the case $p=2$ of Lemma~11 of~\cite{vEL}, and Lemma~3.14 of~\cite{Q17} is the analogue for the graph used there; we include a proof in the form we use, with an explicit constant. In~\cite[Lemmas~13 and~14]{vEL} the visits to an edge are split into a net flow and cancelling pairs; the proof below instead differentiates the partition function in the coupling of the edge.

\begin{lemma}[Moments of the number of crossings]\label{low:lem:moments}
Let $C_0:=(\kappa^2+\kappa)^{1/2}$. For every $N$ and all vertices $s\ne t$ of $B_N$,
\[
\E_{B_N}[m_{s,t}]\ \le\ 3C_0\,\PP_{B_N}(m_{s,t}>0)^{1/2}.
\]
\steps{Q27}
\end{lemma}

The factor $3$ is the degree of the brick wall, and $C_0^2$ bounds the second moment of the number of visits to one edge. The proof is in Appendix~\ref{low:app:moments}.

\subsection{A divergent sum of correlations}\label{low:ssec:divergent}

Putting the last two subsections together gives the divergent sum announced above. The argument is that of~\cite[Proposition~9 and Corollary~10]{vEL}, run on the brick wall; we include it. It is the only place where the unbounded heights are used.

\begin{proposition}[The divergent sum]\label{low:prop:divergent}
We have
\[
\sum_{s\in L_+,\ t\in L_-}\langle\cos(\theta_s-\theta_t)\rangle_{\Z^2,\kappa}\ =\ \infty .
\]
\steps{Q28}
\end{proposition}
\begin{proof}
Fix $N$. In the sums over $s\in L_+$, $t\in L_-$ below, the terms for which $s$ or $t$ is not a vertex of $B_N$ are omitted until the last member. By
Lemma~\ref{low:lem:loops}(a), Lemma~\ref{low:lem:winding}, Lemma~\ref{low:lem:moments} and Lemma~\ref{low:lem:loops}(b), in this order,
\begin{align*}
\E_{B_N}|h(0)|\ =\ \E_{B_N}|\mathfrak w(F[0,0])|\ &\le\ \sum_{s,t}\E_{B_N}[m_{s,t}]\ \le\ 3C_0\sum_{s,t}\PP_{B_N}(m_{s,t}>0)^{1/2}\\
&\le\ 3C_0\sum_{s,t}\bigl(2\,\langle\cos(2(\theta_s-\theta_t))\rangle_{B_N,\kappa}\bigr)^{1/2}.
\end{align*}
Lemma~12 of~\cite{vEL} states that $\langle\cos(2(\theta_s-\theta_t))\rangle_{G,\beta}\le2\,\langle\cos(\theta_s-\theta_t)\rangle_{G,\beta}^2$ on a finite graph with
one coupling (they derive it from a form of Ginibre's inequality, for which they refer to~\cite{BLU16}; see~\cite[Theorem~1.1]{BLU16}). Since $\langle\cos(\theta_s-\theta_t)\rangle_{B_N,\kappa}\ge0$, the square roots are at most $2\langle\cos(\theta_s-\theta_t)\rangle_{B_N,\kappa}$, and so
\[
\E_{B_N}|h(0)|\ \le\ 6C_0\sum_{s,t}\langle\cos(\theta_s-\theta_t)\rangle_{B_N,\kappa}\ \le\ 6C_0\sum_{s\in L_+,\ t\in L_-}\langle\cos(\theta_s-\theta_t)\rangle_{\Z^2,\kappa}.
\]
The last inequality holds because $B_N$ is a finite subgraph of $\Z^2$ (Lemma~\ref{low:lem:pieces}), the value on $\Z^2$ is the supremum over finite subgraphs,
and all terms are non-negative. The left side is unbounded in $N$ by Proposition~\ref{low:prop:unbounded}, and the right side does not depend on $N$.
\steps{Q28}
\end{proof}

This is the step at which the brick wall is left behind: from here on all statements are about $\Z^2$ with all its edges.

\subsection{Boundary sums, reflections, and the bound at every point}\label{low:ssec:refl}

The divergent sum excludes exponential decay, but by itself it says nothing about any single pair of points. The last two stages repair this, as
in Sections~3.7 and~3.8 of~\cite{Q17}. First, a correlation inequality of Lieb~\cite{Lie80} and Rivasseau~\cite{Riv80} turns the divergence into a
lower bound for the sum of the correlations over the boundary of any finite set. Then reflections compare the terms of such a sum
with each other.

For a finite set $G\subset\Z^2$ let $\partial G$ be the set of points of $G$ that have a neighbour off $G$.

\begin{lemma}[The Lieb--Rivasseau inequality; {\cite[Lemma~3.16]{Q17}}]\label{low:lem:LR}
Let $\beta>0$, let $A\subset\Z^2$ be a finite set, with all edges of $\Z^2$ between its points, and let $x\in A$ and $y\in\Z^2\setminus A$. Then
\[
\langle\cos(\theta_x-\theta_y)\rangle_{\Z^2,\beta}\ \le\ \sum_{w\in\partial A}\langle\cos(\theta_x-\theta_w)\rangle_{A,\beta}\,\langle\cos(\theta_w-\theta_y)\rangle_{\Z^2,\beta} .
\]
\end{lemma}

In words: a correlation that has to leave the set $A$ pays at the boundary of $A$. The next statement is what the divergent sum makes of it.

\begin{proposition}[Boundary sums are at least $1$]\label{low:prop:boundary}
Let $\beta\ge\kappa$ and let $G$ be a finite subset of $\Z^2$ containing $0$, with all edges
of $\Z^2$ between its points. Then
\[
\sum_{w\in\partial G}\langle\cos(\theta_0-\theta_w)\rangle_{G,\beta}\ \ge\ 1 .
\]
\steps{Q29}
\end{proposition}

If one boundary sum were smaller than $1$, translates of the set $G$ could be chained: each step of bounded length would cost a fixed factor below $1$, the
correlations would decay exponentially, and the sum of Proposition~\ref{low:prop:divergent} would be finite. This is the criterion of Simon~\cite{Sim80} and Lieb~\cite{Lie80}, used as in~\cite[Section~6, proof of Theorem~1]{vEL}.

\begin{proof}
Each term is non-decreasing in $\beta$, so let $\beta=\kappa$. Suppose that the sum is $\lambda<1$. Then $G\ne\{0\}$, because for $G=\{0\}$ the
sum is $1$. Put $\rho:=\max_{x\in G}|x|_1\ge1$ and, for $n\ge0$,
\[
g(n)\ :=\ \sup\bigl\{\langle\cos(\theta_x-\theta_y)\rangle_{\Z^2,\kappa}:\ |x-y|_1\ge n\bigr\}\ \le\ 1 .
\]
Let $|x-y|_1\ge n>\rho$. The translate $G+x$ contains $x$ and not $y$, and translation by $x$ is an isomorphism of graphs, so
$\sum_{w\in\partial(G+x)}\langle\cos(\theta_x-\theta_w)\rangle_{G+x,\kappa}=\lambda$. Lemma~\ref{low:lem:LR} with $A=G+x$ gives
\[
\langle\cos(\theta_x-\theta_y)\rangle_{\Z^2,\kappa}\ \le\sum_{w\in\partial(G+x)}\langle\cos(\theta_x-\theta_w)\rangle_{G+x,\kappa}\,
\langle\cos(\theta_w-\theta_y)\rangle_{\Z^2,\kappa}\ \le\ \lambda\,g(n-\rho),
\]
since $|w-y|_1\ge n-\rho$ for the points $w$ of $G+x$. So $g(n)\le\lambda\,g(n-\rho)$ for $n>\rho$, and by iteration $g(n)\le\lambda^{\lfloor(n-1)/\rho\rfloor}$ for
$n\ge1$.

For $d\ge1$ exactly $d$ pairs $(s,t)\in L_+\times L_-$ are at distance $d$, namely $s=(i,0)$, $t=(i-d,0)$ with $1\le i\le d$. So the sum of
Proposition~\ref{low:prop:divergent} is at most $\sum_{d\ge1}d\,\lambda^{\lfloor(d-1)/\rho\rfloor}<\infty$, a contradiction.
\steps{Q29}
\end{proof}

The second tool is a reflection inequality of the type introduced by Messager and Miracle-Sol\'e, who proved it for the Ising model~\cite[Theorem~1]{MMS77} and, for the plane rotator, for reflections in a line midway between two rows or columns of sites~\cite[Corollary~2]{MMS77}. We use it for diagonal lines and for horizontal lines through sites, in the form of~\cite[Lemma~3.18]{Q17}; for the Ising model such inequalities were found independently by Schrader~\cite[Theorems~3.2 and~3.5]{Sch77} and extended by Hegerfeldt~\cite[Theorems~3.1 and~3.2]{Heg77}, who includes diagonal lines; for lines through sites see also~\cite[pp.~251--252]{MMS77} and~\cite[Appendix~A]{ADTW}, again for the Ising model.

\begin{lemma}[The reflection inequality; {\cite[Lemma~3.18]{Q17}}]\label{low:lem:refl}
Let $\beta>0$, let $\mathcal L$ be one of the lines $\{x-y=k\}$, $\{x+y=k\}$, $\{y=k\}$, $\{x=k\}$ with $k$ an integer, and let the points $s,t\in\Z^2$ lie strictly on the same side of $\mathcal L$. Let $t'$ be the mirror image of $t$ in $\mathcal L$. Then
\[
\langle\cos(\theta_s-\theta_t)\rangle_{\Z^2,\beta}\ \ge\ \langle\cos(\theta_s-\theta_{t'})\rangle_{\Z^2,\beta} .
\]
\end{lemma}

In words: moving a point to the far side
of a mirror cannot raise its correlation with a point on the near side. Applied along a sphere $\{|w|_1=r\}$, the lemma shows that the largest correlation with $0$
is at a point nearest to the diagonal $x=y$: at $(n,n)$ if $r=2n$, and at $(n,n-1)$ if $r=2n-1$. For even $r$ this comparison, with the count of the points, is made in~\cite[Section~6]{vEL}, where the inequality of Messager and Miracle-Sol\'e is Lemma~18. We need both cases.

\begin{lemma}[The largest value on a sphere]\label{low:lem:diagonal}
For $\beta\ge\kappa$ and $n\ge1$,
\[
\langle\cos(\theta_0-\theta_{(n,n)})\rangle_{\Z^2,\beta}\ \ge\ \frac1{8n}
\qquad\text{and}\qquad
\langle\cos(\theta_0-\theta_{(n,n-1)})\rangle_{\Z^2,\beta}\ \ge\ \frac1{8n-4}.
\]
\steps{Q30-B}
\end{lemma}
\begin{proof}
Write $S(v):=\langle\cos(\theta_0-\theta_v)\rangle_{\Z^2,\beta}$. The square lattice has eight symmetries that fix $0$; they carry a point $(a,b)$ to $(\pm a,\pm b)$ and $(\pm b,\pm a)$, with all choices of the signs. The function $S$ is invariant under them \cite[Lemma~3.1]{Q17}.

\emph{The sum over a sphere.} Let $r\ge1$ be an integer. The sphere $\{|w|_1=r\}$ has $4r$ points: the $r$ points $(r-i,i)$ with $0\le i<r$, and their images under the rotations by $\pi/2$, $\pi$ and $3\pi/2$. It is the boundary of the set $G=\{|x|_1\le r\}$, because a point with $|x|_1=r$ has a neighbour
of norm $r+1$, and all neighbours of a point with $|x|_1<r$ are in $G$. Proposition~\ref{low:prop:boundary} for this $G$ and monotonicity in the graph give
\begin{equation}\label{low:eq:sphere}
1\ \le\ \sum_{|w|_1=r}\langle\cos(\theta_0-\theta_w)\rangle_{G,\beta}\ \le\ \sum_{|w|_1=r}S(w).
\end{equation}
Every point $w$ of the sphere is carried by one of the eight symmetries to a point $(a,b)$ with $a\ge b\ge0$ and $a+b=r$, and then $S(w)=S((a,b))$. We compare $(a,b)$ with the point of this kind that is nearest to the diagonal.

\emph{Even spheres.} Let $r=2n$, and let $a\ge b\ge0$, $a+b=2n$. Then $a\ge n$, and $a=n$ only for the point $(n,n)$. Let $a>n$ and put $c:=a-n$, an integer $\ge1$. The reflection in the line $x-y=c$ is $(x,y)\mapsto(y+c,x-c)$. It carries $(n,n)$ to $(n+c,n-c)=(a,b)$. The points $0$ and $(n,n)$ lie
strictly on the side $x-y<c$ of the line, since $x-y=0$ at both. So $S((a,b))\le S((n,n))$ by Lemma~\ref{low:lem:refl}. Hence each of the $8n$ terms on the right of~\eqref{low:eq:sphere} is at most $S((n,n))$, and $S((n,n))\ge1/(8n)$.

\emph{Odd spheres.} Let $r=2n-1$, and let $a\ge b\ge0$, $a+b=2n-1$. Then $a\ge n$, and $a=n$ only for the point $(n,n-1)$. Let $a>n$ and put $c:=a-n+1$, an integer $\ge2$. The reflection $(x,y)\mapsto(y+c,x-c)$ in the line $x-y=c$ carries $(n,n-1)$ to $(n-1+c,n-c)=(a,2n-1-a)=(a,b)$. The points $0$ and $(n,n-1)$ lie
strictly on the side $x-y<c$ of the line, since $x-y$ takes the values $0$ and $1$ there and $c\ge2$. So $S((a,b))\le S((n,n-1))$ by Lemma~\ref{low:lem:refl}. The sphere has $4(2n-1)=8n-4$ points; hence each of the $8n-4$ terms on the right of~\eqref{low:eq:sphere} is at most $S((n,n-1))$, and
$S((n,n-1))\ge1/(8n-4)$.
\steps{Q30-B}
\end{proof}

One more reflection, now in a horizontal line, carries the bound from these points to all others.

\begin{proof}[Proof of Proposition~\ref{prop:rotator}]
Let $S$ be as in the last proof. The eight symmetries of $\Z^2$ that fix $0$ preserve $S$, the norm $|v|_\infty$ and the parity of $v_1+v_2$, so we may assume $v=(n,m)$ with $0\le m\le n=|v|_\infty$
and $n\ge1$.

\emph{Let $n+m$ be even.} If $m=n$, the claim is Lemma~\ref{low:lem:diagonal}. Let $m<n$. Then $y^*:=(n+m)/2$ is an integer, and the reflection $(x,y)\mapsto(x,2y^*-y)$ in the line
$y=y^*$ maps $v=(n,m)$ to $(n,n)$. As $0<y^*$ and $m<y^*$, the points $0$ and $v$ lie strictly below this line. Lemma~\ref{low:lem:refl} gives $S(v)\ge S((n,n))$, and
$S((n,n))\ge1/(8n)$ by Lemma~\ref{low:lem:diagonal}.

\emph{Let $n+m$ be odd.} Then $m\le n-1$. If $m=n-1$, then $v=(n,n-1)$, and $S(v)\ge1/(8n-4)>1/(8n)$ by Lemma~\ref{low:lem:diagonal}. Let $m<n-1$. As $n+m$ is odd, $m\le n-3$. Then $y^*:=(n+m-1)/2$ is an integer, and $y^*\ge m+1\ge1$. The reflection in the line $y=y^*$ maps $v=(n,m)$ to $(n,2y^*-m)=(n,n-1)$. As
$0<y^*$ and $m<y^*$, the points $0$ and $v$ lie strictly below this line. Lemma~\ref{low:lem:refl} gives $S(v)\ge S((n,n-1))$, and $S((n,n-1))\ge1/(8n-4)>1/(8n)$ by Lemma~\ref{low:lem:diagonal}.
\steps{Q31-B}
\end{proof}

At the points with $v_1+v_2$ odd the proof gives the slightly larger bound $1/(8|v|_\infty-4)$. The lower bound of~\cite[Theorem~1.2(ii)]{Q17}, which is stated there for even $x_1+x_2$ and is correct as stated, extends to all sites $x\ne0$, on its range of couplings, by the same argument, with Proposition~3.17 of that paper in place of
Proposition~\ref{low:prop:boundary}.

\begin{remark}[Another route to the odd points]\label{low:rem:midway}
The points with $v_1+v_2$ odd can also be reached by reflections in the lines $y=j+\frac12$, which run midway between two rows of sites. For such a line the reflection inequality reads $S((n,j))\ge S((n,j+1))$, $j\ge0$, and by iteration it gives $S((n,m))\ge S((n,n))$ for $0\le m\le n$, whatever the parity of $n+m$. For the plane rotator this is printed in two
places. The display after Corollary~2 of~\cite{MMS77} has it for nearest-neighbour interactions, with positive couplings and positive components of an external field; the volume is not specified there, and for the proof the authors refer to an adaptation of the arguments of another paper. Lemma~18 of~\cite{vEL} has it for the state on $\Z^2$ used here, with a reference to~\cite{MMS77}; the proof
in the arXiv version of~\cite{vEL} (Lemma~22 there) is written for lines through sites, and the lines midway between sites are left to the reader. We do not use this route.
\end{remark}

\subsection{From the rotator to the clock model}\label{low:ssec:clock}

It remains to pass to the clock model. Recall that $\langle\cdot\rangle^0$ is the limit over the boxes $\Lambda_n=\{-n,\dots,n\}^2$ of the pure clock model with all spins outside the box
fixed to $0$, and that $\langle\cdot\rangle^{\mathrm{free}}$ is the limit over the finite subgraphs of $\Z^2$ without boundary condition; both exist for the functions used here
\cite[Proposition~E.4(c),~(d)]{Q17}. The comparison is Ginibre's inequality~\cite{Gin70}: restricting the angles to multiples of $2\pi/q$ raises the correlations. That the discrete model lies above the rotator is used in~\cite[(2.15)]{EPS79} for the Villain weight and in~\cite[(1.41)]{FS81} for the pinned cosine model.

\begin{proposition}[From the rotator to the clock model]\label{prop:clockfromrotator}
For every $q\ge2$, every $K\ge\kappa$ and every $x\ne0$ in $\Z^2$,
\[
\langle\cos(\theta_0-\theta_x)\rangle^0\ \ge\ \langle\cos(\theta_0-\theta_x)\rangle^{\mathrm{free}}\ \ge\ \frac1{8|x|_\infty}.
\]
\steps{Q32}
\end{proposition}
\begin{proof}
Put $f:=\cos(\theta_0-\theta_x)$, and write $\langle f\rangle^{\mathrm{free}}_G$ and $\langle f\rangle^0_{\Lambda_n}$ for the clock expectations at coupling $K$ on a finite graph $G$ and in the box $\Lambda_n$ with
boundary spins $0$. On every finite subgraph $G$ of $\Z^2$ containing $0$ and $x$ the clock model dominates the rotator at the same coupling,
$\langle f\rangle^{\mathrm{free}}_G\ge\langle f\rangle_{G,K}$ \cite[Proposition~E.4(f)]{Q17}; this holds for every $q\ge2$. Both sides are non-decreasing in $G$
\cite[Proposition~E.4(c),~(g)]{Q17}. In the limit the right side becomes $\langle f\rangle_{\Z^2,K}$, which is at least $1/(8|x|_\infty)$ by Proposition~\ref{prop:rotator} with $\beta=K$. This is
the second inequality.

For the first, a finite subgraph $G$ lies in $\Lambda_n$ for all large $n$, and then $\langle f\rangle^{\mathrm{free}}_G\le\langle f\rangle^0_{\Lambda_n}$
\cite[Proposition~E.4(e)]{Q17}. Let $n\to\infty$ and then take the supremum over $G$.
\steps{Q32}
\end{proof}

The number $q$ enters only through Ginibre's inequalities~\cite{Gin70}, and no certificate of Table~\ref{upp:tab-Khi} is used. This is why the lower bound holds for every $q\ge2$. The heights of this section belong to the
rotator alone; they are not the heights that dominate the clock model in Proposition~\ref{prop:domination}. For $K\ge\kappa$ the bound of Theorem~\ref{thm:lower} also follows from~\cite[Corollary~\ConvexCor(c)]{Convex} and Ginibre's inequalities (Proposition~\ref{prop:clockfromrotator}); on the lattice axes it is recorded in~\cite[Section~11]{Five}.

\begin{theorem}[The lower bound]\label{thm:lower}
Let $q\ge2$ and $K\ge\kappa=2.0582154$. For every $x\ne0$ in $\Z^2$,
\[
\langle\cos(\theta_0-\theta_x)\rangle^0\ \ge\ \langle\cos(\theta_0-\theta_x)\rangle^{\mathrm{free}}\ \ge\ \frac1{8|x|_\infty}.
\]
Consequently neither of the two functions is bounded by $Ce^{-c|x|}$ for any $C,c>0$.
\steps{Q33}
\end{theorem}
\begin{proof}
The inequalities are Proposition~\ref{prop:clockfromrotator}. Suppose that one of the two functions were at most $Ce^{-c|x|}$ for all $x$, with $C,c>0$. The points $x=(n,n)$ have
$|x|_\infty=n$ and $|x|=\sqrt2\,n$. So $1/(8n)\le Ce^{-c\sqrt2\,n}$ for every $n\ge1$, which is false for large $n$.
\steps{Q33}
\end{proof}
\space%
\section{The theorem, and why the method stops at $q=11$}\label{low:sec:main}

The two halves of the argument now meet. The upper half (Theorem~\ref{thm:nomag}) excludes magnetisation up to an explicit coupling $K_{\mathrm{hi}}(q)$; the lower half (Theorem~\ref{thm:lower}) excludes
exponential decay from the coupling $\kappa=2.0582154$ on, whatever $q$ is. An intermediate phase results as soon as $K_{\mathrm{hi}}(q)>\kappa$. For the theorem the only point left is this comparison of numbers. The section also contains two consequences, on sums over boxes (Corollary~\ref{cor:boxsum}) and on two separated boxes (Proposition~\ref{prop:twobox}). It
is where $q=11$ enters: there the margin is small, and for $3\le q\le10$ the method cannot reach $\kappa$ at all.

The numbers $K_{\mathrm{hi}}(q)$ are those of Table~\ref{upp:tab-Khi} (certified in Proposition~\ref{prop:certificates}) for $11\le q\le30$, and $K_{\mathrm{hi}}(q):=4.2$ for $q\ge31$. An entry of Table~\ref{upp:tab-Khi} is, cut off after four decimals, a coupling $K_{\mathrm{cert}}(q)$ at which a finite list of strict
inequalities has been certified in ball arithmetic; the entries are not claimed to be the best possible. The value $4.2$ is the one of the posted paper~\cite{Q17}.
We use the terminology of \cite[Definition~1.1]{Q17}, except that (c) asks for the lower bound at every site; there it is asked only when $x_1+x_2$ is even. At coupling $K$ the model has
\begin{itemize}
\item[(a)] \emph{no magnetisation} if $\mu(e^{i\theta_0})=0$ for every Gibbs state $\mu$;
\item[(b)] \emph{no exponential decay} if $\langle\cos(\theta_0-\theta_x)\rangle^0$ is not bounded by $Ce^{-c|x|}$ for any $C,c>0$;
\item[(c)] \emph{an intermediate massless phase} if (a) and (b) hold and
$\langle\cos(\theta_0-\theta_x)\rangle^0\ge\langle\cos(\theta_0-\theta_x)\rangle^{\mathrm{free}}\ge1/(8|x|_\infty)$ for all $x\ne0$.
\end{itemize}
The inequalities in (c) imply (b); (b) is named in (c) as in~\cite{Q17}.

\begin{theorem}[An intermediate massless phase for every $q\ge11$]\label{thm:main}
Let $\kappa=2.0582154$, let $K_{\mathrm{hi}}(q)$ be the number in Table~\ref{upp:tab-Khi} (Proposition~\ref{prop:certificates}) for $11\le q\le30$, and let $K_{\mathrm{hi}}(q)=4.2$ for $q\ge31$.
\begin{itemize}
\item[(i)] Let $q\ge11$ and $0<K\le K_{\mathrm{hi}}(q)$. For every Gibbs state $\mu$ at coupling $K$, every site $x$ and every integer $l\notin q\Z$, $\mu(e^{il\theta_x})=0$. Equivalently, every one-site marginal of every
Gibbs state is uniform.
\item[(ii)] For every $q\ge2$, every $K\ge\kappa$ and every $x\ne0$ in $\Z^2$,
\[
\langle\cos(\theta_0-\theta_x)\rangle^0\ \ge\ \langle\cos(\theta_0-\theta_x)\rangle^{\mathrm{free}}\ \ge\ \frac1{8|x|_\infty}.
\]
So neither function is bounded by $Ce^{-c|x|}$ with $C,c>0$.
\item[(iii)] For every $q\ge11$, $K_{\mathrm{hi}}(q)>\kappa$; and for every $K\in[\kappa,K_{\mathrm{hi}}(q)]$ the model is in an intermediate massless phase, in the sense of (c) above and so also in that of~\cite[Definition~1.1(c)]{Q17}. With, as in~\cite[Theorem~1.2(iii)]{Q17},
\[
\begin{gathered}
K_{\mathrm{mag}}(q):=\inf\{K:m(K)>0\},\\
K_{\mathrm{exp}}(q):=\sup\{K:\langle\cos(\theta_0-\theta_x)\rangle^0\le Ce^{-c|x|}\text{ for some }C,c>0\text{ and all }x\in\Z^2\},
\end{gathered}
\]
where $m(K):=\langle\cos\theta_0\rangle^0$ is the magnetisation at the coupling $K$ (and $\inf\emptyset:=+\infty$, $\sup\emptyset:=-\infty$),
\[
K_{\mathrm{exp}}(q)\ \le\ \kappa\ <\ K_{\mathrm{hi}}(q)\ \le\ K_{\mathrm{mag}}(q).
\]
\item[(iv)] Let $q\ge11$ and $0<K\le K_{\mathrm{hi}}(q)$, and let $l$ be an integer not in $q\Z$. Then
\[
\lim_{r\to\infty}\ \sup_\mu\ \sup_{|x-y|_\infty>r}\bigl|\mu\bigl(e^{il(\theta_x-\theta_y)}\bigr)\bigr|=0,
\]
the first supremum over all Gibbs states $\mu$ at $K$. In particular, for $K\in[\kappa,K_{\mathrm{hi}}(q)]$ the two functions in (ii) tend to $0$ as $|x|_\infty\to\infty$.
\end{itemize}
The proof uses the delocalisation theorem~\cite[Theorem~\ConvexThm]{Convex}, quoted as Theorem~\ref{hyp:deloc}.
\steps{Q34, Q35}
\end{theorem}
\begin{proof}
Part (i) is Theorem~\ref{thm:nomag}, part (ii) is Theorem~\ref{thm:lower}, and part (iv) is Corollary~\ref{cor:decay}, which includes the state $\langle\cdot\rangle^{\mathrm{free}}$. For part (iii), the smallest entry of Table~\ref{upp:tab-Khi} is $2.1808$, at $q=11$, and $2.1808>2.0582154$, $4.2>2.0582154$; these are comparisons of exact decimals. So the interval
$[\kappa,K_{\mathrm{hi}}(q)]$ is not empty. Let $K$ lie in it. Then (a) of the definition is part (i) with $x=0$ and $l=1$, which is allowed since $1\notin q\Z$. Next, (b) is part (ii) for the state $\langle\cdot\rangle^0$. The inequalities
required in (c) are those of part (ii), as $K\ge\kappa$. The states $\langle\cdot\rangle^0$, $\langle\cdot\rangle^{\mathrm{free}}$ and the Gibbs states are the same here and in~\cite{Q17}.

For the last chain of (iii): $\langle\cdot\rangle^0$ is a Gibbs state, so $m(K)=0$ for $0<K\le K_{\mathrm{hi}}(q)$ by part (i), whence $K_{\mathrm{mag}}(q)\ge K_{\mathrm{hi}}(q)$. By part (ii) no $K\ge\kappa$ belongs to the set that defines $K_{\mathrm{exp}}(q)$, whence $K_{\mathrm{exp}}(q)\le\kappa$. No monotonicity in $K$ is used.
\steps{Q34, Q35}
\end{proof}

\begin{corollary}[Sums over boxes]\label{cor:boxsum}
Let $q\ge11$ and $\kappa\le K\le K_{\mathrm{hi}}(q)$, and let $g(x)$ be $\langle\cos(\theta_0-\theta_x)\rangle^0$ or $\langle\cos(\theta_0-\theta_x)\rangle^{\mathrm{free}}$. Then
\[
\sum_{0<|x|_\infty\le L}g(x)\ \ge\ L\quad(L=1,2,\dots),\qquad\qquad \frac1{L^2}\sum_{0<|x|_\infty\le L}g(x)\ \longrightarrow\ 0\quad(L\to\infty).
\]
The first statement holds for every $q\ge2$ and every $K\ge\kappa$.
\end{corollary}

\begin{proof}
There are $(2n+1)^2-(2n-1)^2=8n$ sites with $|x|_\infty=n$. By Theorem~\ref{thm:lower} their share of the sum is at least $8n/(8n)=1$, and we add over $1\le n\le L$. By Corollary~\ref{cor:decay} with $l=1$ and $r=n-1$ their share is at most $8n\rho_{n-1}$.
Given $\varepsilon>0$ choose an integer $n_0\ge1$ with $\rho_{n-1}\le\varepsilon$ for $n>n_0$. As $\rho_{n-1}\le1$, the shells with $n\le n_0$ contribute at most $\sum_{n\le n_0}8n=4n_0(n_0+1)\le8n_0^2$, and the others at most $\varepsilon\sum_{n\le L}8n=4\varepsilon L(L+1)$. So the sum is at most $8n_0^2+4\varepsilon L(L+1)$. Divide by $L^2$, let $L\to\infty$ and then $\varepsilon\to0$.
\end{proof}

So on the whole interval the susceptibility $\sum_xg(x)$ is infinite, although $g$ tends to $0$. The first statement is also contained in~\cite[Lemma~6.7]{Rot}, for every $q\ge2$ and all couplings at or above the critical coupling of the rotator defined in~\cite{vEL}, which is at most $\kappa$ by Proposition~\ref{low:prop:boundary}. From $\kappa$ on it also follows from~\cite[Corollary~\ConvexCor(a)]{Convex}, which bounds the sums over the spheres of the graph distance from below by $1$ for the rotator, and Ginibre's inequalities~\cite{Gin70}.

The next statement uses two boxes in place of the one box in the proof of Corollary~\ref{cor:decay}. Its second part says that the magnetisation which the boundary condition $0$ induces at the centre of a box decreases at most like the inverse square root of the radius, from $\kappa$ on.

\begin{proposition}[Two separated boxes]\label{prop:twobox}
(a) Let $q\ge11$, $0<K\le K_{\mathrm{hi}}(q)$ and $l\notin q\Z$, and let $\rho_r^{(l)}$ be as in Corollary~\ref{cor:decay}. For every Gibbs state $\mu$ at $K$, all integers $r,s\ge0$ and all sites $x,y$ with $|x-y|_\infty\ge r+s+2$,
\[
\bigl|\mu\bigl(e^{il(\theta_x-\theta_y)}\bigr)\bigr|\ \le\ \rho_r^{(l)}\,\rho_s^{(l)} .
\]
(b) Let $q\ge2$ and $K\ge\kappa$. For every integer $r\ge0$, $\langle\cos\theta_0\rangle^0_{\Lambda_r,\Z^2,W_{K,0}}\ge1/(4\sqrt{r+1})$. In particular $\rho_r^{(1)}\ge1/(4\sqrt{r+1})$ for $q\ge11$.
\end{proposition}
\begin{proof}
(a) Let $A:=x+\Lambda_r$ and $B:=y+\Lambda_s$. A common site, or a bond between $A$ and $B$, would give $|x-y|_\infty\le r+s+1$. So $A$ and $B$ are disjoint, and a bond that meets one of them has its other end in the same box or off $A\cup B$. If the spins off $A\cup B$ are fixed to $\theta'$, the weight is therefore a product of a function of the spins in $A$ and one of the spins in $B$, and in the notation of the proof of Corollary~\ref{cor:decay} the mean of $e^{il(\theta_x-\theta_y)}$ is $\langle e^{il\theta_x}\rangle^{\theta'}_A$ times the complex conjugate of $\langle e^{il\theta_y}\rangle^{\theta'}_B$. By that proof the moduli of the two factors are at most $\rho_r^{(l)}$ and $\rho_s^{(l)}$. The DLR equation for $A\cup B$ gives the claim.

(b) Let $m_r$ be the left side; $m_r\ge0$ by~\cite[Proposition~E.4(a)]{Q17}. Take $|y|_\infty=2r+2$, $A:=\Lambda_r$ and $B:=y+\Lambda_r$. By Theorem~\ref{thm:lower} and~\cite[Proposition~E.4(d)]{Q17},
\[
\frac1{16(r+1)}\ \le\ \langle\cos(\theta_0-\theta_y)\rangle^0\ \le\ \langle\cos(\theta_0-\theta_y)\rangle^0_{A\cup B,\Z^2,W_{K,0}}\ =\ m_r^2 .
\]
The equality holds because the spins in $A$ and in $B$ are independent, as in (a), and the means of $\sin\theta_0$ and $\sin\theta_y$ vanish by the symmetry $\theta\to-\theta$. The last claim is the case $K=K_{\mathrm{hi}}(q)$.
\end{proof}

No rate follows for the correlations: (b) bounds $\rho_r^{(1)}$ from below, and we have no explicit upper bound that tends to $0$. For the state $\langle\cdot\rangle^0$ and $r=s$ the argument of (a) is the one by which the upper bound is shown in the proof of~\cite[Lemma~5.6]{Rot} and, for $q=5$, in that of~\cite[Proposition~3.5(e)]{Five}. Part (b) uses the lower bound of Theorem~\ref{thm:lower} and nothing on the absence of magnetisation.

\paragraph{Where the delocalisation theorem is used.} The delocalisation theorem~\cite[Theorem~\ConvexThm]{Convex} is applied to $21$ potentials. Twenty of them belong to the references of Proposition~\ref{prop:certificates}, one for each $11\le q\le30$, and serve parts (i) and (iv). The last one
is the Bessel potential $V_\kappa$ and serves part (ii), for every $q$. For $q\ge31$ parts (i) and (iv) do not use it, part (i) being a statement of~\cite{Q17}; parts (ii) and (iii) use it for every $q$.

\paragraph{The case $q=11$.} The interval of part (iii) is then $[\kappa,2.1808]$; its certificate, its margins and its length are discussed at the end of Section~\ref{upp:sec-reduction}. Proposition~\ref{rem:q10} below shows that no certificate of this kind could raise the upper end beyond $2.18318\ldots$, so at $q=11$ little is lost in the choice of the reference.

\paragraph{The intervals.} Figure~\ref{fig:intervals} shows the intervals $[\kappa,K_{\mathrm{hi}}(q)]$ beside those of~\cite{Q17}. The upper end is smaller for $q\ge31$ than at $q=30$ ($4.2$ against $12.5917$) for a reason that has nothing to do with
the model: the certificates of Proposition~\ref{prop:certificates} were made for $11\le q\le30$ only, and for $q\ge31$ the value $4.2$ is taken over from~\cite{Q17}.
\begin{figure}[ht]
\centering
\includegraphics{fig_intervals.pdf}
\caption{(a) Intervals of couplings with an intermediate massless phase, on a logarithmic scale. Black: $[\kappa,K_{\mathrm{hi}}(q)]$ of Theorem~\ref{thm:main}(iii) for $11\le q\le30$, with $K_{\mathrm{hi}}(q)$ from Table~\ref{upp:tab-Khi} and $\kappa=2.0582154$ (horizontal line). For $q\ge31$, not drawn, $K_{\mathrm{hi}}(q)=4.2$. Grey: the intervals $[b_1,K^*(q)]$ of~\cite{Q17} for $17\le q\le30$, with $b_1=3.2175354$ (for $q=17$ the larger of the two values of $K^*$ given there). Dashed: the bound of Proposition~\ref{rem:q10} on the couplings that a certificate of the present kind can reach; it is below $\kappa$ for $q\le10$. (b) The same black intervals and dashed bound near $q=11$, on a linear scale. The intervals are not claimed to be the true phase boundaries.}\label{fig:intervals}
\end{figure}

The upper half of the argument rests on a certificate: a reference $R$ with coefficients $r$, and harmonics $a_j\ge0$, $2\le j\le q/2$, such that the convolution condition~\eqref{upp:eq-conv} holds at the coupling $K$ and
\begin{equation}\label{low:eq:conv}
2r(1)^2\ \ge\ r(0)^2,\qquad 2r(k-1)r(k+1)\ \ge\ r(k)^2\quad(k\ge1).
\end{equation}
These two, the slope and the curvature condition, say that the second differences of the potential are at most $\log2$. The next proposition bounds the couplings that such a certificate can reach.

\begin{proposition}[Why the method stops at $q=11$]\label{rem:q10}
Let $q\ge3$, $K>0$ and $a_j\ge0$ for $2\le j\le q/2$, and let $R$ be a reference with coefficients $r$ such that the convolution condition~\eqref{upp:eq-conv} holds for $(q,K,\boldsymbol a;R)$ and $r$ satisfies~\eqref{low:eq:conv}. Then
\begin{equation}\label{low:eq:ceiling}
K\ \le\ \frac{\log2}{2\,(1-\cos(2\pi/q))}.
\end{equation}
In particular, for $3\le q\le10$ there are no such harmonics and no such reference at any $K\ge\kappa$.
\end{proposition}

\begin{proof}
We first show that $r(k+1)+r(k-1)\ge\sqrt2\,r(k)$ for every integer $k$. At $k=0$ the left side is $2r(1)\ge\sqrt2\,r(0)$. At $k\ne0$ it is at least $2(r(k-1)r(k+1))^{1/2}\ge\sqrt2\,r(k)$, by~\eqref{low:eq:conv} and since $r$ is positive and even. This
inequality is linear and invariant under translations. So it passes to the sums $U_R(d)=\sum_{m\equiv d\,(q)}r(m)$, and to every convolution of $U_R$ on $\Z_q$ with a non-negative function. By \cite[Lemma~4.7]{Q17} the clock weight with these harmonics,
$W(d)=\exp(K\cos(2\pi d/q)+\sum_ja_j\cos(2\pi jd/q))$, is such a convolution. Hence $W(1)+W(-1)\ge\sqrt2\,W(0)$, and as $W$ is even, $W(1)/W(0)\ge2^{-1/2}$. On the other hand, as $a_j\ge0$,
\[
\frac{W(1)}{W(0)}\ =\ \exp\Bigl(-K\bigl(1-\cos\tfrac{2\pi}q\bigr)-\sum_ja_j\bigl(1-\cos\tfrac{2\pi j}q\bigr)\Bigr)\ \le\ \exp\Bigl(-K\bigl(1-\cos\tfrac{2\pi}q\bigr)\Bigr),
\]
and comparing the two bounds gives~\eqref{low:eq:ceiling}. The right side of~\eqref{low:eq:ceiling} increases with $q$, because $\cos(2\pi/q)$ does, and its value at $q=10$, certified in ball arithmetic, is $1.81468\ldots<\kappa=2.0582154$.
\steps{Q36}
\end{proof}

At $q=11$ the right side of~\eqref{low:eq:ceiling} is $2.18318\ldots$ (certified in ball arithmetic), which is above $\kappa$. In words: a clock weight that satisfies the convolution condition with such a reference falls by at most a factor $\sqrt2$ from $d=0$ to $d=1$, whereas for $3\le q\le10$ and $K\ge\kappa$ the clock weight falls by more. The proof uses of the coefficients $r$ only that they are
positive, even and summable and satisfy~\eqref{low:eq:conv}, so the bound does not depend on the particular form of the references. The proposition bounds what such a certificate can reach; it does not show that domination itself is impossible for $q\le10$, and it says nothing further about the model there (part (ii) of the theorem holds there too, as for every $q\ge2$). It is this method that stops, at the constant $\log2$ of the delocalisation theorem.
\space%
\section{The nearest printed results, and what the proof rests on}\label{sec:literature}

This section has two parts. The first sets the printed statements that are closest to Theorem~\ref{thm:main} beside it. The second says exactly what the proof takes
from other texts, and which statement of this paper rests on which source and on which certificate.

\subsection{The nearest printed results}\label{sec:printed}
Table~\ref{tab:nearest} lists them, as we read them at the places named.

{\small
\setlength{\LTcapwidth}{\textwidth}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.18\textwidth}>{\raggedright\arraybackslash}p{0.19\textwidth}@{}}
\caption{The printed statements nearest to Theorem~\ref{thm:main}.}\label{tab:nearest}\\
\toprule
work & what it shows & range & relation to this paper\\
\midrule
\endfirsthead
\toprule
work & what it shows & range & relation to this paper\\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{4}{@{}l}{\emph{Clock models: the intermediate phase}}\\[2pt]
Fr\"ohlich, Spencer \cite[Thm.~E, Thm.~7.1]{FS81} & a massless intermediate phase, with a power-law upper bound for the harmonics $\xi$ with $\min(\xi/q,1-\xi/q)\ge\eta$, and comparison with the rotator from below & $q\ge n_0(K,\eta)$, not computed; couplings above the critical one of the rotator, not computed & existence for large $q$; has a power-law upper bound, which we do not\\[3pt]
Elitzur, Pearson, Shigemitsu \cite[(2.15)--(2.17)]{EPS79}; Cardy \cite[Section~3]{Car80} & arguments for three phases, from properties of the Villain rotator or the roughening model that are assumed or quoted & $q\ge5$, weights of Villain type & source of the scheme ``rotator below, heights above''\\[3pt]
Ortiz, Cobanera, Nussinov \cite[Section~4]{OCN} & an argument for a massless intermediate phase, assuming continuous transitions and an asymptotic form of the two-point function & $q\ge5$ & conditional\\[3pt]
the earlier paper \cite[Thm.~1.2]{Q17} & no magnetisation and the lower bound $1/(8|x|_\infty)$ at even sites on $[3.2175354,K^*(q)]$; the lower bound alone for every $q\ge2$ and every $K\ge3.2175354$, and for the rotator from $3.2175354$ on \cite[Thm.~3.19]{Q17} & $q\ge17$; $K^*(17)=3.2375$, $K^*(q)=4.2$ for $q\ge26$ & preprint; extended here to $q\ge11$ and to longer intervals; used in the proof\\[3pt]
the preprint \cite[Cor.~1.10(c), Lemmas~5.6, 6.7]{Rot} & the two-point functions with $0$ and with free boundary condition tend to $0$; the sums over boxes of side $2R+1$ are at least $1+R$ & $q\ge17$, $3.2175354\le K\le K^*(q)$, for the first; every $q\ge2$, couplings at or above the critical one of the rotator, for the second & preprint; Corollary~\ref{cor:decay} has the first for $q\ge11$, for all Gibbs states and uniformly; not used in the proof\\[3pt]
the preprint \cite[Thms.~7.8, 7.9, Sect.~11]{Five} & no exponential decay of the free two-point function for $q=5$ below the self-dual temperature, with an alternative at it; on the lattice axes the lower bound $1/(8n)$ at distance $n$ & $q=5$, $K\ge1.0763181$, for the first; every $q\ge2$, $K\ge\kappa$, for the last & preprint; no statement that the magnetisation vanishes; not used in the proof\\[6pt]
\multicolumn{4}{@{}l}{\emph{Clock models: order at large coupling}}\\[2pt]
Patrascioiu, Richard, Seiler \cite[(11)--(12)]{PRS90} & long-range order for $K>K_c^{\mathrm{Ising}}/\sin^2(\pi/q)$ & even $q$ & far above $K_{\mathrm{hi}}(q)$\\[3pt]
Patrascioiu, Seiler \cite{PS92,PS92b} & for certain discrete spin models (under conditions on the set of spin values and its symmetry group) with a modified action that forbids jumps beyond the nearest neighbours in spin space, on the triangular lattice: at every coupling either long-range order or non-exponential decay of correlations \cite[Theorem~3]{PS92b}, subject to a conjecture stated there on the non-coexistence of two percolating clusters & $Z(N)$ with that constraint & another model and lattice; conditional; no interval of couplings is identified\\[3pt]
Armend\'ariz, Ferrari, Soprano-Loto \cite[Thm.~1.1, (60)]{AFS15} & at least $q$ Gibbs states; at dilution $p=1$ for $K>\ln(q+2)/(1-\cos(2\pi/q))$ (our substitution) & every $q\ge2$ & far above $K_{\mathrm{hi}}(q)$\\[6pt]
\multicolumn{4}{@{}l}{\emph{The rotator and its dual heights}}\\[2pt]
van Engelenburg, Lis \cite[Thm.~1]{vEL} & lower bound $1/(8|v-v'|)$ at all pairs of distinct sites & the rotator above a critical coupling that is not evaluated & source of the lower-bound argument; by Proposition~\ref{low:prop:boundary} their critical coupling is at most $\kappa$; see also \cite[Cor.~\ConvexCor(c)]{Convex}\\[3pt]
Aizenman, Harel, Peled, Shapiro \cite{AHPS} & slow decay from the depinning of integer-valued fields & two-component spins, Villain model & same line; pinning for Gaussian weights\\[3pt]
Lammers \cite[Thm.~2.5]{Lam20} & delocalisation for convex potentials with $V(\pm1)\le V(0)+\log2$ & shift-invariant planar graphs of degree at most three & source of the constant $\log2$\\[3pt]
Lammers, Ott \cite[Thm.~2.8]{LO21} & FKG inequality for the absolute value of the heights & a class of potentials & behind \cite[Prop.~3]{vEL}\\[3pt]
van Engelenburg, Lis \cite[Lemma~2.2, Thm.~5.4]{vELdual} & duality of heights and spins on graphs that need not be planar; delocalisation at low spin temperature & periodic planar graphs; no explicit threshold & source of the cycle torus\\[3pt]
Glazman, Lammers \cite{GL23}; Glazman, Harel, Zelesko \cite{GHZ25} & delocalisation of Lipschitz heights; the loop $O(n)$ model & triangular and hexagonal lattice, certain weights & neighbouring results on the same lattice\\[3pt]
the companion paper \cite[Thm.~\ConvexThm]{Convex} & delocalisation when all second differences of the potential are at most $\log2$; as a consequence, with \cite[Props.~3, 9, Thm.~1]{vEL}, the lower bound $1/(8|x-y|_\infty)$ for the rotator (Cor.~\ConvexCor(c)) & triangular lattice; the rotator on $\Z^2$ for $K\ge K_0=2.05821539\ldots$ & preprint; the theorem is used in the proof (Theorem~\ref{hyp:deloc}), the corollary contains Proposition~\ref{prop:rotator}\\[3pt]
Park, Wu \cite[Thm.~1.1]{PW26} & asymptotics of the two-point function & Villain model, sufficiently low temperature & preprint; no clock model\\[3pt]
Goel \cite[Thms.~1.1, 1.4, 1.5]{Goel26} & the universal jump; power laws in the whole low-temperature phase & rotator and Villain model & preprint; no clock model\\
\end{longtable}}

In two respects these results say more than ours. Fr\"ohlich and Spencer have a power-law upper bound, whereas we show only that the correlations tend to $0$, without a rate (Corollary~\ref{cor:decay}). And their lower bound has an exponent that tends to $0$ with the
temperature, whereas ours is $1$ throughout. The lower bound of van Engelenburg and Lis has the same form as ours; through Ginibre's inequalities~\cite{Gin70} it carries over to the clock
model, above their critical coupling. They give no value for this coupling; it is at most $4.1165$, by the evaluation of their condition in~\cite{Q17}; at most $3.2175354$, since by~\cite[Theorem~3.19(a)]{Q17} the correlations do not decay exponentially there; and at most $\kappa$, by Proposition~\ref{low:prop:boundary} (see also~\cite[Corollary~\ConvexCor(c)]{Convex}). What we add is that the range of $q$ and the couplings are explicit, together with the absence of magnetisation at the same couplings.

Both explicit bounds for order lie above $K_{\mathrm{hi}}(q)$ for all $11\le q\le30$ for which they apply, as they must: for $q=12$ the first is $6.58$ and $K_{\mathrm{hi}}(12)=2.5851$, for $q=11$ the second is $16.16$ and
$K_{\mathrm{hi}}(11)=2.1808$ (the first two rounded up).

\subsection{What the proof takes from other texts}\label{sec:inputs}
Outside the paper~\cite{Q17} the proof uses three results.
\begin{itemize}
\item The delocalisation theorem~\cite[Theorem~\ConvexThm]{Convex}, quoted as Theorem~\ref{hyp:deloc}. It is applied to $21$ potentials: those of the twenty references with $11\le q\le30$, and the Bessel potential $V_\kappa$.
\item The absolute-value FKG inequality~\cite[Proposition~3]{vEL}, which rests on~\cite[Theorem~2.8]{LO21}. It is used once, in Lemma~\ref{low:lem:mono}. One reduction in the printed proof of~\cite[Theorem~2.8]{LO21} needs an added argument for integer heights, which is given in~\cite[Remark~3.9 and Lemmas~B.4, B.6]{Q17}.
\item The inequality $\langle\cos(2(\theta_a-\theta_b))\rangle\le2\langle\cos(\theta_a-\theta_b)\rangle^2$ for the rotator~\cite[Lemma~12]{vEL}, which rests on~\cite[Theorem~1.1]{BLU16}. It is used once, in Proposition~\ref{low:prop:divergent}.
\end{itemize}
From~\cite{Q17} it uses Theorem~1.2(i$'$) and Table~1 there, for $q\ge31$ only, and a number of lemmas, which Table~\ref{tab:deps} names. The paper~\cite{Q17} has printed inputs of its own, listed in its Section~7; through
the lemmas used here they enter the present proof as well. Among them is the correlation inequality of Lieb~\cite{Lie80} and Rivasseau~\cite{Riv80}, which is~\cite[Lemma~3.16]{Q17} and is quoted as Lemma~\ref{low:lem:LR}. The reflection inequality~\cite[Lemma~3.18]{Q17} is quoted as Lemma~\ref{low:lem:refl}; for horizontal and vertical lines its proof in~\cite{Q17} refers to the arXiv version of~\cite{vEL}.
Textbook facts are used without a reference: Fourier inversion, monotone convergence, the Cauchy--Schwarz inequality, winding numbers.

{\small
\setlength{\LTcapwidth}{\textwidth}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}@{}}
\caption{What each statement rests on, apart from earlier statements of this paper named in the second column. ``None'' means that the statement is proved here from scratch. ``Certificate'' means a finite list of inequalities evaluated in ball arithmetic.}\label{tab:deps}\\
\toprule
statement & rests on & taken from other texts & certificate\\
\midrule
\endfirsthead
\toprule
statement & rests on & taken from other texts & certificate\\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{4}{@{}l}{\emph{Absence of magnetisation}}\\[2pt]
Lemmas~\ref{upp:lem-reference}, \ref{upp:lem-exist} (references, height laws) & -- & \cite[Lemmas~4.2, 4.4, B.9]{Q17} & none\\[3pt]
Lemma~\ref{upp:lem-diagonal} (diagonal bonds) & -- & \cite[Prop.~E.4]{Q17} & none\\[3pt]
Lemma~\ref{upp:lem-contract} (contracting the outside) & Lemmas~\ref{upp:lem-reference}, \ref{upp:lem-exist} & none & none\\[3pt]
Lemma~\ref{upp:lem-weight} (changing the weight) & Lemma~\ref{upp:lem-reference} & \cite[Lemmas~4.7--4.9]{Q17} & none\\[3pt]
Lemma~\ref{upp:lem-cycles} (gradients and cycles) & -- & none & none\\[3pt]
Lemma~\ref{upp:lem-torus} (two averages) & Lemmas~\ref{upp:lem-reference}, \ref{upp:lem-cycles} & none (compare \cite[Lemma~2.2]{vELdual}) & none\\[3pt]
Lemma~\ref{upp:lem-pinning} (pinning) & Lemma~\ref{upp:lem-reference} & \cite[Lemmas~E.2, E.5, E.7, E.11]{Q17} & none\\[3pt]
Lemma~\ref{upp:lem-oneheight} (one height) & Lemma~\ref{upp:lem-exist} & \cite[Lemmas~3.10, 4.14, 4.15, Cor.~3.11]{Q17} & none\\[3pt]
Proposition~\ref{prop:domination} (domination) & the lemmas above & none beyond those of the lemmas & none\\[3pt]
Proposition~\ref{prop:criterion} (criterion) & Lemma~\ref{upp:lem-reference}, Proposition~\ref{prop:domination} & \cite[Thm.~\ConvexThm]{Convex}; \cite[Cor.~4.19]{Q17} & none\\[3pt]
Lemma~\ref{upp:lem-quadrature} (finite formula) & Lemma~\ref{upp:lem-reference} & through Lemma~\ref{upp:lem-reference} & none\\[3pt]
Lemma~\ref{upp:lem-tail} (tail of the curvature condition) & Lemma~\ref{upp:lem-reference} & through Lemma~\ref{upp:lem-reference} & none\\[3pt]
Proposition~\ref{prop:certificates}(a)--(c) & Lemmas~\ref{upp:lem-reference}, \ref{upp:lem-quadrature}, \ref{upp:lem-tail} & through Lemma~\ref{upp:lem-reference} & Tables~\ref{upp:tab-ref}, \ref{upp:tab-harm}, \ref{upp:tab-margins}; $11\le q\le30$\\[3pt]
Proposition~\ref{prop:certificates}(d) & -- & \cite[Lemma~3.3]{Q17} (compare \cite[(1.9)]{TN51}) & one inequality at $\kappa$\\[3pt]
Theorem~\ref{thm:nomag}, $11\le q\le30$ & Propositions~\ref{prop:criterion}, \ref{prop:certificates}(a)--(c) & \cite[Thm.~\ConvexThm]{Convex} & those of (a)--(c)\\[3pt]
Theorem~\ref{thm:nomag}, $q\ge31$ & -- & \cite[Thm.~1.2(i$'$), Table~1]{Q17} & those of~\cite{Q17}\\[3pt]
Corollary~\ref{cor:decay} (correlations tend to zero) & Theorem~\ref{thm:nomag} & \cite[Prop.~E.4, Lemma~E.6]{Q17} & as Theorem~\ref{thm:nomag}\\[6pt]
\multicolumn{4}{@{}l}{\emph{The lower bound}}\\[2pt]
Lemmas~\ref{low:lem:wall}, \ref{low:lem:pieces} (brick wall) & -- & none & none\\[3pt]
Lemma~\ref{low:lem:dual} (dual heights) & Lemmas~\ref{low:lem:wall}, \ref{low:lem:pieces} & \cite[Prop.~3.2]{Q17} & none\\[3pt]
Lemma~\ref{low:lem:mono} (volume) & Lemma~\ref{low:lem:dual} & \cite[Prop.~3]{vEL} & none\\[3pt]
Proposition~\ref{low:prop:unbounded} (unbounded heights) & Lemmas~\ref{low:lem:dual}, \ref{low:lem:mono}, Prop.~\ref{prop:certificates}(d) & \cite[Thm.~\ConvexThm]{Convex} & the inequality at $\kappa$\\[3pt]
Lemmas~\ref{low:lem:loops}, \ref{low:lem:winding} (loops, winding) & Lemmas~\ref{low:lem:wall}, \ref{low:lem:pieces} & \cite[(R2), (3.4)]{Q17} & none\\[3pt]
Lemma~\ref{low:lem:moments} (moments) & Lemmas~\ref{low:lem:wall}, \ref{low:lem:pieces} & \cite[Lemma~B.10]{Q17} & none\\[3pt]
Proposition~\ref{low:prop:divergent} (divergent sum) & Prop.~\ref{low:prop:unbounded}, Lemmas~\ref{low:lem:pieces}, \ref{low:lem:loops}--\ref{low:lem:moments} & \cite[Lemma~12]{vEL}; \cite[Lemma~3.1, Prop.~E.4]{Q17} & as Prop.~\ref{low:prop:unbounded}\\[3pt]
Lemmas~\ref{low:lem:LR}, \ref{low:lem:refl} (two inequalities) & -- & \cite[Lemmas~3.16, 3.18]{Q17} & none\\[3pt]
Proposition~\ref{low:prop:boundary} (boundary sums) & Lemma~\ref{low:lem:LR}, Prop.~\ref{low:prop:divergent} & \cite[Lemma~3.1, Prop.~E.4]{Q17} & as Prop.~\ref{low:prop:unbounded}\\[3pt]
Lemma~\ref{low:lem:diagonal}, Prop.~\ref{prop:rotator} (all sites) & Lemma~\ref{low:lem:refl}, Prop.~\ref{low:prop:boundary} & \cite[Lemma~3.1, Prop.~E.4]{Q17} & as Prop.~\ref{low:prop:unbounded}\\[3pt]
Prop.~\ref{prop:clockfromrotator}, Theorem~\ref{thm:lower} & Proposition~\ref{prop:rotator} & \cite[Lemma~3.1, Prop.~E.4]{Q17} & as Prop.~\ref{low:prop:unbounded}\\[6pt]
\multicolumn{4}{@{}l}{\emph{The theorem}}\\[2pt]
Theorem~\ref{thm:main} & Theorems~\ref{thm:nomag}, \ref{thm:lower}, Corollary~\ref{cor:decay}, Table~\ref{upp:tab-Khi} & \cite[Def.~1.1]{Q17} & all of the above\\[3pt]
Corollary~\ref{cor:boxsum} (sums over boxes) & Theorem~\ref{thm:lower}, Corollary~\ref{cor:decay} & none & all of the above\\[3pt]
Proposition~\ref{prop:twobox} (two separated boxes; used for no other statement) & Theorem~\ref{thm:lower}, Corollary~\ref{cor:decay} & \cite[Prop.~E.4]{Q17} & (a) as Corollary~\ref{cor:decay}; (b) as Theorem~\ref{thm:lower}\\[3pt]
Proposition~\ref{rem:q10} (used for no other statement) & Lemma~\ref{upp:lem-reference} & \cite[Lemma~4.7]{Q17} & two values of the ceiling\\
\end{longtable}}
\space%
\section{Summary and open problems}\label{sec:conclusion}

We have shown that the $q$-state cosine clock model on $\Z^2$ has, for every $q\ge11$, an explicit interval of couplings
$[2.0582154,K_{\mathrm{hi}}(q)]$ in which no Gibbs state is magnetised while the two-point functions with $0$ and with free boundary condition are at least
$1/(8|x|_\infty)$ at every site $x\ne0$. In the same interval the correlations tend to $0$ with the distance, uniformly over all Gibbs states (Corollary~\ref{cor:decay}). For $q=11$ the interval is $[2.0582154,\,2.1808]$. For $11\le q\le30$ both halves of the proof rest on one theorem, the delocalisation of
integer heights on the triangular lattice when no second difference of the potential exceeds $\log2$~\cite[Theorem~\ConvexThm]{Convex}; for $q\ge31$ the absence of magnetisation is quoted from~\cite{Q17}. The lower bound is the argument of van Engelenburg and
Lis~\cite{vEL} for the rotator, carried out on the brick wall, whose dual is the triangular lattice, and transferred to the clock model by Ginibre's inequalities~\cite{Gin70}. The absence of
magnetisation comes from a direct comparison of the clock model with a height function on the same graph; the comparison holds when finitely many explicit numbers are non-negative, which is
certified for $11\le q\le30$.

As in~\cite{Q17}, the result is a first ingredient of the expected picture at explicit parameters, not the
picture itself. In increasing order of difficulty as it appears to us, a full statement would still need the following.
\begin{itemize}
\item \emph{A power-law upper bound} on the two-point function in the same interval. Corollary~\ref{cor:decay} says only that this function tends to $0$, without a rate. The theorem of Fr\"ohlich and Spencer~\cite{FS81} has a power-law upper bound, for harmonics of
order $q$ and for $q$ large and not explicit. With an upper bound the next question would be whether both bounds hold with a single exponent.
\item \emph{The two transition points}, $K_{\mathrm{exp}}(q)$ and $K_{\mathrm{mag}}(q)$ of Theorem~\ref{thm:main}(iii). The theorem bounds each of them from one side. It does not locate them, and it does not say how the correlations behave near them.
\item \emph{The values $5\le q\le10$}, for which the present method gives the lower bound but no statement on the magnetisation at the couplings where that bound holds. For $q=5$ the absence of exponential decay is known on a longer range, for every $K\ge1.0763181$, by another method~\cite[Theorem~7.9]{Five}; there too the magnetisation is open. For these values a different input is needed.
The obstruction is the constant $\log2$ of the delocalisation theorem: by Proposition~\ref{rem:q10} no certificate of the kind we use exists at any coupling $K\ge\kappa$ when
$3\le q\le10$. A delocalisation theorem that relaxes the bound on the second difference at $k=0$ could act on both ends at once: it would lower $\kappa$ and could raise the ceiling of the proposition. With certificates to match, it could lower the threshold in $q$. A theorem that relaxes only the bounds at $k\ge1$ would leave $\kappa$ where it is,
because the Bessel potential satisfies these at every coupling.
\end{itemize}

Two smaller questions concern the intervals themselves. For $q\ge31$ the value $K_{\mathrm{hi}}(q)=4.2$ was taken over from~\cite{Q17}, although Table~\ref{upp:tab-Khi} reaches
$12.5917$ at $q=30$ already. Certificates of the present kind for larger $q$, or an analytic argument in their place, may give more; we
do not pursue this here. And for the rotator itself the bound of Proposition~\ref{prop:rotator} starts at $\beta=2.0582154$ (see also~\cite[Corollary~\ConvexCor(c)]{Convex}), while numerical work puts the transition near $1.12$~\cite{Has05}. Any lowering of the
coupling at which the dual heights are shown to delocalise would extend the lower bound for the rotator and for every clock model.
\space%
\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
\paragraph{Use of AI systems.} The proof presented in this paper, its verification and the text were produced by AI systems (Anthropic Claude models:
Claude Fable 5.2 as the directing agent, with Claude Opus, Sonnet and Haiku sub-agents) under the direction of the author, who set the goal, the strategy and the scope of the work and takes
responsibility for it. The refereeing was done by AI systems, not by human referees; a part of it was done by a model of another family (OpenAI's \texttt{gpt-6.2-sol}). Corollaries~\ref{cor:decay} and~\ref{cor:boxsum}, the shorter proof of Lemma~\ref{low:lem:moments} and the form of Proposition~\ref{rem:q10}, added in version~2, were proposed in a referee report by another AI system (OpenAI's \texttt{gpt-6.3-astra}), and Proposition~\ref{prop:twobox}, added in version~3, in its second report. The author has not
independently verified every step of the proof. Appendix~\ref{sec:howchecked} describes how the work was produced and checked, and what was not done; details are in the production record in the supplement.

\paragraph{Support.} The author was supported by the U.S. Department of Energy, Office of Science, under the Funding Opportunity Announcement
Scientific Discovery through Advanced Computing: High Energy Physics, LAB 22-2580, and by the National Science Foundation under
Grant No.~2139536 (Characteristic Science Applications for the Leadership Class Computing Facility).
Any opinions, findings and conclusions or recommendations expressed in this material are those of the author(s) and do not
necessarily reflect the views of the National Science Foundation.
The computations for this work, including the certified computations of Section~\ref{upp:sec-certificates}, were carried out on the Big
Red~200 supercomputer at Indiana University. This research was supported in part by Lilly Endowment, Inc., through its support
for the Indiana University Pervasive Technology Institute.
Access to the OpenAI Codex tool used for the independent check described in Appendix~\ref{sec:howchecked} was provided by
Indiana University through its ChatGPT Edu licence.
The usage credits for the Anthropic Claude models that served as the main agents of this work were supplied by the author.
\space%
\phantomsection
\space%
\appendix
\section{How this work was produced and checked}\label{sec:howchecked}

\paragraph{Use of AI systems.} The work was initiated and directed by the author, who set its goal and decided its strategy and scope. The proof, the structured proof and its verification were produced by AI
systems (Anthropic Claude models: Claude Fable 5.2 as the directing agent, with Claude Opus, Sonnet and Haiku sub-agents) under that direction. The paper was drafted by them and revised at the author's direction. The author has not
independently verified every step of the proof. The author takes responsibility for this work and for its presentation.

The kinds of checks were step-by-step readings by fresh AI agents, copies with errors planted on purpose, readings of parts by a model of another family
(OpenAI's \texttt{gpt-6.2-sol}), exact numerical tests, comparison of citations with the sources, and literature searches. ``Refereed'', ``reader''
and ``verifier'' always mean AI systems, not peer review by a journal. Version~2 takes up results and corrections proposed in an outside AI referee report (OpenAI's \texttt{gpt-6.3-astra}) on version~1; among them are Corollaries~\ref{cor:decay} and~\ref{cor:boxsum} and the shorter proof of Lemma~\ref{low:lem:moments}; Proposition~\ref{prop:twobox} was proposed in a second report by the same system, on version~2, and is new in version~3. Versions~1 and~2 were not posted. The statements added in versions~2 and~3 (Corollaries~\ref{cor:decay} and~\ref{cor:boxsum}, Proposition~\ref{prop:twobox}, part~(iv) of Theorem~\ref{thm:main}, the present proof of Lemma~\ref{low:lem:moments} and the present form of Proposition~\ref{rem:q10}) are not among the $36$ steps of the structured proof; they were not read step by step in that scheme, and the production record says how each was checked.

\phantomsection\label{sec:searches}%
Not every part had a second reader; the entries from the closing check of the citations, for instance, were read only by the agent that made them and the
directing agent. Results quoted from the literature and from the companion paper~\cite{Convex} are used as stated, and their proofs were not checked again.
The literature searches, which included the arXiv, preprint collections and the works citing~\cite{FS81,EPS79,Car80,OCN,vEL,vELdual,AHPS,Lam20,Lam22,Lam23},
have limits, and for some works the journal pages were not compared.

The complete list of what was not done, and details with counts and dates, are in the production record in the supplement, doi:10.5281/zenodo.25761933.
\space%
\section{Proofs for the domination by heights}\label{upp:app-domination}

This appendix contains the proofs of Lemmas~\ref{upp:lem-contract}, \ref{upp:lem-torus} and~\ref{upp:lem-pinning}. The idea of each is given in Section~\ref{upp:sec-comparison}: contracting the outside is bookkeeping; the representation on the cycle torus rests on
the elementary description of gradients by cycles, which we state first; and the pinning inequality needs an approximation of the reference by networks of cosine bonds, which is where the length of its proof comes from. We use the notation of that section.

\subsection{Contracting the outside}

\begin{proof}[Proof of Lemma~\ref{upp:lem-contract}]
There are no loops, since every edge that is kept has an end in $D$. For $x\in D$ follow a path of $\mathcal T$ from $x$ to a vertex off $D$, which exists because $\mathcal T$ is infinite and connected, up to its first vertex off $D$. It gives a path from $x$ to $g$ in $\Gamma_D$; so $\Gamma_D$ is
connected.

(a) As all spins off $D$ are $0$, the left side is the expectation in $\Gamma_D$ conditioned on $n_g=0$. The weight on $\Gamma_D$ and the function $n_0-n_g$ are invariant under $n\mapsto n+c$, $c\in\Z_q$. So the conditional expectation given $n_g=c$ does not depend on $c$, and it equals the
unconditioned one.

(b) All heights off $D$ are $0$, and $e^{-V_R(k)}=r(k)/r(0)$; the constants $r(0)$ cancel in the normalisation.
\steps{Q4}
\end{proof}

\subsection{Gradients and cycles}

For $h:\mathcal V\to\Z$ write $(\nabla h)_e:=h(x_e)-h(y_e)$, and for $k,z\in\Z^{\mathcal E}$ write $k\cdot z:=\sum_ek_ez_e$. The next lemma is the elementary fact that a function on the edges is a gradient if and only if its sums around the cycles of the spanning tree vanish.

\begin{lemma}[Gradients and cycles]\label{upp:lem-cycles}
Let $\Gamma$, $o\ne g$, $t$, $z^i$ and $\sigma$ be as in Section~\ref{upp:sec-comparison}.

(a) For $k\in\Z^{\mathcal E}$: $k\cdot z^i=0$ for all $i$ if and only if $k=\nabla h$ for some $h:\mathcal V\to\Z$; and $h$ is unique if $h(g)=0$.

(b) For $k\in\Z^{\mathcal E}$: $k\cdot z^i\equiv0\pmod q$ for all $i$ if and only if $k\equiv\nabla n\pmod q$ for some $n:\mathcal V\to\Z_q$; and $n$ is unique if $n(g)=0$.

(c) $(\nabla h)\cdot\sigma=h(o)-h(g)$.
\steps{Q6}
\end{lemma}

\begin{proof}
Along a path the sum of the signed values of $\nabla h$ telescopes to the value of $h$ at the start minus the value at the end. This is (c), and for the closed cycles it gives $(\nabla h)\cdot z^i=0$; the same holds modulo $q$.

Conversely let $k\cdot z^i=0$ for all $i$. Define $h$ by $h(g)=0$ and $(\nabla h)_e=k_e$ for $e\in t$; this is possible, in one way only, because $t$ is a spanning tree. Then $k':=k-\nabla h$ vanishes on $t$, and $e_i$ is the only edge of the $i$-th cycle that is not in $t$. So
$0=k\cdot z^i-(\nabla h)\cdot z^i=k'\cdot z^i=k'_{e_i}$ for every $i$, and $k'=0$. The argument modulo $q$ is the same. Uniqueness holds because $\Gamma$ is connected.
\steps{Q6}
\end{proof}

\subsection{The two averages}

\begin{proof}[Proof of Lemma~\ref{upp:lem-torus}]
By Lemma~\ref{upp:lem-reference} the Fourier series of $R$ converges absolutely. Multiplying out the product~\eqref{upp:eq-F},
\[
F_\gamma(\phi)=\sum_{k\in\Z^{\mathcal E}}\Bigl(\prod_{e\in\mathcal E}r(k_e)\Bigr)\,e^{i\gamma\,k\cdot\sigma}\,\exp\Bigl(i\sum_{j=1}^{c(\Gamma)}(k\cdot z^j)\,\phi_j\Bigr),
\]
again with absolute convergence.

(a) The mean over the torus keeps the $k$ with $k\cdot z^j=0$ for all $j$. By Lemma~\ref{upp:lem-cycles}(a) these are the gradients $k=\nabla h$ with $h(g)=0$, each once, and then $k\cdot\sigma=h(o)$ by Lemma~\ref{upp:lem-cycles}(c). So
\[
\int F_\gamma=\sum_{h:\,h(g)=0}\ \prod_{e}r((\nabla h)_e)\,e^{i\gamma h(o)} .
\]
We divide by the value at $\gamma=0$, which is positive and finite. The substitution $h\mapsto-h$ shows that the ratio is real.

(b) The mean over $((2\pi/q)\Z_q)^{c(\Gamma)}$ keeps the $k$ with $k\cdot z^j\equiv0\pmod q$ for all $j$, that is, by Lemma~\ref{upp:lem-cycles}(b), $k\equiv\nabla n\pmod q$ with $n:\mathcal V\to\Z_q$ and $n(g)=0$. For $\gamma=2\pi l/q$ we then have $e^{i\gamma k\cdot\sigma}=e^{2\pi iln(o)/q}$. Summing $r(k_e)$ over the $k_e$ in
the residue class of $(\nabla n)_e$ gives $U_R((\nabla n)_e)$, so that
\[
\mathrm{av}\,F_\gamma=\sum_{n:\,n(g)=0}e^{2\pi iln(o)/q}\prod_eU_R((\nabla n)_e).
\]
We divide by the value at $l=0$. The weight is invariant under $n\mapsto n+c$, so we may sum over $n(g)$ as well if we replace $n(o)$ by $n(o)-n(g)$; and $n\mapsto-n$ shows that the ratio is real.
\steps{Q7}
\end{proof}

\subsection{The pinning inequality}

The proof has four parts. We replace each factor $R$ by the effective weight of a finite network of cosine bonds with non-negative couplings. For the approximants we show that the ratio of the partition functions with and without phases decreases when a pinning field is switched on. We let the field go to infinity, which gives the average over the
finite set. Finally we remove the approximation.

\begin{proof}[Proof of Lemma~\ref{upp:lem-pinning}]
For $c(\Gamma)=0$ there is equality. Let $c(\Gamma)\ge1$.

\emph{Approximation.} By~\cite[Lemmas~E.7 and~E.11(a)]{Q17}, $R$ is the uniform limit (first $L\to\infty$, then $M\to\infty$; the logarithms converge uniformly too) of
\[
R_{L,M}(\alpha)=\nu_L\int\exp\Bigl(\sum_{j=1}^{L}Lb\cos(\psi_j-\psi_{j-1})+x\cos\alpha+\sum_{i=1}^{p}\sum_{m=1}^{M}\frac{2s_i^m}{m}\cos(m\alpha)\Bigr)\,d\psi_1\cdots d\psi_{L-1},
\]
where $\nu_L:=I_0(Lb)^{-L}\prod_{i=1}^{p}(1-s_i^2)$, $\psi_0=0$, $\psi_L=\alpha$, $b$ is the Villain parameter of $R$, and each $d\psi_j$ is the uniform probability on $\R/2\pi\Z$. The first sum is a chain of $L$ strong cosine bonds. Its effective weight has the Fourier coefficients $I_k(Lb)^L$; divided by $I_0(Lb)^L$, a constant that depends on $L$ and tends to infinity with it, they
tend to $e^{-k^2/(2b)}$, the coefficients of the Villain factor~\cite{Vil75}; the uniform convergence of the normalised effective weight is part of the lemmas just cited; that the Villain interaction is a limit of chains of cosine bonds is known~\cite[Proposition~15]{NW19}, \cite[Appendix~A]{AHPS}. The coefficients $2s_i^m/m$ come from the expansion
\[
\log P_s(\alpha)=\log(1-s^2)+\sum_{m\ge1}\frac{2s^m}{m}\cos(m\alpha)\qquad(0\le s<1),
\]
which is the series of the logarithm in $P_s(\alpha)=(1-s^2)/|1-se^{i\alpha}|^2$; this is the origin of the factors $1-s_i^2$. Replace every factor $R$ in $F_\gamma$ by $R_{L,M}$, with its own inner angles for every edge, and call the result
$\widehat F_\gamma$. With $\phi$ and all inner angles $\psi$ as variables, $\widehat F_\gamma(\phi)$ is, up to a positive constant that depends neither on $\gamma$ nor on $\phi$, the integral over $\psi$ of
\[
\exp\Bigl(\sum_iJ_i\cos\bigl(M_i\cdot(\phi,\psi)+\gamma c_i\bigr)\Bigr),\qquad J_i\ge0 ,
\]
with integer vectors $M_i$ (because the $z^i_e$ are integers) and integers $c_i$: on the edge $e$ the chain term that contains $\psi_L$ and the Bessel term have the phase $\gamma\sigma_e$, the $m$-th Poisson harmonic has the phase $m\gamma\sigma_e$, and all other terms have none. For $\gamma=0$
the same terms occur without phases. The function $\widehat F_\gamma$ is continuous and positive.

\emph{Pinning.} For $\tau\ge0$ put
\[
Q_\tau(\gamma):=\int\widehat F_\gamma(\phi)\exp\Bigl(\tau\sum_{i=1}^{c(\Gamma)}\cos(q\phi_i)\Bigr),\qquad f(\tau):=\log Q_\tau(\gamma)-\log Q_\tau(0).
\]
Then
\[
f'(\tau)=\sum_{i=1}^{c(\Gamma)}\bigl(\langle\cos(q\phi_i)\rangle_{\tau,\gamma}-\langle\cos(q\phi_i)\rangle_{\tau,0}\bigr),
\]
where the two means belong to the exponents with and without phases. Both exponents have the same couplings, all $\ge0$, and the pinning terms carry no phase. So the phase lemma~\cite[Lemma~E.5]{Q17} (which goes back to~\cite[Proposition~1]{MMSP78}; see also~\cite[Lemma~3.1]{Pfi82}), with equal couplings, test vector $q$ times the $i$-th unit vector and test phase $0$, gives
$\langle\cos(q\phi_i)\rangle_{\tau,0}\ge\langle\cos(q\phi_i)\rangle_{\tau,\gamma}$. Hence $f'\le0$, and
\[
\lim_{\tau\to\infty}f(\tau)\ \le\ f(0)=\log\Bigl(\int\widehat F_\gamma\Big/\int\widehat F_0\Bigr).
\]

\emph{The limit $\tau\to\infty$.} By~\cite[Lemma~E.2]{Q17} the probability measures proportional to $e^{\tau\cos(q\phi_i)}d\phi_i$ converge weakly to the uniform measure on $(2\pi/q)\Z_q$, and so do their products. The functions $\widehat F_\gamma$ and $\widehat F_0$ are continuous and
positive, and the normalising constants are the same for $\gamma$ and for $0$. So $f(\tau)\to\log(\mathrm{av}\,\widehat F_\gamma/\mathrm{av}\,\widehat F_0)$, and the claim holds for the approximants.

\emph{Removing the approximation.} The normalising constants of the $R_{L,M}$ are the same for $\gamma$ and for $0$ and cancel in the ratios. As $L\to\infty$ and then $M\to\infty$, $\widehat F_\gamma$ and $\widehat F_0$ converge uniformly to $F_\gamma$ and $F_0$, which are bounded below by a positive constant
(Lemma~\ref{upp:lem-reference}). So both ratios converge, and the inequality survives.
\steps{Q8}
\end{proof}
\space%
\section{The computation behind the certificates}\label{upp:app-certificates}

This appendix contains the data of the certificates, the proof of the finite formula of Lemma~\ref{upp:lem-quadrature}, which makes the coefficients of a reference accessible to rigorous arithmetic, and a description of the computation: what is evaluated, with which margins the inequalities hold, and which controls were made to fail. The inequalities are strict and their number is
small; the only delicate point is that some margins are of order $10^{-12}$, so that all roundings and truncations have to be enclosed.

\subsection{The references and the harmonics}
Tables~\ref{upp:tab-ref} and~\ref{upp:tab-harm} contain the references $R_q$, the couplings $K_{\mathrm{cert}}(q)$ and the harmonics $\boldsymbol a(q)$ of Section~\ref{upp:sec-data}.

\begin{table}[ht]
\centering\footnotesize
\caption{The certified couplings and the parameters of the references $R_q=v_b\,e^{x\cos}\prod_iP_{s_i}$ (exact decimals).}\label{upp:tab-ref}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rlllll@{}}
\toprule
$q$ & $K_{\mathrm{cert}}(q)$ & $b$ & $x$ & $s_1$ & $s_2$\\
\midrule
11 & $2.1808$ & $0.99040078$ & $0.01321642$ & $0.25528854$ & --\\
12 & $2.5851$ & $1.01965842$ & $0.05770571$ & $0.22406348$ & --\\
13 & $3.0245$ & $1.04984771$ & $0.08397146$ & $0.19820362$ & --\\
14 & $3.4960$ & $1.07268673$ & $0.13134736$ & $0.16737808$ & --\\
15 & $4.0050$ & $1.09614864$ & $0.16016906$ & $0.14258453$ & --\\
16 & $4.5480$ & $1.11813796$ & $0.19062500$ & $0.11718750$ & --\\
17 & $5.1260$ & $1.13787502$ & $0.20671428$ & $0.09854055$ & --\\
18 & $5.7380$ & $1.16069292$ & $0.22698759$ & $0.07565611$ & --\\
19 & $6.30991221531589996$ & $1.19065348680956773$ & $0.24129684590537326$ & $0.01227271429270980$ & $0.03863076478415962$\\
20 & $6.78994391919754836$ & $1.05558536688495885$ & $0.48744189068033578$ & $0.01194643670570276$ & $0.01113351722718025$\\
21 & $7.38836810198746541$ & $1.04128713767152692$ & $0.52711277212565844$ & $0.01186099003085877$ & $0.00152500872070375$\\
22 & $7.99410337204483223$ & $1.02105349428734238$ & $0.55810015530191959$ & $0.01207016432767125$ & $0.00006915791621104$\\
23 & $8.55221740818997311$ & $1.00182122766241899$ & $0.57664594906425004$ & $0.01353907183492351$ & $0.00286948653931273$\\
24 & $9.1660$ & $0.99553474$ & $0.58449554$ & $0.01314788$ & $0.00378459$\\
25 & $9.79330025596717313$ & $0.98660581339668929$ & $0.60170738762257614$ & $0.01288048282469677$ & $0.00177787459510879$\\
26 & $10.45971831396893137$ & $0.98459638135252969$ & $0.59641159098924390$ & $0.01333203956326307$ & $0.00536964808482128$\\
27 & $11.0750$ & $0.97442347$ & $0.60203538$ & $0.01595601$ & $0.00707248$\\
28 & $11.66962405685603343$ & $0.96146483373303426$ & $0.60143427159202334$ & $0.02069403840724936$ & $0.01164240847095828$\\
29 & $12.30928822233382114$ & $0.96199080945697135$ & $0.59087228911573264$ & $0.03089351705196142$ & $0.00603325347698918$\\
30 & $12.59171449226908024$ & $0.86774270077102356$ & $0.73883909230875644$ & $0.02085659377879910$ & $0.00985199420095999$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering\footnotesize
\caption{The harmonics $\boldsymbol a(q)$ (exact decimals). Harmonics not listed are $0$.}\label{upp:tab-harm}
\begin{tabular}{rp{0.86\textwidth}}
\toprule
$q$ & harmonics\\
\midrule
11 & $a_{3}=0.0000016970$, $a_{4}=0.0000002703$\\
12 & $a_{4}=0.0000008457$, $a_{5}=0.0000010454$\\
13 & $a_{6}=0.0000002599$\\
14 & $a_{2}=0.0001794232$\\
15 & $a_{7}=0.0000087038$\\
16 & $a_{8}=0.0000031247$\\
17 & $a_{5}=0.0000825383$, $a_{6}=0.0000044648$\\
18 & $a_{7}=0.0000023141$, $a_{8}=0.0000040712$\\
19 & none\\
20 & $a_{4}=0.01809983203952190$, $a_{5}=0.00155572701963933$\\
21 & $a_{4}=0.02274027488644229$, $a_{5}=0.00410582775388107$, $a_{10}=0.00000000347096883$\\
22 & $a_{3}=0.00047109979264029$, $a_{4}=0.02670371580365488$, $a_{5}=0.00705970018146430$, $a_{6}=0.00080842907262007$, $a_{8}=0.00000008294307961$\\
23 & $a_{4}=0.04618816872771637$, $a_{5}=0.00101763887056770$, $a_{6}=0.00261939945277336$, $a_{7}=0.00066091020862585$, $a_{8}=0.00000080556027960$\\
24 & $a_{4}=0.0589744401$, $a_{5}=0.0014867299$, $a_{6}=0.0010958249$, $a_{7}=0.0020353929$\\
25 & $a_{4}=0.06840417282205390$, $a_{5}=0.00547906367890560$, $a_{7}=0.00210288643291844$, $a_{8}=0.00060370393964845$\\
26 & $a_{4}=0.07605156141853434$, $a_{5}=0.01006738824284730$, $a_{7}=0.00110477236125642$, $a_{8}=0.00151196508095422$, $a_{10}=0.00000014535587233$\\
27 & $a_{4}=0.0976188889$, $a_{5}=0.0027719007$, $a_{6}=0.0048177639$, $a_{8}=0.0022404177$, $a_{10}=0.0001038958$, $a_{12}=0.0000035549$\\
28 & $a_{4}=0.12091551689909689$, $a_{5}=0.00098671144884843$, $a_{6}=0.00001266964172334$, $a_{7}=0.00678720933655657$, $a_{9}=0.00028699863617169$, $a_{10}=0.00041955030022041$, $a_{11}=0.00000979243585878$\\
29 & $a_{2}=0.00090339477727018$, $a_{3}=0.00685512286492318$, $a_{4}=0.13678478929596843$, $a_{7}=0.00809844898559102$, $a_{9}=0.00041864282202181$, $a_{10}=0.00045801851346343$, $a_{11}=0.00007361589967095$\\
30 & $a_{4}=0.16831220241596717$, $a_{5}=0.00059746698211736$, $a_{6}=0.00015571105744175$, $a_{7}=0.01075867074636611$, $a_{8}=0.00227198571297212$, $a_{9}=0.00075169259432903$, $a_{11}=0.00115169792594400$, $a_{15}=0.00013440361467515$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof of the finite formula}

The proof bounds the coefficients by a geometric sequence, by evaluating their generating function at one point, and then sums the aliases.

\begin{proof}[Proof of Lemma~\ref{upp:lem-quadrature}]
We first show that $\varrho=\sum_mr(m)2^m$. The generating function of a convolution is the product of the generating functions. At the point $2$ these are $\sum_m2^me^{-m^2/(2b)}$ for the Villain factor~\cite{Vil75}, $\sum_mI_m(x)2^m=e^{x(2+1/2)/2}=e^{5x/4}$ for the Bessel factor, and, as the sum of two geometric series that converge because $2s<1$,
\[
\sum_{m\in\Z}s^{|m|}2^m=\frac{1-s^2}{(1-2s)(1-s/2)}
\]
for a Poisson factor. Since $r$ is even and positive, $r(m)\le\varrho\,2^{-|m|}$.

Inserting the series of $R$ in $A_T(k)$ and using that $r$ is even, we find that $A_T(k)$ is the sum of $r(m)$ over all $m\equiv k\pmod T$. The terms with $m\ne k$ are positive, which is the lower bound in~\eqref{upp:eq-alias}, and their sum is at most
\[
\varrho\sum_{i\ge1}\bigl(2^{-k-iT}+2^{k-iT}\bigr)\ \le\ \varrho\,2^{k+1}\,\frac{2^{-T}}{1-2^{-T}}\ \le\ \varrho\,2^{k+2-T}.
\]
For the two tails, let $m\ge M+1$. The ratio of consecutive terms of $e^{-m^2/(2b)}$ is $e^{-(2m+1)/(2b)}\le e^{-(2M+3)/(2b)}$, and with the factor $2^m$ it is at most $2e^{-(2M+3)/(2b)}$; the terms with $m<-M$ are not larger than those with $m>M$. Summing the geometric series gives~\eqref{upp:eq-vtail} and~\eqref{upp:eq-rhotail}.
\steps{Q13}
\end{proof}

\subsection{What was computed}

All data enter as exact rational numbers, and strict inequalities are asked of the enclosures. The arithmetic is ball arithmetic with $1000$ bits, in the library python-flint~\cite{pyflint}, an interface to FLINT~\cite{FLINT}, whose ball arithmetic is Arb~\cite{Joh17}. For the convolution condition the two finite Fourier sums in~\eqref{upp:eq-cn} are evaluated as they stand. For the slope and curvature conditions the
numbers $r(0),\dots,r(k_0)$ are enclosed by~\eqref{upp:eq-alias} with $T=1024$; the bound for the error is at most $2.3\times10^{-302}$ for the indices $k\le17$ that occur. Table~\ref{upp:tab-margins} lists the margins. The smallest slack in the tail condition is at $q=21$, the smallest of each of the other three margins at $q=19$. These are the margins of the inequalities for the chosen references. They are not lengths of intervals of couplings: at $q=11$ the interval $[\kappa,K_{\mathrm{hi}}(11)]$ has the length $0.1225846$.

\begin{table}[ht]
\centering\small
\caption{The margins of the certificates for $(q,K_{\mathrm{cert}}(q),\boldsymbol a(q);R_q)$: the smallest ratio $c_n/c_0$ with an index $n\le q/2$ at which it is attained, the slack $2r(1)^2/r(0)^2-1$ of the slope condition, the smallest value of $2r(k-1)r(k+1)/r(k)^2-1$ over $1\le k<k_0(q)$, and the slack $2\max_is_i-r(k_0)/r(k_0-1)$, $k_0=k_0(q)$, of the tail condition in~\eqref{upp:eq-finitelist}. The entries are the certified values rounded to four digits; the
positivity of each, which is what the proof uses, is certified.}\label{upp:tab-margins}
\begin{tabular}{rlrlll}
\toprule
$q$ & $\min_nc_n/c_0$ & $n$ & slope & curvature & tail\\
\midrule
11 & $2.150\times10^{-6}$ & $3$ & $6.786\times10^{-7}$ & $1.127\times10^{-1}$ & $1.172\times10^{-1}$\\
12 & $2.062\times10^{-6}$ & $3$ & $6.641\times10^{-7}$ & $9.498\times10^{-2}$ & $6.099\times10^{-2}$\\
13 & $3.621\times10^{-7}$ & $2$ & $6.518\times10^{-7}$ & $8.121\times10^{-2}$ & $1.414\times10^{-2}$\\
14 & $4.316\times10^{-6}$ & $7$ & $6.381\times10^{-7}$ & $6.905\times10^{-2}$ & $9.360\times10^{-2}$\\
15 & $1.972\times10^{-5}$ & $2$ & $6.303\times10^{-7}$ & $5.986\times10^{-2}$ & $5.318\times10^{-2}$\\
16 & $2.386\times10^{-5}$ & $8$ & $6.258\times10^{-7}$ & $5.200\times10^{-2}$ & $1.027\times10^{-2}$\\
17 & $3.119\times10^{-6}$ & $7$ & $6.204\times10^{-7}$ & $4.640\times10^{-2}$ & $4.601\times10^{-2}$\\
18 & $1.016\times10^{-6}$ & $9$ & $6.161\times10^{-7}$ & $4.054\times10^{-2}$ & $9.600\times10^{-3}$\\
19 & $1.935\times10^{-12}$ & $7$ & $1.014\times10^{-7}$ & $3.379\times10^{-2}$ & $5.955\times10^{-3}$\\
20 & $4.146\times10^{-10}$ & $9$ & $1.051\times10^{-7}$ & $5.324\times10^{-2}$ & $2.406\times10^{-4}$\\
21 & $8.885\times10^{-11}$ & $9$ & $1.056\times10^{-7}$ & $5.544\times10^{-2}$ & $9.378\times10^{-6}$\\
22 & $8.094\times10^{-11}$ & $11$ & $1.058\times10^{-7}$ & $5.871\times10^{-2}$ & $1.156\times10^{-3}$\\
23 & $8.784\times10^{-11}$ & $9$ & $1.063\times10^{-7}$ & $6.189\times10^{-2}$ & $1.351\times10^{-3}$\\
24 & $2.592\times10^{-11}$ & $11$ & $6.390\times10^{-7}$ & $6.293\times10^{-2}$ & $3.379\times10^{-4}$\\
25 & $8.238\times10^{-12}$ & $11$ & $1.068\times10^{-7}$ & $6.440\times10^{-2}$ & $1.226\times10^{-3}$\\
26 & $2.375\times10^{-11}$ & $13$ & $1.067\times10^{-7}$ & $6.476\times10^{-2}$ & $1.575\times10^{-4}$\\
27 & $3.917\times10^{-11}$ & $13$ & $6.448\times10^{-7}$ & $6.654\times10^{-2}$ & $6.716\times10^{-5}$\\
28 & $7.160\times10^{-12}$ & $8$ & $1.075\times10^{-7}$ & $6.890\times10^{-2}$ & $1.576\times10^{-3}$\\
29 & $3.272\times10^{-12}$ & $13$ & $1.074\times10^{-7}$ & $6.907\times10^{-2}$ & $4.468\times10^{-3}$\\
30 & $2.067\times10^{-12}$ & $15$ & $1.112\times10^{-7}$ & $8.566\times10^{-2}$ & $6.806\times10^{-4}$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Repeating the computation.} The programs are in the file \texttt{certificate\_programs.tar.gz} of the supplement, doi:10.5281/zenodo.25761933. In the unpacked directory \texttt{certificate\_programs} the command
\begin{center}
\texttt{python3 check\_printed\_tables.py tables}
\end{center}
certifies the conditions for all twenty values of $q$. Its only input file is \texttt{tables/paper\_tables.tex}, which contains the rows of Tables~\ref{upp:tab-Khi}, \ref{upp:tab-ref}, \ref{upp:tab-harm} and~\ref{upp:tab-margins} in the \LaTeX{} form in which they are printed here; every parameter is read as an exact decimal. For each $q$ the program
prints whether the conditions are certified, and the margins, which it compares with Table~\ref{upp:tab-margins}. If all twenty rows pass, it prints the line \texttt{ALL 20 CERTIFIED AND MARGIN TABLE REPRODUCED: True}. It then runs controls, some of which must fail. The recorded output is \texttt{outputs/check\_printed\_tables.out}; with Python 3.12.6, python-flint 0.9.0 and FLINT 3.6.0
the program reproduces it.

\subsection{Controls}

A computation that certifies inequalities should also be seen to reject false ones. With the references and harmonics of Tables~\ref{upp:tab-ref} and~\ref{upp:tab-harm}, the convolution condition was tested at the coupling $K_{\mathrm{cert}}(q)+0.0001$: some $c_n$ is certified to be negative for $18$ of the $20$ values of $q$. For $q=16$ and $q=17$ the condition still
holds there, so the entries of Table~\ref{upp:tab-Khi} for these two values are not the best possible. At $K_{\mathrm{cert}}(q)+0.03$ the condition fails, again with certified sign, for all $20$ values. The slope condition fails for $q=12$ if $b$ is lowered by $0.0001$, and the inequality $2I_1(z)^2\ge I_0(z)^2$ fails at
$z=2.0582153$, one unit in the last place below $\kappa$. The enclosures of the coefficients were compared, for $q=11$, $19$ and $30$, with a direct evaluation of the convolution; this last comparison is a consistency check without error bounds.
\space%
\section{Proofs for the lower bound}\label{low:app}

This appendix contains the three longer proofs of Section~\ref{low:sec:lower}: the plane topology of the pieces of the brick wall, the winding count, and
the moment bound. None of them uses the delocalisation theorem. The notation is that of Section~\ref{low:sec:lower}.

\subsection{The pieces of the brick wall}\label{low:app:pieces}

Duality needs a finite connected plane graph whose bounded faces are exactly the chosen bricks. What has to be excluded is that the union $Y_N$ of the closed bricks
encloses a hole, and that its boundary graph falls apart. Both follow from the shape of $Y_N$, a stack of rows each of which overlaps the next.

\begin{proof}[Proof of Lemma~\ref{low:lem:pieces}]
$B_N$ is finite by construction, and it contains the boundary of $F[0,0]$ since $(0,0)\in D_N$.

\emph{The shape of $Y_N$.} For fixed $b$ the closures of the bricks $F[a,b]$ with $|a|\le N$ fill the rectangle $[b-2N,\,b+2N+2]\times[b,b+1]$. So a horizontal line at height
$y$ meets $Y_N$ in the empty set, or in one such interval, or, if $y=b$ is the common height of the rows $b-1$ and $b$, in the union of $[b-1-2N,\,b+2N+1]$ and $[b-2N,\,b+2N+2]$, which is again an
interval. Consecutive rows meet, so $Y_N$ is connected.

\emph{The complement.} Put $O:=\R^2\setminus Y_N$. The set $Y_N$ is compact, and every point of $O$ can be moved horizontally inside $O$ to a point outside a large disc, because the horizontal sections of $Y_N$ are
intervals. The outside of a disc is connected, so $O$ is connected. It is also open and unbounded, and it does not meet $B_N$.

\emph{The faces of $B_N$.} Each $F[a,b]$ with $(a,b)\in D_N$ is open and connected, its boundary lies in $B_N$, and it is disjoint from $B_N$ by Lemma~\ref{low:lem:wall}; so it is a face of $B_N$. A
boundary point of $O$ lies in $Y_N$ and in none of the open bricks of $D_N$, so it lies on the boundary of such a brick, that is, in $B_N$. Hence $O$ is a face of $B_N$, the unbounded one. A point that is neither
on $B_N$ nor in $O$ lies in the closure of some $F[a,b]$ with $(a,b)\in D_N$ and not on its boundary, so it lies in $F[a,b]$. There are no other faces. A face of $H$ that does not belong to $D_N$ is disjoint from the closure of every
other face, so it lies in $O$.

\emph{Connectedness of $B_N$.} Suppose that the drawing of $B_N$ were the union of two disjoint non-empty closed sets. The boundary of a brick is connected, so it would lie in one of the two. Group the closed
bricks of $D_N$ accordingly. The closures of two different bricks meet only in their boundaries, so this would split $Y_N$ into two disjoint non-empty closed sets, although $Y_N$ is connected.
\steps{Q21}
\end{proof}

\subsection{The winding count}\label{low:app:winding}

The winding number of a closed curve about a point is its signed number of crossings with a half-line from that point. We choose the half-line so that, on the axis, it
crosses a single edge, the edge from $(0,0)$ to $(1,0)$, which joins $L_-$ to $L_+$. Each loop is then cut at its visits to the axis, and one checks which parts
can contribute.

\begin{proof}[Proof of Lemma~\ref{low:lem:winding}]
$F[0,0]=(0,2)\times(0,1)$. Let $p:=(0.4,0.5)$, a point of this brick, and let $\ell$ be the vertical half-line from $p$ downwards (Figure~\ref{fig:winding}). The vertices of $H$ have integer abscissae and its
vertical edges stand on integer abscissae. So $\ell$ meets no vertex and crosses only horizontal edges, transversally and at interior points. The loops run along edges and avoid $p$, so the winding of a loop
about $p$ is its signed number of crossings with $\ell$. The part of $\ell$ in $\{y>0\}$ lies in $F[0,0]$ and meets no edge. An edge of $H$ meets the axis $\{y=0\}$ only in points of $L$, unless it is an edge of the axis; and
the only edge of the axis that meets $\ell$ is $\{(0,0),(1,0)\}$.

\emph{A loop that visits $L$.} Its visits to $L$ cut it into edges of the axis and excursions, each excursion running inside one open half-plane between two visits. Upper excursions do not meet $\ell$.

Consider a lower excursion with both ends in $L_+$, or both in $L_-$; the ends may coincide. Closed by the segment of the axis between its ends, it is a closed curve in $\{y\le0\}$, a convex set that does not contain $p$, so its
winding about $p$ is $0$. The segment does not meet $\ell$. So the excursion has crossing number $0$.

Consider next a lower excursion from $L_+$ to $L_-$. Closed by the segment of the axis run from $L_-$ to $L_+$, it has total crossing number $0$ for the same reason. The segment crosses $\ell$ once, in the direction of the step
$(0,0)\to(1,0)$. So the excursion has the crossing number $\varepsilon\in\{1,-1\}$ of the opposite step $(1,0)\to(0,0)$. Lower excursions from $L_-$ to $L_+$ have crossing number $-\varepsilon$.

So the winding of the loop is $\varepsilon(A-B)$, where $A$ counts its lower excursions from $L_+$ to $L_-$ and its steps $(1,0)\to(0,0)$, and $B$ counts its lower excursions from $L_-$ to $L_+$ and its steps $(0,0)\to(1,0)$. Along the
closed loop the sequence of consecutive visits to $L$ passes from $L_+$ to $L_-$ as often as from $L_-$ to $L_+$, say $n_0$ times. So $0\le A,B\le n_0$, and the winding is at most $n_0$ in absolute value. Each passage from a point $s\in L_+$
to a point $t\in L_-$ is a piece from $s$ to $t$ without visits to $L$ in between, so it is counted by $m_{s,t}$; different passages are different pieces.

\emph{A loop that does not visit $L$} does not meet the axis, so it lies in one open half-plane. The lower one is convex and does not contain $p$, so there the winding is $0$. In the upper one the loop does not meet $\ell$, so its winding is $0$ as well.

Summing over the loops gives the claim.
\steps{Q26}
\end{proof}

\subsection{The moment bound}\label{low:app:moments}

A piece counted by $m_{s,t}$ begins with a traversal of an edge at $s$, so $m_{s,t}$ is at most the number of visits to the three edges at $s$. The Cauchy--Schwarz inequality then leaves the second moment of the number
of visits to one edge. It is read off from the first two derivatives of the partition function in the coupling of that edge. (Another route, that of~\cite[Lemmas~13 and~14]{vEL}, splits the number of visits into the net flow through the edge and the number of cancelling pairs; given the net flow, the latter has a Bessel distribution~\cite{YK00}, and the net flow
itself is a difference of Poisson variables~\cite{Ske46} conditioned on the flows being sourceless.)

\begin{proof}[Proof of Lemma~\ref{low:lem:moments}]
Write $\PP,\E$ for $\PP_{B_N},\E_{B_N}$. Each piece counted by $m_{s,t}$ starts with its own traversal of an edge at $s$. So $m_{s,t}\le\sum_e|n|_e\mathbf 1\{m_{s,t}>0\}$, the sum running over the edges $e$ of $B_N$ at $s$, of which there are at most three
(Lemma~\ref{low:lem:wall}(c)). By the Cauchy--Schwarz inequality it is enough to show that $\E[|n|_e^2]\le C_0^2$ for every edge $e$.

\emph{Reduction to currents.} By \cite[Lemma~B.10]{Q17}, with the set $S$ of that lemma empty (this is the counting below~\eqref{low:eq:loopweight}), $|n|_e$ has the law that it has under the measure on sourceless currents $n$ with the weight $w(n)$ of~\eqref{low:eq:current}.

\emph{A variable coupling.} Fix the edge $e=vv'$ and let $Z(t)$, $t\ge0$, be the sum of the weights of all sourceless currents when the coupling of $e$ is $t$ in place of $\kappa$ and the other couplings are unchanged. The two directions of $e$ contribute $(t/2)^{n(v,v')+n(v',v)}/(n(v,v')!\,n(v',v)!)$, so
$Z(t)=\sum_nt^{|n|_e}a(n)$ with numbers $a(n)\ge0$ that do not depend on $t$. The series converges for every $t$ and may be differentiated term by term:
\[
\E[|n|_e]=\kappa\,\frac{Z'(\kappa)}{Z(\kappa)},\qquad \E\bigl[|n|_e(|n|_e-1)\bigr]=\kappa^2\,\frac{Z''(\kappa)}{Z(\kappa)} .
\]
On the other hand, $e^{\beta\cos\varphi}=\sum_{j,k\ge0}\frac{(\beta/2)^{j+k}}{j!\,k!}\,e^{i(j-k)\varphi}$. Multiplying these series over the edges and integrating each angle over the uniform probability on $\R/2\pi\Z$ keeps exactly the sourceless currents, so
\[
Z(t)=\int e^{t\cos(\theta_v-\theta_{v'})}\prod_{xy\ne e}e^{\kappa\cos(\theta_x-\theta_y)}\,d\theta .
\]

\emph{Conclusion.} We differentiate under the integral and put $t=\kappa$:
\[
\E[|n|_e]=\kappa\,\langle\cos(\theta_v-\theta_{v'})\rangle_{B_N,\kappa}\le\kappa,\qquad
\E\bigl[|n|_e(|n|_e-1)\bigr]=\kappa^2\,\langle\cos^2(\theta_v-\theta_{v'})\rangle_{B_N,\kappa}\le\kappa^2 .
\]
The sum of the two is $\E[|n|_e^2]\le\kappa^2+\kappa=C_0^2$.
\steps{Q27}
\end{proof}
\space%
\end{document}